\documentclass[11pt,a4paper,DIV=12,abstract=true,numbers=noenddot]{scrartcl}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{booktabs,tabularx,array}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\setkomafont{disposition}{\normalfont\bfseries}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\Pproblem}[1]{\mathrm{P}_{#1}\|\sum_j w_j C_j}
\newcommand{\Qproblem}[1]{\mathrm{Q}_{#1}\|\sum_j w_j C_j}
\allowdisplaybreaks[2]
\title{Fast Approximation Schemes for\\
Total Weighted Completion Time\\
on a Fixed Number of Machines}
\author{Klaus Jansen \and Bj\"orn Schumacher \and Roberto Solis-Oba}
\date{}
\hypersetup{pdftitle={Fast Approximation Schemes for Total Weighted Completion Time on a Fixed Number of Machines},pdfauthor={Klaus Jansen, Bj\"orn Schumacher, Roberto Solis-Oba}}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We study nonpreemptive scheduling on a fixed number $m\ge2$ of
identical or uniformly related parallel machines to minimize total
weighted completion time. Let $n$ be the number of jobs,
$k=\lceil1/\varepsilon\rceil$ and $d=m-1$. We give deterministic
fully polynomial-time approximation schemes, counting operations on
a word RAM with polynomially bounded job data. A simple dynamic
program takes $O_m(n\log(2n)+n\min\{(nk)^{d/2},k^d\})$ time for either machine
environment. Its running time improves further when individual density
classes contain few jobs. For unrestricted density classes our refined
algorithms have running times linear in $n$ after sorting:
$O(nk^{5/8}\log^5(2k))$ for two identical machines,
$O(nk^{2/3}\log^6(2k))$ for two uniformly related machines,
$O_m(nk^{13d/20}\log^d(2k))$ for $m\ge3$ identical machines, and
$O_m(nk^{e_d}\log^{a_d}(2k))$ for $m\ge3$ uniformly related machines,
where $e_d=\max\{11d/16,(10d-1)/14\}$ and
$a_d=2d+\binom m2$. The first algorithm attains the exponent $d/2$
of the reciprocal accuracy parameter, while the refined algorithms
have a smaller dependence on $n$ for sufficiently large instances.
A preliminary grouping step further limits the number of jobs processed
by the expensive dynamic programs. We also obtain the target time
$O_m(n\log(2n)+nk^{d/2})$ for several special cases, including all
fixed-machine instances with a bounded number of jobs per density
class. The common technique uses a quadratic score for actual partial
schedules; the refined algorithms reduce the frequency of rounding
by translating grids and exploiting exchanges of jobs.
\end{abstract}

\section{Introduction}\label{sec:overview}

Assigning jobs to parallel machines determines both how long each
machine runs and how long each job waits. When the cost of waiting
differs from job to job, even two assignments with the same final
machine loads can have very different costs. We study this tradeoff
for the classical objective of minimizing total weighted completion
time on a fixed number of machines.

There are $n\ge1$ independent jobs, all available at time zero. Job $j$ has processing
requirement $p_j>0$ and weight $w_j>0$. It must run without preemption
on one of $m$ machines. On machine $i$ of speed $s_i>0$ it takes time
$p_j/s_i$. Each machine processes at most one job at a time. Writing
$C_j$ for the completion time of job $j$, our objective is
$\sum_j w_j C_j$, with optimum denoted by $\OPT$. In the three-field
notation of Graham et al.~\cite{graham}, the problems are
$\Pproblem{m}$ for identical machines and $\Qproblem{m}$ for uniformly
related machines. We normalize the maximum speed to one and refer to
$p_j$ as the work of job $j$.

Once the machine of each job is known, the order on each machine is
given by Smith's rule~\cite{smith}. There is an optimal schedule
without idle time that processes jobs in nonincreasing order of
their \emph{density} $\rho_j=w_j/p_j$. Indeed, exchanging two
consecutive jobs $j,h$ on machine $i$ reduces the cost by
$(p_j w_h-p_h w_j)/s_i$ when this quantity is positive.
We fix a common order for ties. Finding the assignment is NP-hard
already on two identical machines~\cite{bcs}.

\subsection{Approximation schemes and the dependence on accuracy}

A fully polynomial-time approximation scheme (FPTAS) returns a schedule
of cost at most $(1+\varepsilon)\OPT$ in time polynomial in the input
length and $1/\varepsilon$. Throughout, $m\ge 2$ is fixed, and we write
\[
 0<\varepsilon\le1,\qquad k=\lceil1/\varepsilon\rceil,\qquad d=m-1 .
\]
The classical dynamic programs of Rothkopf~\cite{rot} and Lawler and
Moore~\cite{lm} assign jobs in Smith order. It suffices to remember
the work on $d$ machines, since the total work assigned so far is
known. For each such vector, only a cheapest partial schedule is
needed. For integral processing requirements of sum $P$, this gives a
pseudopolynomial running time of $O_m(nP^d)$ word operations for
identical as well as uniformly related machines, since the current
completion time on machine $i$ is its work divided by $s_i$.
Moreover, exchanging every processing requirement and weight
preserves the objective of each assignment, when the jobs on
each machine are reordered by Smith's rule: every distinct pair
contributes $\min(p_jw_h,p_hw_j)/s_i$, and every diagonal
contribution is $p_jw_j/s_i$. Thus with $W=\sum_j w_j$ one
can also use the bound $O_m(n\min\{P,W\}^d)$ for integral
data. Lee and Uzsoy~\cite{leeuzsoy} gave the weight-based
dynamic program for identical machines; the symmetry argument
also applies to uniformly related machines.

Sahni~\cite{sahni} obtained an FPTAS by reducing the number of
partial schedules retained at each step. His running time is
$O(n^2 k)$ for two identical machines and $O_m(n(n^2k)^d)$ for
$m\ge3$. A refinement gives $O_m(n(nk)^d)$ for every fixed $m$.
Bringmann, D\"urr, and W\k{e}grzycki give a proof of this refinement
in Appendix~F of their 2027 STOC submission (November 2026)~\cite{bdw}. Horowitz and
Sahni~\cite{hs} studied uniform processors, including an
$O(n^2k)$ scheme for two machines. Their weighted mean flow time
objective agrees with ours up to normalization when all jobs are
available at time zero.

Bringmann, D\"urr, and W\k{e}grzycki~\cite[Theorem~1.1]{bdw}
give a faster FPTAS for identical machines in their publicly
circulated prepublication manuscript. Their algorithm keeps
a set of partial schedules with the following property. For every
way of assigning the remaining jobs, a retained schedule gives
nearly the same final cost as the best partial schedule for that
assignment. The retained schedule may depend on the assignment of
the remaining jobs. They construct these sets using geometric
approximation results of Chan~\cite{chan} and Arya, da Fonseca,
and Mount~\cite{afm}. Their time bound is $O(n^{3/2}\sqrt{k})$
for two machines and $O_{m,\alpha}(n(nk)^{d/2+\alpha})$ for every
fixed $\alpha>0$ in general.

Bringmann, D\"urr, and W\k{e}grzycki also prove that, assuming
CNF-SETH, no FPTAS for
$\Pproblem{m}$ runs in $O(n^\beta k^{d/2-\alpha})$ time for any
fixed $\alpha,\beta>0$~\cite[Theorem~1.2]{bdw}. Here CNF-SETH~\cite{cygan}
asserts that satisfiability of a CNF formula with $N$ variables and
$M$ clauses cannot be decided in $O(M^c(2-\delta)^N)$ time for any
constants $c,\delta>0$. The scheduling lower bound also applies to
uniformly related machines by taking all speeds equal. It concerns
the exponent of $k$ when polynomial dependence on $n$ is allowed.
This leaves room to improve the dependence on $n$. In particular,
a natural target for the joint running time is
\begin{equation}\label{eq:target}
       O_m\bigl(n\log(2n)+nk^{d/2}\bigr).
\end{equation}

\paragraph{Standing input assumption (polynomially bounded data).}\label{ass:input}
Unless stated otherwise, $m$ and the exponent of the polynomial
bounding the input numbers are fixed. Our running times include
schedule recovery. We count operations on a word
RAM with $O_m(\log(2nk))$ bits per word, including multiplication,
integer division, comparisons, shifts and Boolean operations. The
word size suffices for addressing. Processing requirements and weights are
positive integers bounded by a fixed polynomial in $2nk$, and speeds may be
ratios of such integers. We call a number \emph{short} if it occupies a constant
number of words. We verify that all operands used in the algorithms are short. The unrestricted results extend to positive rational job data
with numerators and denominators of the same size by the reduction
in Section~\ref{sec:prelim}. Constants may depend on the fixed
input exponent. We take logarithms to base two unless specified
otherwise.

\paragraph{Deterministic algorithms and comparison schedules.}
All the algorithms below are deterministic. For their analysis we
fix an optimal or near-optimal comparison schedule and construct a
possibly random path through the query grids. A table always keeps
a minimum-score candidate (or a candidate with a stated additive
error); no comparison schedule or random choice is supplied to the
algorithm. The comparison path proves the existence of a good final
entry. The common argument is stated in Lemma~\ref{lem:grid-potential}.

The lower bound applies even with this restriction on the data.
In the reduction of~\cite[Lemma~B.1]{bdw} with source values at
most $W$, one has $p_j,w_j=\Theta(n^{11}W^2)$. The proof of
Theorem~1.2 there uses $1/\varepsilon=10\Lambda/\lambda$ with
$\Lambda\ge\sum_j p_j^2/2$ and $\lambda=n^{10}W^2$.
Thus $k=\Omega(n^{13}W^2)$, so the job data fit the stated word size.

\subsection{Main results}

All the following algorithms allow arbitrary density ratios and, for
uniformly related machines, arbitrary speed ratios within the input
model. First we give a simple algorithm attaining the exponent $d/2$
without geometric representative sets. To state its refined bound,
construct density classes by starting with the smallest remaining
density $r$ and collecting every remaining job of density in $[r,2r)$;
repeat until no jobs remain. Let $n_t$ be the number of jobs in the
$t$th nonempty class and let $\ell_{\max}=\max_t n_t$.

\begin{theorem}\label{th:fullgrid}
Assume the standing input model of Section~\ref{sec:overview}.
For $\Qproblem{m}$ with fixed $m\ge2$ and $d=m-1$, a deterministic
$(1+\varepsilon)$-approximation takes
\[
 O_m\left(n\log(2n)+\sum_t n_t\min\{(kn_t)^{d/2},k^d\}\right)
\]
word operations, and hence at most $O_m(n\log(2n)+n\min\{(nk)^{d/2},k^d\})$
word operations. In particular, the time after sorting is
$O_m(n\min\{(k\ell_{\max})^{d/2},k^d\})$. The same bounds hold for identical machines.
\end{theorem}

For rational input data the refined class-cardinality bound uses the
classes of the integer instance constructed in Section~\ref{sec:prelim};
the bound in terms of $n$ and $k$ applies to the original instance.
For large density classes, the following four results trade a larger
exponent of $k$ for a linear dependence on $n$ after sorting.

\begin{theorem}\label{th:smallmarks}
Assume the standing input model of Section~\ref{sec:overview}.
For $\Pproblem{2}$, a deterministic $(1+\varepsilon)$-approximation takes
\[
               O\bigl(n\log(2n)+nk^{5/8}\log^5(2k)\bigr)
             \quad\text{word operations.}
\]
\end{theorem}

\begin{theorem}\label{th:twoimplicit}
Assume the standing input model of Section~\ref{sec:overview}.
For $\Qproblem{2}$, a deterministic $(1+\varepsilon)$-approximation takes
\[
               O\bigl(n\log(2n)+nk^{2/3}\log^6(2k)\bigr)
             \quad\text{word operations.}
\]
\end{theorem}

With more machines we use one coordinate for each of the $d$
independent load differences. The following bounds account for
the precision needed in these coordinates.

\begin{theorem}\label{th:weighted}
Assume the standing input model of Section~\ref{sec:overview}.
For $\Pproblem{m}$ with fixed $m\ge3$ and $d=m-1$, a deterministic
$(1+\varepsilon)$-approximation takes
\[
        O_m\bigl(n\log(2n)+n k^{13d/20}\log^d(2k)\bigr)
             \quad\text{word operations.}
\]
\end{theorem}

\begin{theorem}\label{th:minty}
Assume the standing input model of Section~\ref{sec:overview}.
For $\Qproblem{m}$ with fixed $m\ge3$, put $d=m-1$ and
\[
       e_d=\max\{11d/16,(10d-1)/14\},\qquad
       a_d=2d+\tbinom{m}{2} .
\]
A deterministic $(1+\varepsilon)$-approximation takes
\[
         O_m\bigl(n\log(2n)+n k^{e_d}\log^{a_d}(2k)\bigr)
             \quad\text{word operations.}
\]
\end{theorem}

\paragraph{Space and recovery.}
For each of Theorems~\ref{th:smallmarks}--\ref{th:minty}, the
stated time bound is also an upper bound on the number of words
required, including recovery records: one can keep every allocated
record, charging its allocation to an operation in the construction.
This need not be a tight space bound. For Theorem~\ref{th:fullgrid},
in the branch using the original jobs, let
$R_t=\min\{(kn_t)^{d/2},k^d\}$. The live grids take
$O_m(\max_t R_t)$ words, and the input and recovery records take
$O_m(n+\sum_t n_tR_t)$ words. The very-large-instance branch uses
at most its $O_m(n\log(2n))$ time bound in space. Checkpointing
may reduce storage of historical records at the expense of
recomputing transitions; we do not claim a sharper time--space
trade-off here.

\paragraph{Comparison of running times.}
Table~\ref{tab:comparison} compares the principal bounds after sorting.
All rows refer to $(1+\varepsilon)$-approximation for a fixed number of
machines, except the pseudopolynomial exact algorithms discussed below.
The comparison with Bringmann, D\"urr, and W\k{e}grzycki is with their
stated bound for identical machines; their theorem does not cover
arbitrary speeds. Write $J=\log_2(2k)$, and for $m\ge3$ use $e_d,a_d$
as defined in Theorem~\ref{th:minty}.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\textwidth}{@{}l X X@{}}
\toprule
Machine environment & Earlier FPTAS bounds & Bounds in this paper\\
\midrule
$P_2$ & $n^2k$ \cite{sahni}; $n^{3/2}\sqrt{k}$ \cite{bdw}
 & $n\min\{\sqrt{nk},k\}$; $nk^{5/8}J^5$\\
$P_m$, $m\ge3$ & $n(nk)^d$ \cite{sahni,bdw};
 $n(nk)^{d/2+\alpha}$ \cite{bdw} for any fixed $\alpha>0$
 & $n\min\{(nk)^{d/2},k^d\}$; $nk^{13d/20}J^d$\\
$Q_2$ & $n^2k$ \cite{hs}
 & $n\min\{\sqrt{nk},k\}$; $nk^{2/3}J^6$\\
$Q_m$, $m\ge3$ & $\widetilde O_m(n^{m+1}k^m)$ \cite{kk}; classical partition DP \cite{hs}
 & $n\min\{(nk)^{d/2},k^d\}$; $nk^{e_d}J^{a_d}$\\
\bottomrule
\end{tabularx}
\caption{Running-time upper bounds after sorting, suppressing the
$O$ notation and constants depending on fixed parameters. The bounds
in the last column assume our word RAM input model; either algorithm
may be used in each row. Grouping and the class-cardinality-sensitive
bound can improve these expressions further.}\label{tab:comparison}
\end{table}

Theorem~\ref{th:fullgrid} matches the two-machine bound of
\cite{bdw} and removes its arbitrarily small extra exponent $\alpha$
for $m\ge3$ in our input model. It also extends the exponent $d/2$
to arbitrary machine speeds. By the conditional lower bound stated
above, the exponent of $k$ in this theorem cannot be decreased by a
fixed positive constant if arbitrary polynomial dependence on $n$ is
allowed, unless CNF-SETH fails. This does not imply optimal dependence
on $n$.

To decide when the refined algorithms improve the simple bound,
compare their post-sorting terms. In general, the ratio of a term
$nk^a J^b$ to $n(nk)^{d/2}$ is
$k^{a-d/2}J^b/n^{d/2}$. The refined bound is asymptotically smaller
when $n=\omega(k^{2a/d-1}J^{2b/d})$. In particular:
\begin{itemize}
\item $P_2$: $n=\omega(k^{1/4}J^{10})$; this also improves the
      two-machine bound of~\cite{bdw}.
\item $P_m$ with $m\ge3$: $n=\omega(k^{3/10}J^2)$; this suffices
      to improve even the reference expression $n(nk)^{d/2}$,
      before the additional factor $(nk)^\alpha$ in~\cite{bdw}.
\item $Q_2$: $n=\omega(k^{1/3}J^{12})$.
\item $Q_m$ with $m\ge3$: $n=\omega(k^{2e_d/d-1}J^{2a_d/d})$.
      For instance, for $m=3$ we have $e_d=11/8$, $a_d=7$:
      the refined running time including sorting is
      $O(n\log(2n)+nk^{11/8}J^7)$ and the sufficient condition
      is $n=\omega(k^{3/8}J^7)$.
\end{itemize}
These comparisons concern the displayed upper bounds, not a lower
bound on the actual time of an implementation. The common sorting
term must be added to both sides. If the class sizes are highly
unequal or all small, the more precise term in Theorem~\ref{th:fullgrid}
should be used instead of the worst-case expression $n(nk)^{d/2}$.
The simple grid also has the cap $O_m(nk^d)$ after sorting,
which is useful when $n>k$. The four refined accuracy exponents
are all strictly smaller than $d$; thus for growing $k$ their
post-sorting bounds beat this cap. The algorithms can choose
the better bound before executing the corresponding dynamic program.
For example, for fixed $m$ the powers in these expressions have
fixed rational exponents: replace logarithms by their integer
ceilings and compare after raising both sides to a common fixed
integer power. The operands are short; a constant-factor dyadic
upper estimate also suffices. These are asymptotic comparisons,
not a prediction of practical crossover points. The factors
$J^5,J^6$ and $J^{a_d}$ and the more elaborate data structures in
the refined schemes can be substantial. The simple grid algorithm
is therefore the natural first implementation.

\subsection{Ideas and further results}

\paragraph{A quadratic score for partial assignments.}
An optimum suffix with weights $Y_i$ adds $\sum_i U_iY_i$ to the
cost of a prefix with machine completion times $U_i$. Hence keeping
only a lowest-cost prefix at a rounded time vector can lose an amount
linear in the rounding error. Instead, we keep at each query a prefix
minimizing its actual cost plus a squared-distance penalty. For
analysis, the unknown optimum suffix determines an ideal query.
When a job is appended to the comparison schedule, this query is
translated by an explicitly computable vector depending only on the
job and the machine to which it is assigned (its \emph{receiver}).
We offer the actual extended prefix at all neighboring grid points. An unbiased choice of a neighbor, used only
in the proof, introduces an expected cost proportional to the square
of the grid spacing, rather than its first power. The deterministic
algorithm tries every neighbor and keeps the best actual partial
schedule (called a \emph{history}), including its recovery pointer. Section~\ref{sec:fullgrid} gives the complete
algorithm and explains how to pass between the density classes.

\paragraph{Updating many loads at once.}
Consider two identical machines. If we assign several consecutive
jobs to the first machine, its load increases by the total work of
these jobs. Rounding the load after
every addition can waste accuracy. Instead, we can shift the entire
set of load values by the same amount. We also keep a copy for the
other machine. This makes changes of machine important, since they
are the steps at which a partial schedule may need to move between
the two sets of values.

Consecutive jobs in Smith order may alternate between machines
many times. We group jobs of similar density
and compare jobs of similar size within each group. When the two
machine loads differ substantially, we can often exchange several
of these jobs at once. If too many changes were necessary, such an
exchange would decrease the cost of an optimum. When the loads are
close, we can afford finer rounding over a shorter interval. On more
machines the same distinction applies to groups of machines with
similar loads. The analysis uses an optimum to count the changes.
The algorithms try the relevant choices without knowing that optimum.

\paragraph{Combining jobs of equal density.}
For a set of jobs of the same density, the contribution to the cost
of later jobs depends only on how much work the set assigns to each
machine. We can therefore construct lists of possible loads separately
for each density and then combine the lists. How quickly we can
search them depends on how far apart the densities are. On two
identical machines we attain~\eqref{eq:target} for a fixed number
of densities whose successive ratios are bounded away from one,
even with one further density placed arbitrarily. For a growing number
of densities we bound the search time in terms of the gaps between
them. If each density is at least $4096$ times the next smaller one,
we attain~\eqref{eq:target} regardless of the number of densities.
On three identical machines we attain it for three densities with
successive ratios bounded away from one. Both results for a fixed
number of densities also allow a constant number of exceptional jobs.

\paragraph{Other special cases.}
Theorem~\ref{th:fullgrid} already attains~\eqref{eq:target}
for bounded class cardinality on any fixed number of machines.
For two uniformly related machines Theorem~\ref{th:packed-lines}
extends this to growing classes: writing $\ell_{\max}$ for their
largest cardinality, its target time holds whenever
$\sqrt{\ell_{\max}}\log(2\ell_{\max})=O(\log(2k))$, in particular
if $\ell_{\max}=O((\log(2k)/\log\log(4k))^2)$. Preliminary grouping reduces the effective number of jobs in the
second term of all four refined bounds to
$\min\{n,\sqrt k\log(2k)\}$ for identical machines and
$\min\{n,k\log(2k)\}$ for uniformly related machines; see
Corollary~\ref{cor:grouped}.

On three machines of arbitrary speeds we also study how to complete
a partial schedule given the loads already assigned. By splitting
the remaining jobs into two sets and combining their assignments,
we can solve the entire instance exactly in $O(nk)$ time after
sorting when $3^n\le k^2$. For certain longer instances, repeated
job sizes let us build tables that answer one approximate query at
each cut within the same total time. The unrestricted approximation
bound~\eqref{eq:target} remains open.

\paragraph{Further context.}
For historical context, Kawaguchi and Kyan~\cite{kyan} established
the classical $(1+\sqrt2)/2$ guarantee for the weighted shortest
processing time list rule on identical machines. We focus here on
approximation schemes rather than constant-factor approximations.
Woeginger~\cite{woeginger} gave general conditions under which a
dynamic program yields an FPTAS. The partition framework of
Kovalyov and Kubiak~\cite{kk} includes total weighted completion
time on a fixed number of uniformly related machines, even when
the machines become available at different times. Their table
of applications gives, for fixed $m$, a bound of
$\widetilde O_m(n^{m+1}k^m)$ under polynomially bounded input
numbers. Thus both of our unrestricted bounds for $Q_m$ improve
its dependence on $n$ and $k$.

For an arbitrary number of machines, approximation schemes were
developed by Afrati et al.~\cite{afrati}, Skutella and
Woeginger~\cite{sw}, and Chekuri and Khanna~\cite{ck}. Epstein
and Levin~\cite{el} obtained an efficient polynomial-time
approximation scheme for uniformly related machines without release
dates (WADS 2025). The $2014$ preprint~\cite{elpre} also treats
release dates. In that setting
the dependence on $1/\varepsilon$ may be superpolynomial.
For two machines, a complementary line of work uses quadratic
Boolean optimization and half-product functions~\cite{halfproduct}.
Our use of quadratic expressions for scheduling costs is related to
the classical load bounds of Eastman, Even, and Isaacs~\cite{eei}
and the quadratic formulations of Skutella~\cite{skutella}.
The load-profile identity used in Section~\ref{sec:prelim}
is the integral form of the two-dimensional Gantt-chart
identity of Goemans and Williamson~\cite{gw}.

For exact scheduling, write $p_{\max}=\max_j p_j$ and
$w_{\max}=\max_j w_j$. Hermelin, Koana, and Shabtay~\cite{hks}
obtain $\widetilde O_m(P^d+w_{\max}^{m+1}p_{\max}^{4m+1})$
time for identical machines and
$\widetilde O(P+w_{\max}^2 p_{\max}^5)$ for two machines;
the tilde suppresses logarithmic factors. Bringmann et
al.~\cite[Theorem~4 and Lemma~6]{bhks} subsequently obtained
$O_m(n\min\{p_{\max},w_{\max}\}^{2d})$ time by a stronger
exchange argument and processing-time/weight duality.
The latter bound improves the classical bound when
$\min\{p_{\max},w_{\max}\}=o(\sqrt{\min\{P,W\}})$.
It beats the worst-case expression $n(nk)^{d/2}$ when
$\min\{p_{\max},w_{\max}\}=o((nk)^{1/4})$, disregarding the
common input-sort term. When using the cap $nk^d$ in
Theorem~\ref{th:fullgrid}, compare instead to
$\min\{p_{\max},w_{\max}\}=o(\sqrt k)$. In each case one can
select the smallest available upper bound before starting the
algorithm. These exact bounds concern integral job data.

Jansen and Kahler~\cite{jk} gave an earlier SETH-based lower
bound for exact two-machine scheduling: for every fixed
$\alpha>0$ there is $\delta>0$ excluding a running time
$O(2^{\delta n}(\sqrt y+P+W)^{1-\alpha})$ for deciding
whether the optimum is at most $y$, unless SETH fails.
Knop and Kouteck\'y~\cite{knopkoutecky} established
W[1]-hardness with respect to the number of machines even for
unary data, alongside fixed-parameter algorithms for other
parameter combinations, including bounded job types.
These exact complexity results do not directly rule out our
approximation schemes.

Bringmann, D\"urr, and W\k{e}grzycki derive their approximation
lower bound~\cite{bdw} from their earlier work on pseudopolynomial
lower bounds~\cite{bdwlb}, which under SETH excludes
$P^{d-\alpha}2^{o(n)}$ time for exact minimization on $m$
identical machines and any fixed $\alpha>0$.
Dhar et al.~\cite{dhar} (ESA 2026) give exact algorithms
in $O^*(m^{n/2})$ time for $m\in\{2,3\}$ identical machines,
and $O(2.755^n)$ time for an arbitrary number of identical
machines, where $O^*$ suppresses factors polynomial in the
input length. Our three-machine continuation queries adapt
their split of the Smith order to arbitrary speeds; the global
exact meet-in-the-middle bound for three identical machines
is therefore not new.

\paragraph{Organization.}
After the preliminaries in Section~\ref{sec:prelim},
Section~\ref{sec:fullgrid} develops the simple dynamic program and
its analysis. Sections~\ref{sec:twoimplicit}--\ref{sec:minty} prove
the four refined results. Sections~\ref{sec:packed-lines}--\ref{sec:many}
treat special cases on two machines and
Sections~\ref{sec:joins}--\ref{sec:triple} on three.
Section~\ref{sec:limits} discusses the remaining gap. The
geometric orders and hierarchy passes of Appendix~\ref{app:hierarchy}
are used primarily in the refined algorithms on three or more
machines. The grouping and discrepancy bounds of
Appendix~\ref{app:group} also support the simple algorithm.
The attainable-load lists of Appendix~\ref{app:lists} support
the special density-level results. Table~\ref{tab:roadmap} summarizes the results and their main
dependencies.

\begin{table}[!t]
\centering\small
\begin{tabularx}{\textwidth}{@{}l l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Result & Section & Machine environment and restriction & Main proof ingredients \\
\midrule
Theorem~\ref{th:fullgrid} & \ref{sec:fullgrid} & $P_m,Q_m$; unrestricted & Common potential; Appendix~\ref{app:group} for large $n$ \\
Theorem~\ref{th:twoimplicit} & \ref{sec:twoimplicit} & $Q_2$; unrestricted & Translated grids; fractional bins; Monge search \\
Theorem~\ref{th:smallmarks} & \ref{sec:smallmarks} & $P_2$; unrestricted & Bin search of Section~\ref{sec:twoimplicit}; exchange bounds \\
Theorem~\ref{th:weighted} & \ref{sec:weighted} & $P_m$, $m\ge3$ & Hierarchy and grouping, Appendices~\ref{app:hierarchy}--\ref{app:group} \\
Theorem~\ref{th:minty} & \ref{sec:minty} & $Q_m$, $m\ge3$ & Projection orders; Appendices~\ref{app:hierarchy}--\ref{app:group} \\
Corollary~\ref{cor:grouped} & \ref{sec:minty} & $P_m,Q_m$; unrestricted & Refined algorithms and Appendix~\ref{app:group} \\
Theorem~\ref{th:packed-lines} & \ref{sec:packed-lines} & $Q_2$; small density classes & Packed line arrays; Section~\ref{sec:twoimplicit} \\
Theorem~\ref{th:condtwo} & \ref{sec:condtwo} & $P_2$; few separated densities & Attainable-load lists, quadratic search \\
Theorem~\ref{th:many} and Corollary~\ref{cor:many} & \ref{sec:many} & $P_2$; multiple separated levels & Localized quadratic search \\
Theorem~\ref{th:windows} & \ref{sec:windows} & $P_2$; stronger separation & Overlapping windows \\
Theorems~\ref{th:join}--\ref{th:digits}; Corollary~\ref{cor:hard} & \ref{sec:joins} & $Q_3$; continuation queries & Planar queries; repeated work sizes \\
Theorem~\ref{th:triple} & \ref{sec:triple} & $P_3$; three separated densities, few exceptions & Appendix~\ref{app:lists}; quadratic search \\
\bottomrule
\end{tabularx}
\caption{Roadmap. All approximation schemes also use the cost identity and accuracy conventions of Section~\ref{sec:prelim}.}
\label{tab:roadmap}
\end{table}

\section{Loads, density classes and the cost of a schedule}\label{sec:prelim}

Write $[h]=\{1,\ldots,h\}$ for a positive integer $h$, and let $e_i$
denote the $i$th unit vector. A \emph{cut} is a position between
consecutive jobs in the current order, including the two ends of
the order. The jobs before the cut
form the prefix and those after it form the suffix. When jobs are
temporarily processed in a different order we specify the order at
the cut. We always return an assignment in Smith order.

\subsection{Two expressions for the cost}

Let $x_{ji}$ denote the fraction of the work of job $j$ assigned to
machine $i$. For an integral assignment $x_{ji}\in\{0,1\}$ with
$\sum_i x_{ji}=1$, put
\[
 L_i(v)=\sum_{j:\rho_j\ge v} p_j x_{ji},\qquad
 P(v)=\sum_i L_i(v),\qquad S=\sum_i s_i .
\]
Here $L_i(v)$ is the load measured in units of work, whereas $L_i(v)/s_i$ is a time.
The Smith-order cost equals (cf.~\cite{gw,knopkoutecky})
\begin{equation}\label{eq:profile}
 \mathcal F(x)=\frac12\sum_i\frac1{s_i}
    \left(\int_0^\infty L_i(v)^2\,dv+\sum_j p_j w_j x_{ji}\right).
\end{equation}
Indeed, two distinct jobs $j,h$ assigned to $i$ contribute
$p_jp_h\min(\rho_j,\rho_h)/s_i$ to the delay of the later one.
Expansion of the square gives this term and half the cost of each
job's own processing. The second sum supplies the other half.
We use the same expression for fractional assignments, keeping the
second sum linear. This extension is solely a tool for optimizing
and rounding partial assignments.

Write $F$ for the cost on one fastest machine. By Cauchy--Schwarz,
$P(v)^2\le S\sum_i L_i(v)^2/s_i$. For each job assigned to machine $i$, $p_jw_j\le S p_jw_j/s_i$
since $s_i\le S$. Adding these inequalities to the integrated
Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:fast}
 \OPT\le F=\tfrac12\left(\int_0^\infty P(v)^2\,dv+
                   \sum_j p_jw_j\right)\le S\OPT\le m\OPT .
\end{equation}
For a density $r>0$ this also implies
\begin{equation}\label{eq:scale-bound}
 r\left(\sum_j p_j\min(1,\rho_j/r)\right)^2
    =\frac1r\left(\int_0^r P(v)\,dv\right)^2
    \le \int_0^r P(v)^2\,dv\le 2S\OPT .
\end{equation}

The second expression concerns a cut. Let the prefix have cost $c$
and machine loads $u_i$. Fix an assignment of the suffix of cost
$c'$ when run from time zero and total weights $Y_i$ on its machines.
Concatenating the two gives cost
\begin{equation}\label{eq:affine}
                    c+c'+\sum_i u_iY_i/s_i .
\end{equation}
This holds in any prescribed order. In particular a fixed suffix
adds a function affine in the prefix loads, as in the
representative-set approach of~\cite[Section~4]{bdw}.
We will use this fact to compare candidate prefixes without
knowing the optimal suffix.

\subsection{Class scales and bounds at a cut}\label{sec:classes}

Take the least remaining density $r_t$ and collect every remaining
job of density in $[r_t,2r_t)$. Repeat until all jobs are in a
class. The bases satisfy $r_{t+1}\ge2r_t$. We process the classes
in reverse index order. An \emph{exact density level}, in contrast,
contains only jobs of one density.
For class work $P_t$ and weight $W_t$ define
\begin{equation}\label{eq:classes}
 B_t=\sum_{a\ge t}P_a+\frac1{r_t}\sum_{a\le t} W_a,\qquad
 \widehat B_t=\sum_{a\ge t}\lceil B_a\rceil+
                \frac1{r_t}\sum_{a\le t}\lceil r_a B_a\rceil .
\end{equation}
The ceilings in the second scale allow the sums to be
formed with a common unit even when the densities have different
denominators.

\begin{lemma}\label{lem:scales}
For integral processing requirements and weights,
\begin{equation}\label{eq:imp-conv}
 \sum_t r_t \widehat B_t^2+\sum_t r_t B_t^2+
 \int_0^\infty\left(\sum_{t:2r_t\ge v}B_t\right)^2\,dv=O(F).
\end{equation}
\end{lemma}
\begin{proof}
Let $z_t=\sqrt{r_t}P_t$ and extend the finite sequence by zero
outside its index set. Expanding $P(v)^2$ gives nonnegative terms;
in particular all pairs from class $t$ contribute at least
$r_t P_t^2$ to its integral. Thus $\sum_t z_t^2\le\int_0^\infty P(v)^2\,dv$.
For $a\ge t$, the coefficient of $z_a$ in
$\sqrt{r_t}\sum_{a\ge t}P_a$ is $\sqrt{r_t/r_a}\le2^{-(a-t)/2}$.
For $a\le t$, the bound $W_a\le2r_aP_a$ bounds the contribution
from $W_a/r_t$ by $2\sqrt{r_a/r_t}z_a\le2\cdot2^{-(t-a)/2}z_a$.
Consequently
\[
  \sqrt{r_t}B_t\le3\sum_a 2^{-|a-t|/2} z_a .
\]
For any integer shift $h$, the Euclidean norm of the shifted
sequence $(z_{t+h})_t$ is at most that of $(z_t)_t$. By the triangle
inequality, $\left(\sum_t r_t B_t^2\right)^{1/2}$ is at most
$3\sum_{h\in\Z}2^{-|h|/2}(\sum_t z_t^2)^{1/2}$.
The geometric sum is finite. Squaring proves $\sum_t r_t B_t^2=O(F)$.

Both ceiling arguments in~\eqref{eq:classes} are at least one:
$B_a\ge P_a\ge1$ and $r_a B_a\ge W_a\ge1$. Since
$\lceil x\rceil\le2x$ when $x\ge1$, the same shifted-sequence
argument applied to $(\sqrt{r_a}B_a)_a$ gives
$\sum_t r_t\widehat B_t^2=O(\sum_t r_t B_t^2)=O(F)$.
Finally, expand the square in the integral in~\eqref{eq:imp-conv}.
Each product $B_a B_t$ has coefficient $2\min(r_a,r_t)$, which
is at most $2\sqrt{r_a r_t}2^{-|a-t|/2}$. For a fixed difference
$h=a-t$, Cauchy--Schwarz bounds the sum of products
$(\sqrt{r_a}B_a)(\sqrt{r_t}B_t)$ by $\sum_t r_t B_t^2$.
Summing the geometric factors over $h$ proves the final bound,
and hence the lemma.
\end{proof}

Fix an integral optimum. Write $U_i$ for the work before a cut
divided by $s_i$ and $V_i$ for the remaining weight divided by
$s_i$. Set $U_i(v)=L_i(v)/s_i$ and
$H_i(v)=\int_0^v U_i(y)\,dy$. At a cut at density $v$ we have
$H_i(v)=vU_i+V_i$, including a cut within a tie.
\begin{lemma}\label{lem:move}
For job $j$ on $i$ and any machine $l$,
\[
 H_i(\rho_j)-H_l(\rho_j)\le w_j/s_l .
\]
At every cut in class $t$, including the two endpoints,
$U_i\le B_t$ and $V_i\le 2r_tB_t$.
\end{lemma}
\begin{proof}
For a job $j$ assigned to machine $i$, its own cost and the
pairwise interaction terms in~\eqref{eq:profile} together contribute
$p_j H_i(\rho_j)$ to the cost decrease when it is removed. If it is
inserted on a different machine $l$, the increase is
$p_j H_l(\rho_j)+p_jw_j/s_l$; the second term is its own processing
cost. Optimality and $p_j>0$ therefore imply the first inequality.
When $l=i$ the inequality is immediate.

For the remaining assertions define
$G(v)=\sum_h p_h\min(v,\rho_h)$. Inserting $j$ on a fastest machine
costs at most $p_jG(\rho_j)$, since the total includes all jobs,
including $j$ itself. If $i$ is not a fastest machine, optimality
implies $H_i(\rho_j)\le G(\rho_j)$ for every job on $i$.
If the prefix on $i$ is nonempty, use its last job $j$. Every job
on that prefix has density at least $\rho_j$, so
$H_i(\rho_j)\ge\rho_j U_i$. Also $\rho_j\ge r_t$. The function
$G(v)/v=\sum_h p_h\min(1,\rho_h/v)$ is nonincreasing, and
$G(r_t)/r_t\le B_t$ by the class definition. It follows that
$U_i\le G(\rho_j)/\rho_j\le B_t$. If the suffix on $i$ is nonempty,
use its first job $j$. All its suffix densities are at most
$\rho_j$, so $H_i(\rho_j)\ge V_i$. Since $\rho_j\le2r_t$ and
$G$ is nondecreasing, $V_i\le G(2r_t)\le2r_t B_t$.
The bounds hold trivially for an empty prefix or suffix. On a fastest
machine they also follow directly from the total prefix work and
suffix weight at a cut in class $t$.
\end{proof}

\subsection{Arithmetic and accuracy}

For the unrestricted results, rational processing requirements and weights can each
be divided by the smallest value of their kind, multiplied by $32k$
and rounded up. After undoing the two common scale factors, each
fixed schedule in its specified order costs between its original
cost and $(1+1/(32k))^2$ times that cost. Running the algorithm with
accuracy $1/(2k)$ gives the required guarantee since
$(1+1/(32k))^2(1+1/(2k))\le1+1/k$. Speeds can be kept as ratios.
We may restore the original Smith order at the end. Conditions on
density levels refer to the integer instance on which the algorithm
is run; the rational reduction need not preserve exact equalities
between densities. A bounded class-cardinality assumption is preserved
up to a constant factor, as explained in Section~\ref{sec:packed-lines}. Exact statements use the original integer
data, or data for which common denominators can be cleared within
the stated word bound.

We often use an internal parameter $K=\Theta_m(k)$, with the
multiplier large enough that an additive error $O_m(F/K)$ fits
the approximation budget by~\eqref{eq:fast}. A larger fixed
multiplier also covers all lower thresholds on $K$ in the proofs.
A dyadic number is an integer times an integer power of two.
Scales specified up to constant factors by fixed rational powers
of short positive numbers can be rounded to powers of two by
doubling and comparison of fixed integer powers. Inequalities
requiring a particular direction of rounding use the corresponding
neighbor. When a relation such as $\delta^2=\sigma/K$ defines an
ideal scale, the algorithm may use a dyadic value within a factor
two below that scale, with the same value throughout the construction.
Only constant factors in estimates are affected.

All fixed lower thresholds on $K$ in asymptotic estimates
are enforced by choosing the multiplier in $K=\Theta_m(k)$
sufficiently large. This applies, for example, when a term
$o(\lambda B)$ must fit inside a grid radius. It changes no
exponent in the claimed running times.

All algorithms store enough information to recover a schedule.
An entry either records the preceding entry and its decision or
identifies a group of decisions that can be recovered together.
Tracing the winning entry backwards and then listing the assigned
jobs in Smith order yields the output. Random choices, fractional
comparison schedules, and information about an optimum used to
analyze a table do not enter its deterministic construction.

\subsection{Counting consecutive blocks}
\label{sec:block-count}
The refined algorithms subdivide a density class into consecutive
blocks in decreasing density order. A block of work $M_G$ and
density span $\Delta_G$ is required to satisfy some or all of a
work cap, a density-span cap, and a product cap. The following
elementary counting principle will be used with different caps.

\begin{lemma}\label{lem:block-count}
Let the jobs have total work at most $B$. Greedily form maximal
consecutive blocks subject to $M_G\le M_0$,
$\Delta_G\le D_0$ and $M_G\Delta_G\le A_0$, allowing an oversized
singleton and allowing omission of a cap. Given $f$ disjoint
consecutive portions of the job order whose total density width
is $w$, the number of blocks they meet is
\[
 O\left(f+\frac{B}{M_0}+\frac{w}{D_0}
                     +\sqrt{\frac{Bw}{A_0}}\right),
\]
with the term corresponding to an omitted cap set to zero.
Portions are specified by cuts, including within density ties.
\end{lemma}
\begin{proof}
Charge the two boundary blocks of each portion and, if needed,
one unpaired block to that portion. Pair the remaining whole
blocks consecutively. By maximality every pair violates at
least one cap; this is also true if either block is an
oversized singleton. Attribute the pair to any violated cap.
The pairs have disjoint job sets, so their total work is at
most $B$. Their density intervals have disjoint interiors
within the portions, so their spans sum to at most $w$.
The work and span caps therefore bound the corresponding
pair counts by $B/M_0$ and $w/D_0$ respectively.
A pair violating the product cap contributes more than
$\sqrt{A_0}$ to the sum of the square roots of its work-span
products. By Cauchy--Schwarz this sum is at most $\sqrt{Bw}$.
Adding the boundary blocks and twice the pair counts
proves the bound.
\end{proof}

\subsection{Notation and units}
\label{sec:notation}
Table~\ref{tab:notation} records the notation that is used across
the algorithms. Parameters specific to an individual algorithm
are defined in that algorithm. In particular $B$ denotes $B_t$
and $C$ denotes $\widehat B_t$ when a single density class is
under consideration; these are not the number of density levels.
At the start of a normalized calculation we state its units,
and restore the original units before giving table coordinates.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\textwidth}{@{}l X@{}}
\toprule
Symbol & Meaning \\
\midrule
$n,m,d$ & Number of jobs, number of machines, and $d=m-1$ \\
$p_j,w_j,\rho_j$ & Work, weight, and density $\rho_j=w_j/p_j$ of job $j$ \\
$s_i,S$ & Speed of machine $i$ (maximum speed one), and $S=\sum_i s_i$ \\
$k,K,J$ & $k=\lceil1/\varepsilon\rceil$, internal accuracy $K=\Theta_m(k)$, $J=\log_2(2K)$ in algorithm analyses \\
$F,\OPT$ & Cost on one fastest machine, and optimal cost \\
$r_t,n_t,P_t,W_t$ & Base density, cardinality, total work, and total weight of class $t$ \\
$B_t,\widehat B_t$ & Class scales in~\eqref{eq:classes} \\
$N$ & Number of exact density levels in Sections~\ref{sec:condtwo}--\ref{sec:many} (local parameters elsewhere) \\
$G,M_G,\Delta_G$ & Consecutive block, its total work and density span \\
$U,V$ & Prefix completion times, suffix weights divided by speed \\
$\bar U,\langle\cdot,\cdot\rangle_s$ & Speed-centered time vector and speed-weighted inner product (Section~\ref{sec:fullgrid}) \\
$\gamma,x,x^*,Z$ & Inverse base density, query, ideal query, and offset $Z=x-x^*$ \\
$f,g,\Psi$ & Actual prefix cost, excess on completing with the comparison suffix, and comparison potential \\
$\delta,b,\lambda,L$ & Local size, block, hierarchy or exchange parameters, specified separately in each algorithm \\
\bottomrule
\end{tabularx}
\caption{Common notation. Local uses of other letters are introduced at the relevant calculation.}
\label{tab:notation}
\end{table}

\section{A dynamic program with one grid per density class}\label{sec:fullgrid}

In this section we prove Theorem~\ref{th:fullgrid}.

We first give an algorithm that uses neither a geometric representative
set nor a change of the job order. It is particularly useful when the
number of jobs is small relative to the required accuracy. It also
introduces the main comparison argument used in the subsequent sections.
Assume integral data as in Section~\ref{sec:prelim}; apply the rational
reduction there if necessary. Let $K$ be a power of two between $C_m k$
and $2C_m k$, where the constant is chosen sufficiently large below.
If $n\ge K^{d+4}$, use Lemma~\ref{lem:large-n}, including its grouping
and recovery, in $O_m(n\log(2n))$ time. In the rest of the proof
$n<K^{d+4}$. By the input bound there are then $O_m(\log(2K))$
nonempty classes. For class $t$, let $n_t\ge1$ denote its number of jobs.

\subsection{The states and transitions}

Put $S=\sum_i s_i$ and, for $a\in\R^m$, write
$\bar a=a-\bigl(\sum_i s_i a_i/S\bigr)\mathbf{1}$, where
$\mathbf{1}$ is the all-one vector. The centered vectors form the
$d$-dimensional subspace $E=\{a: \sum_i s_i a_i=0\}$. Use the inner
product $\langle a,b\rangle_s=\sum_i s_i a_i b_i$ and norm
$\|a\|_s=\sqrt{\langle a,a\rangle_s}$. Fix an orthogonal basis
$v_1,\ldots,v_d$ of $E$ as follows. For $1\le l\le d$, put
$S_l'=\sum_{i>l}s_i$ and
\[
 v_l=\frac{S_l'e_l-s_l\mathbf{1}_{\{l+1,\ldots,m\}}}{s_l+S_l'}.
\]
Here $e_i$ denotes the $i$th standard unit vector and
$\mathbf{1}_A$ is the indicator vector of a machine set $A$.
The speed-weighted mean of $v_l$ is zero, and $v_l$ is constant
on the support of every subsequent vector. Thus the vectors are
orthogonal, and each has positive squared norm
$s_lS_l'/(s_l+S_l')\le s_l\le1$. The coefficient of a vector $a$ on this
basis is $a_l-\sum_{i>l}s_i a_i/S_l'$; in particular this coefficient
is unchanged by centering $a$.

In class $t$, put $\gamma_t=1/r_t$, $L_t=\min\{K,\lceil\sqrt{K n_t}\rceil\}$
and $h_t=B_t/L_t$. Use the finite grid
\[
 \mathcal G_t=\left\{\sum_{l=1}^d j_l h_t v_l:
                               j_l\in\Z,\ |j_l|\le5L_t\right\}.
\]
One table entry at $x\in\mathcal G_t$ is either empty or stores an
actual assignment of the jobs processed so far, represented by its
cost $f$, the vector of their machine completion times $U$ (with no
idle time) and a pointer to the preceding decision. At a given query
$x$ compare entries by the score
\begin{equation}\label{eq:base-score}
              Q_\gamma(f,U;x)=f+\frac{\|\bar U-x\|_s^2}{2\gamma}.
\end{equation}
Figure~\ref{fig:grid-offers} illustrates an update of the
query positions. The query is not a rounded version of $U$: a single actual assignment
may occupy several entries. The score balances the cost already
incurred and a quadratic penalty that will allow later jobs to be
appended with small error.

For job $j$, let
\[
 d(j,i)=(p_j+\gamma_t w_j)(e_i/s_i-\mathbf{1}/S)
\]
for machine $i$. Make a new empty table. From each occupied query
$x$ try each machine $i$, and append $j$ to that machine. The new
cost is $f+w_j(U_i+p_j/s_i)$; the new vector is $U+(p_j/s_i)e_i$.
Offer this history at each neighboring grid corner of $x+d(j,i)$,
using floor and ceiling indices on every axis. Ignore corners outside
$\mathcal G_t$. At each destination keep the offer of minimum score
\eqref{eq:base-score}, breaking ties deterministically.

At the boundary from a class with parameter $\gamma$ to the next,
with $\gamma'\ge2\gamma$, transfer to the new grid as follows. For
$x$ in the new grid choose the occupied old query $y$ minimizing
\begin{equation}\label{eq:base-transfer}
 Q_\gamma(f_y,U_y;y)+\frac{\|x-y\|_s^2}{2(\gamma'-\gamma)}.
\end{equation}
Store its history at $x$, without changing that history. This does
not require comparing every pair of grid positions. Orthogonality
makes the second term a sum of $d$ one-dimensional squares.
Minimize successively along each axis, carrying the original winning
index. In one dimension the objective is $a_y+c(x-y)^2$ for a fixed
$c>0$. Subtract $cx^2$ to obtain lines of slope $-2cy$ in sorted
order. Insert them into a lower envelope, deleting the last line
whenever its intersection with the incoming line is no later than its
starting point. Once inserted or removed, a line costs constant time.
A scan in the order of the new queries finds all minima. This is the
separable squared-distance transform~\cite{fh}; details also appear
in Appendix~\ref{app:contrast}. Empty slices produce no candidates.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{0.85mm}
\begin{picture}(145,56)
\put(62,8){\line(1,0){36}}
\put(62,44){\line(1,0){36}}
\put(62,8){\line(0,1){36}}
\put(98,8){\line(0,1){36}}
\put(62,8){\circle*{2}}
\put(98,8){\circle*{2}}
\put(62,44){\circle*{2}}
\put(98,44){\circle*{2}}
\put(80,26){\circle*{2}}
\put(100,26){\makebox(0,0)[l]{$x+d(j,i)$}}
\put(80,26){\line(1,0){18}}
\put(80,26){\vector(-1,-1){17}}
\put(80,26){\vector(1,-1){17}}
\put(80,26){\vector(-1,1){17}}
\put(80,26){\vector(1,1){17}}
\put(20,26){\circle*{2}}
\put(17,19){\makebox(0,0){$x$}}
\put(21,26){\vector(1,0){58}}
\put(45,31){\makebox(0,0){translation}}
\put(80,3){\makebox(0,0){neighboring corners}}
\put(80,50){\makebox(0,0){destination grid cell}}
\end{picture}
\caption{One transition in two query coordinates. Translate the
old query by the job-dependent vector and offer the extended
history at all four corners of the destination cell. The
comparison proof chooses an unbiased corner; the algorithm
tries every corner. The old grid is not drawn.}
\label{fig:grid-offers}
\end{figure}

\paragraph{Algorithm in execution order.}
\begin{enumerate}
\item Sort the jobs by density; normalize the speeds, compute $F$ and
      the classes and their scales. Set $K$. If $n\ge K^{d+4}$, use
      the grouped algorithm in Lemma~\ref{lem:large-n} and return.
\item Construct the grid for the first class and initialize every
      entry with the empty assignment and cost zero.
\item Visit the classes in decreasing order of density. In each class
      process its jobs in Smith order, performing the above update for
      each job. Between consecutive classes apply~\eqref{eq:base-transfer}.
\item Take the occupied entry of least \emph{actual cost} at the final
      cut, not of least score. Follow its pointers to assign all jobs
      and schedule each machine in Smith order. If no entry exists,
      return the fastest-machine schedule (the proof below shows that
      this contingency cannot occur with the chosen constant).
\end{enumerate}
In particular the algorithm never computes an optimum, its suffix
weights, a random rounding, or a probability.

\paragraph{Example.}
Take two identical machines and two jobs with
$(p_1,w_1)=(2,6)$ and $(p_2,w_2)=(1,2)$. Both jobs belong to
the class with base $r=2$, so $\gamma=1/2$. In the single-axis
basis $v_1=(1/2,-1/2)$, the query coefficient is a difference
of two coordinates. For the optimum assigning the first job
to machine 1 and the second to machine 2, the ideal query
coefficient is initially $-(6-2)/2=-2$. Appending the first
job translates it by $2+6/2=5$, giving coefficient $3$.
For illustration, at query $x=3v_1$ after the first job, the
two possible histories both have actual cost $12$, but their
centered times are $2v_1$ and $-2v_1$. Since
$\|v_1\|_s^2=1/2$, their scores are $12+1/2$ and
$12+25/2$, respectively. It is the first history that is
preferred by the quadratic score. Appending the second job
to machine 2 translates the ideal coefficient by $-(1+2/2)=-2$,
ending at coefficient $1$, the final time difference.
The actual final cost is $12+2=14$. This example illustrates
the ideal translations and score comparison; the actual
algorithm offers histories at the neighboring grid points,
without knowing the ideal query.

\subsection{A common comparison argument}
\label{sec:potential-framework}

We formulate the argument also for the one-dimensional fractional
table of Section~\ref{sec:twoimplicit}. Consider all histories at a
cut with the same processed job set. Let $a$ be a vector describing
a history (for example $a=\bar U$), in a fixed inner-product space
with norm $\|\cdot\|$. Let $f$ be its prefix cost, and fix a
comparison history $a^*,f^*$ and a comparison suffix. Suppose
completing a history by this suffix gives excess
$g=f-f^*+\langle a-a^*,v\rangle$ over the comparison cost.
The vector $v$ depends only on the suffix. In the scheduling
application $a=\bar U$, $v=\bar V^*$, and the inner product is the
speed-weighted one; the affine identity follows from~\eqref{eq:affine}.
For a class parameter $\gamma>0$ define
$x^*=a^*-\gamma v$ and $Z=x-x^*$ at query $x$. Define
$Q_\gamma(f,a;x)=f+\|a-x\|^2/(2\gamma)$ and
\begin{equation}\label{eq:base-potential}
 \Psi=g+\frac{\|a-a^*-Z\|^2}{2\gamma}.
\end{equation}

\begin{lemma}[Comparison by quadratic scores]\label{lem:grid-potential}
For the setting just described:
\begin{enumerate}
\item At a fixed cut and query,
\begin{equation}\label{eq:potential-identity}
 \Psi=Q_\gamma(f,a;x)-f^*
             +\langle Z,v\rangle-\frac\gamma2\|v\|^2.
\end{equation}
Thus a candidate whose score is within $\eta\ge0$ of a specified
offer has potential within $\eta$ of that offer.
\item Suppose that appending the comparison decision to a history
preserves $g$ and $a-a^*$, and translates the ideal query by $d'$.
Round $x+d'$ to a query with offset $Z+e$ (a conversion at the
same cut uses $d'=0$). If the selected score is within $\eta$
of the offered score, then the conditional expected potential
increase is at most
\begin{equation}\label{eq:general-charge}
 \frac{\E[\|e\|^2\mid\mathcal H]}{2\gamma}
 -\frac{\langle a-a^*-Z,\E[e\mid\mathcal H]\rangle}{\gamma}
 +\E[\eta\mid\mathcal H],
\end{equation}
where $\mathcal H$ is the history before the rounding. For
unbiased rounding the middle term is zero.
\item At a class transfer let $\gamma'>\gamma$ and keep the
same suffix. If the selected score at $x'$ is at most
$Q_\gamma(f,a;x)+\|x'-x\|^2/(2(\gamma'-\gamma))+\eta$,
then the potential increases by at most
\begin{equation}\label{eq:base-boundary}
 \frac{\|Z'-Z\|^2}{2(\gamma'-\gamma)}+\eta.
\end{equation}
For $\gamma'\ge2\gamma$, the first term is at most
$2\|Z'\|^2/\gamma'+2\|Z\|^2/\gamma$.
\end{enumerate}
All three statements allow a history from a different processing
order if the processed job set, comparison suffix and query agree.
\end{lemma}
\begin{proof}
Since $a-x=a-a^*-Z+\gamma v$, expand the square in the
score. The linear term is $\langle a-a^*,v\rangle-\langle Z,v\rangle$.
Substituting the expression for $g$ yields~\eqref{eq:potential-identity}.
Only $Q_\gamma$ depends on the selected history.

For the next statement first append the comparison decision.
The completed assignment has not changed, so the excess and
the difference of state vectors are unchanged by assumption.
Write $A_0=a-a^*-Z$. The new squared term before selection
is $\|A_0-e\|^2=\|A_0\|^2-2\langle A_0,e\rangle+\|e\|^2$.
Take conditional expectations and use the first statement for
the selection loss. In a conversion, no job is appended and the
same calculation applies.

For a transfer, completion of the square gives for any
history with vector $a$
\[
 Q_{\gamma'}(f,a;x')\le Q_\gamma(f,a;x)
                      +\frac{\|x'-x\|^2}{2(\gamma'-\gamma)}.
\]
The new ideal query is $a^*-\gamma'v$, so
$x'-x=Z'-Z-(\gamma'-\gamma)v$. Insert this equality and
apply~\eqref{eq:potential-identity} at the two cuts.
The terms involving $v$ cancel. Finally,
$\|Z'-Z\|^2\le2(\|Z'\|^2+\|Z\|^2)$ and
$\gamma'-\gamma\ge\gamma'/2$ and $\gamma'-\gamma\ge\gamma$
give the displayed upper bound. This proves the lemma.
\end{proof}

\paragraph{Finite grids and stopping.}
Define the rounded path first on all infinite lattices. Stop
at the first missing destination, evaluating the offered history
at its formal position before selection, or at an earlier
designated failure test. Keep that potential fixed thereafter.
The event of reaching a step is determined before its rounding,
so the conditional inequalities hold through the stopping step.
For zero-mean increments, expanding the square gives the
second-moment bound
$\E\|Z\|^2\le\|Z_0\|^2+\sum\E\|e\|^2$
also for a stopped path. Contributions at class boundaries
on surviving paths are bounded by the unrestricted second
moments. For biased increments one instead uses the drift
term in~\eqref{eq:general-charge}; a variance estimate alone
does not suffice.

Suppose the comparison cost is at most $\OPT+E_0$ and every
history completed with its comparison suffix is feasible.
Then $\Psi\ge-E_0$. If the stopped-or-final potential has
expectation at most $E_1$ and the probability of reaching
the final cut is at least $p_0>0$, there is a surviving final
history of cost at most
\begin{equation}\label{eq:survival-conclusion}
 \OPT+\frac{E_0+E_1}{p_0}.
\end{equation}
Indeed $\Psi+E_0$ is nonnegative, so its conditional mean on
survival is at most $(E_0+E_1)/p_0$, and final excess over the
comparison is bounded by $\Psi$. This last argument requires
a lower bound on the potential at \emph{every} stop. For a
fractional comparison objective the same conclusion applies
relative to that objective if the appropriate lower bound
holds; integral rounding and any objective modification
must be charged separately.

\subsection{Correctness and error of one transition}

Every occupied entry represents a feasible prefix assignment, since
initialization, job updates and class transfers are the only ways to
create entries. Fix a global optimum in Smith order for the analysis.
At a cut let $U^*$ be its prefix completion times and let $V_i^*$
be the total weight of its remaining jobs on machine $i$, divided by
$s_i$. By Lemma~\ref{lem:move}, within class $t$ one has
$0\le U_i^*\le B_t$ and $0\le V_i^*\le2r_t B_t$.
Define the ideal query
\[
 x^*=\bar U^*-\gamma_t\bar V^* .
\]
Each coefficient on the fixed basis is in $[-3B_t,3B_t]$ by the
formula for coefficients. Appending a job to machine $i$ changes
$U_i^*$ by $p_j/s_i$ and $V_i^*$ by $-w_j/s_i$, hence the ideal
query translates by exactly $d(j,i)$.

For each history complete its prefix by the fixed optimum suffix.
By~\eqref{eq:affine}, the excess is
$g=f-f^*+\langle\bar U-\bar U^*,\bar V^*\rangle_s$.
This excess is nonnegative because the completed history is
feasible. Thus Lemma~\ref{lem:grid-potential} applies with
$a=\bar U$, $a^*=\bar U^*$ and $v=\bar V^*$. Appending the
comparison job to both prefixes preserves the difference of
their time vectors and does not change the completed assignments.
Consequently it preserves $g$.

For comparison, start at a nearest grid query to $x^*$ at the first
cut of each class. Follow the optimum's receiver for each subsequent
job. On the infinite lattice, round the translated query to neighboring
corners independently along the axes, choosing the two probabilities
that give the unrounded coefficient as their mean. If a coefficient
is already a multiple of $h_t$, use it with probability one. In either
case the new offset is $Z+e$, where $e$ is the rounding error, with
$\E[e\mid\text{past}]=0$ and
$\E\|e\|_s^2\le m d h_t^2$.
There is also a useful bound for very small translations. If an axis
translates by $a$, the variance of its rounding error equals
$b(h_t-b)$, where $b\in[0,h_t)$ is the residue of $a$ modulo
$h_t$. It is at most $h_t|a|$, since for $|a|\ge h_t$ the
claim follows from the quadratic bound, and for $|a|<h_t$
one of $b,h_t-b$ is $|a|$. On the comparison schedule the
absolute sum of the translation coefficients along any fixed
axis in the class is at most $3m B_t$: each coefficient for a
job on $i$ has magnitude at most $(p_j+\gamma_t w_j)/s_i
\le3p_j/s_i$, and the total work on $i$ in the class divided
by its speed is at most $B_t$ by Lemma~\ref{lem:move}.
Consequently for each axis the cumulative conditional variance
is bounded both by $n_t h_t^2$ and by $3m B_t h_t$. With our
choice of $L_t$, the smaller of these quantities is
$O_m(B_t^2/K)$.

By Lemma~\ref{lem:grid-potential}, the conditional expected
potential increase per update is at most
$\E[\|e\|_s^2\mid\text{past}]/(2\gamma_t)$. Summing the variance
bounds in this class gives $O_m(r_tB_t^2/K)$. At a class
boundary choose the nearest new query to the new ideal query.
The transfer rule~\eqref{eq:base-transfer} meets the hypothesis
of part 3 of the lemma with $\eta=0$; its charge is
bounded by~\eqref{eq:base-boundary}.

\subsection{Why the finite grids suffice}

The preceding comparison was defined on infinite lattices. The algorithm
only stores the finite grids, so it remains to show that at least one
comparison path with small error stays inside all of them. At class start
each offset coefficient has magnitude at most $h_t/2$. For any one axis,
its subsequent increments have conditional mean zero and absolute value
at most $h_t$. Hence the squared coefficient at the end of at most
$n_t$ steps, including when stopped at the first crossing of $B_t$,
has expectation at most
$h_t^2+\min\{n_t h_t^2,3m B_t h_t\}=O_m(B_t^2/K)$.
Indeed, expand the square after each step; the cross term has
conditional expectation zero, and after stopping all increments are
zero. On the event of a crossing the stopped square is at least
$B_t^2$. Markov's inequality bounds the crossing probability by $O_m(1/K)$.
As the ideal coefficients have absolute values at most $3B_t$ and the
grid radius is $5B_t$, a path that does not cross $B_t$ is contained
in the grid at every cut. A union bound over the $d$ axes and the
$O_m(\log(2K))$ classes bounds the probability of any exit by
$O_m(\log(2K)/K)$. Choose the fixed multiplier in $K$ such that this
is at most one half, for all $k\ge1$. This argument uses the unbounded
rounding process, whose query sequence depends only on the comparison
assignment and the random corner choices, not on the stored histories.

Stop the comparison at its first missing destination, evaluating its
potential using the offered history at that formal corner before
selection. After stopping keep the potential unchanged. The one-step
conditional inequalities remain valid through the stopping step, since
whether a step is reached is determined before its rounding. The
potential is nonnegative even at a missing corner: the offered history
completed with the fixed suffix is an actual feasible assignment.
At a class transfer the old offset squared on surviving paths is bounded
in expectation by its unrestricted second moment; the new offset is a
nearest-grid difference. Thus in~\eqref{eq:base-boundary} both
expected contributions are bounded by $O_m(r_t B_t^2/K)$ in their
respective classes. The same second-moment calculation and initial
potential bound give
\begin{align*}
 \E[\Psi_{\mathrm{stopped\ or\ final}}]
 &\le O_m\left(\sum_t r_t
     (h_t^2+\min\{n_t h_t^2,3mB_th_t\})\right)\\
 &\le O_m\left(\frac1K\sum_t r_t B_t^2\right)
  =O_m(F/K).
\end{align*}
The final equality uses Lemma~\ref{lem:scales}.
Apply~\eqref{eq:survival-conclusion} with $E_0=0$,
$E_1=O_m(F/K)$ and $p_0=1/2$. Hence at least one surviving
path ends at an entry of cost at most $\OPT+O_m(F/K)$. The algorithm
returns an entry of no larger actual cost. No probability appears in
its execution. Because $F\le m\OPT$ by~\eqref{eq:fast}, taking the
constant in $K$ large enough yields $(1+\varepsilon)\OPT$.

\subsection{Running time and arithmetic}

The number of entries within class $t$ is $(10L_t+1)^d=
O_m(\min\{(K n_t)^{d/2},K^d\})$. Denote this entry bound by $R_t$.
There are at most $m2^d$ offers from an entry for one job, each
taking constant word time for fixed $m$. Thus the $n_t$ job
updates cost $O_m(n_tR_t)$ operations.
For a transfer between classes $t$ and $t'$, the intermediate arrays
have a mixture of old and new axes; each has at most
$O_m(\max\{R_t,R_{t'}\})$ entries. Each of the $d$ line
passes costs linear time in the sizes of these arrays. Summing over
adjacent classes costs at most $O_m(\sum_t R_t)$, which is covered
by the job-update cost since $n_t\ge1$. The live arrays use
$O_m(\max_t R_t)$ words; keeping immutable recovery records
requires at most $O_m(\sum_t n_t R_t)$ additional words.
Sorting and recovery cost $O_m(n\log(2n))$; finding the integer
square roots $L_t$ by bisection costs $O(\log(2nk))$ per class,
which is covered by the stated bound. Speeds have short rational
representations; their fixed products give a common denominator for
all machine times and costs. The basis, class scales, grid indices,
translations and score comparisons each involve only a bounded number
of short factors, not a product over all jobs. The line intersections
are computed from their defining lines, not from previous intersections.
All word operations therefore satisfy the specified input model.

Together with the large-instance branch, the running time is
\[
 O_m\left(n\log(2n)+\sum_t n_t\min\{(kn_t)^{d/2},k^d\}\right)
\]
which is $O_m(n\log(2n)+n\min\{(nk)^{d/2},k^d\})$ using $\sum_t n_t=n$. This proves Theorem~\ref{th:fullgrid}.\qed

For example, with three machines, the grid has two axes and the
running time is $O(n\log(2n)+\sum_t n_t\min\{kn_t,k^2\})$.
With two machines the corresponding term after sorting is
$\sum_t n_t\min\{\sqrt{kn_t},k\}$. If there are at most
$\ell_{\max}$ jobs per class, then
$\sum_t n_t^{1+d/2}\le n\ell_{\max}^{d/2}$; in particular the target
bound~\eqref{eq:target} holds for any fixed number of jobs per class
and any fixed number of uniformly related machines. The remaining
sections improve the dependence on the class cardinalities for arbitrary
instances.

\section{An implicit update for two arbitrary speeds}
\label{sec:twoimplicit}

In this section we prove Theorem~\ref{th:twoimplicit}.

The construction makes one transition for an entire \emph{bin},
a set of jobs whose processing requirements lie in a specified
interval of sizes. It allows fractional assignments inside the bin
but requires the number assigned to the slower machine to be integral.
A sweep through the sorted events at which a pair of jobs exchanges
its relative position produces a sequence of orderings from which we can recover
a minimizer for any count. The orderings share a single list, so
we need no separate partial schedule for each version, predecessor
and query. The integer counts are
needed to recover a schedule with small error. A second ingredient
is an exchange involving two groups of swaps, to control the number
of bins in which both machines are necessary.

\paragraph{Algorithm in execution order.}
\begin{enumerate}
\item Normalize the two speeds and choose the accuracy parameter $K$.
      Use the fastest machine if the smaller speed is below $1/K$;
      otherwise use the small-speed procedure of
      Section~\ref{sec:slow} when applicable.
\item In the remaining speed range, sort into density classes and
      construct the blocks, size bins, and translated grids described
      below. Initialize the table by the empty assignment.
\item Process the blocks in order. Update a singleton directly.
      For a bin, compute the lower envelopes and the sequence of
      orders of its jobs; use the search of
      Section~\ref{sec:imp-grid} and the implicit representation
      below to compare the possible predecessors and integral counts.
      Save the winning predecessor and, where necessary, the
      fractional decision. At a class boundary transfer the table
      using the quadratic comparison score.
\item Choose a cheapest final history. Recover it and replace its
      fractional decisions by integral decisions as described in
      Section~\ref{sec:imp-recovery}; finally apply Smith's rule to
      the jobs on each machine.
\end{enumerate}
The exchange arguments below bound the error of this procedure.
The procedure itself does not identify which exchanges an optimum
would perform, or which bins require both machines.

\paragraph{Table entries.}
A table is indexed by the cut, the grid (level and label), and
the query index on that grid. Each nonempty entry contains the
actual slow-machine work $u$, the accumulated modified
fractional cost $C$ (stored to the precision specified in
Section~\ref{sec:imp-recovery}), and a record identifying its
predecessor and the update's decision. The fast work equals
the known total prefix work minus $u$. A counted-bin decision
is represented by a bucket, count, persistent order version
and, if needed, one interpolation parameter. An unrestricted
list decision is specified by the filled work; the key
order can be reconstructed from the predecessor load and
the input list (including the fixed tie rule). No entry stores a separate copy of the entire prefix.
The invariant is that its record describes a feasible
fractional prefix in the prescribed update order and obeys the
integral count constraint of every completed counted bin.

\subsection{Parameters, cost and allowed updates}

Let $K$ be a power of two within a constant factor above a sufficiently
large multiple of $k$ and $J=\log_2(2K)$. Denote the speeds by
$\sigma,1$ with $0<\sigma\le1$. By~\eqref{eq:fast},
$F\le(1+\sigma)\OPT$, so for $\sigma<1/K$ a fastest machine
alone suffices. Section~\ref{sec:slow} handles
$1/K\le\sigma\le K^{-1/6}$ with a single grid. We first develop
the construction for the remaining speeds.

Write $\sigma=K^{-s}$ with $0\le s\le1/6$ in the remaining
case. Set
\[
 d_0=(1+s)/2,\qquad \beta=1/3+s,\qquad
 \ell=1/12+3s/4,\qquad
 \delta=K^{-d_0},\quad b=K^{-\beta},\quad\lambda=K^{-\ell}.
\]
Thus $\delta^2=\sigma/K$, $\delta\le b=o(\lambda)$ and
$\lambda\le\sigma$. All scales can be rounded down to powers of
two with constant factors absorbed below. They are products of
fixed rational powers of $K$ and $\sigma$ and can be found by
doubling and fixed integer power comparisons, without computing $s$.

\begin{center}\small
\begin{tabularx}{0.96\textwidth}{@{}l l X@{}}
\toprule
Parameter & Value & Role \\
\midrule
$\delta$ & $K^{-(1+s)/2}$ & Work-bin width and maximum split-job work, in units of $B$ \\
$b$ & $K^{-(1/3+s)}$ & Threshold for individual large jobs \\
$\lambda$ & $K^{-(1/12+3s/4)}$ & Block cap and smallest coarse level \\
$h_f/B$ & $K^{-3d_0/2}$ & Fine grid spacing \\
$h_\eta/B$ & $K^{-2/3}\min(\eta,\sigma)/J^2$ & Coarse grid spacing at level $\eta$ \\
\bottomrule
\end{tabularx}
\end{center}
The choice $\delta^2=\sigma/K$ pays for the fractional
rounding in the slow-machine norm. There are $O(1/\delta)$
individual or mixed updates, so the fine spacing satisfies
$\delta^{-1}(h_f/B)^2=\sigma/K$.
The radius $\lambda B$ divided by $h_f$ is $K^{2/3}$,
since $3d_0/2-\ell=2/3$. The large-job count is
$O(K^\beta)$; the coarse variance estimate below uses
$K^\beta\sigma^2=K^{1/3}\sigma$. These balances explain
the exponents in the parameter choices. The remaining
inequalities concern the number of coarse-level switches.

Use the classes of Section~\ref{sec:classes}. Within class $t$
write $B=B_t$ and $r=r_t$.

For slow work $z_j\in[0,p_j]$ of each job put
\[
 \alpha=\frac{\sigma}{1+\sigma},\qquad c=\frac{1-\sigma}{1+\sigma},
 \qquad D(v)=\sum_{\rho_j\ge v}(z_j-\alpha p_j),\qquad
 H(v)=\int_0^vD(a)\,da .
\]
At a cut write $D_{\mathrm{cut}}$ for the corresponding prefix discrepancy,
including within ties. We use the fractional objective $\mathcal F$
given by integrating half the squared work profiles divided by
the speeds and adding $\sum_j w_j(z_j/\sigma+p_j-z_j)/2$.
It agrees with the Smith cost at integral assignments.

\begin{lemma}[Two-speed fractional cost]\label{lem:two-cost}
For the fractional objective $\mathcal F$ just defined, the
assignment-dependent part is
\[
 (1+1/\sigma)\left(\frac12\int_0^\infty D(v)^2\,dv
                          +\frac c2\sum_j w_j z_j\right).
\]
For a feasible change $z_j\mapsto z_j+\Delta z_j$ its exact
change is the sum of the linear term
$(1+1/\sigma)\sum_j(H(\rho_j)+cw_j/2)\Delta z_j$
and the quadratic term
$(1+1/\sigma)\int_0^\infty(\Delta D(v))^2\,dv/2$.
\end{lemma}
\begin{proof}
Let $P(v)=\sum_{\rho_j\ge v}p_j$ and
$Z_s(v)=\sum_{\rho_j\ge v}z_j$. Substitute
$Z_s=D+\alpha P$ into
$Z_s^2/\sigma+(P-Z_s)^2$.
The coefficient of $PD$ is
$2(\alpha/\sigma-(1-\alpha))=0$, so the expression equals
$(1+1/\sigma)D^2+P^2/(1+\sigma)$.
The assignment-dependent diagonal term is
$(1/\sigma-1)\sum_j w_jz_j/2$. This gives the first
formula. Expand $(D+\Delta D)^2$ and use
$\Delta D(v)=\sum_{\rho_j\ge v}\Delta z_j$:
the integrated cross term is
$\int D(v)\Delta D(v)\,dv=\sum_j H(\rho_j)\Delta z_j$,
as required.
\end{proof}

Use an integral optimum for comparison. Moving one job shows
$H(\rho_j)\le(1-c)w_j/2$ for a slow job and
$H(\rho_j)\ge-(1+c)w_j/2$ for a fast job. At a cut in the class,
slow prefix work is at most $\sigma B$, slow suffix weight at most
$2\sigma rB$, and fast suffix weight at most $rB$. These follow
from Lemma~\ref{lem:move} and the weight total in $rB$.
We have $|D_{\mathrm{cut}}|\le B$. The variations of $D_{\mathrm{cut}}/B$
and $H/(rB)$ in the class are at most one each.

Make longest consecutive blocks $G$ of work $M_G$ and density
span $\Delta_G$ satisfying
\[
 M_G\le\lambda B/64,\qquad
 \Delta_G\le\lambda r/64,\qquad
 M_G\Delta_G\le\delta^2 rB,
\]
with oversized jobs as singletons. The class has $O(\delta^{-1})$
blocks. In $f$ disjoint portions of total density width $w$ the
number of blocks met is
\begin{equation}\label{eq:imp-block}
             O(f+1/\lambda+\delta^{-1}\sqrt{w/r}) .
\end{equation}
Apply Lemma~\ref{lem:block-count} with $M_0=\lambda B/64$,
$D_0=\lambda r/64$, and $A_0=\delta^2 rB$; here $w\le r$.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{0.85mm}
\begin{picture}(155,54)
\put(2,47){\makebox(0,0)[l]{decreasing density}}
\put(42,47){\vector(1,0){107}}
\put(6,37){\framebox(143,7){one factor-two density class}}
\put(6,27){\framebox(32,7){block}}
\put(38,27){\framebox(61,7){selected block $G$}}
\put(99,27){\framebox(29,7){block}}
\put(128,27){\framebox(21,7){block}}
\put(38,27){\line(-3,-1){33}}
\put(99,27){\line(4,-1){44}}
\put(1,8){\framebox(40,8){large jobs}}
\put(41,8){\framebox(72,8){intermediate ranges}}
\put(113,8){\framebox(40,8){small list}}
\put(45,5){\line(0,1){3}}
\put(61,5){\line(0,1){3}}
\put(77,5){\line(0,1){3}}
\put(93,5){\line(0,1){3}}
\put(109,5){\line(0,1){3}}
\put(77,2){\makebox(0,0){work bins within the ranges}}
\end{picture}
\caption{Partition of a density class into consecutive blocks,
then subdivision of one block by work. Blocks are in density
order; the intermediate ranges and bins inside a block
are subsequently processed in the prescribed work order.}
\label{fig:blocks}
\end{figure}

Process each block as in Figure~\ref{fig:blocks}, as follows.
\begin{enumerate}
\item Above $bB$, use individual integral updates.
\item In $(\delta B,bB]$ take dyadic ranges
$(qB/2,qB]$ in decreasing order, starting at $q=b$ and
truncating the last one if needed. Inside each, take consecutive bins on a common lattice
of width $\delta B$ in increasing work order.
Use one update per occupied bin. Allow any fractions
$x_j=z_j/p_j\in[0,1]$ in it subject to
$\sum_j x_j$ being an integer.
\item Use a single unrestricted fractional update on the
remaining jobs, omitting empty updates.
\end{enumerate}
There are $O(\delta^{-1})$ updates in a class since every job
outside step 3 exceeds $\delta B$.

Define an upper bound $\mathcal F'$ on the fractional cost.
Between updates charge preceding
work times subsequent weight on each machine divided by its speed.
Within each update use its maximum density in the squared profile
kernel, including self-pairs, and keep the true linear diagonal.
For every assignment
\begin{equation}\label{eq:imp-upper}
 0\le\mathcal F'-\mathcal F
       \le O\left(\sum_G M_G^2\Delta_G/\sigma\right)=O(F/K).
\end{equation}
All changed kernels are within one block, increasing by at most
its density span. Sum the product caps using \eqref{eq:imp-conv}.
The original optimum is feasible for every update in the new order.
No change to the comparison assignment is needed.

\subsection{How many bins need both machines?}
\label{sec:imp-pack}

In a block at scale $q$ mark each bin having jobs on both machines
in the optimum. Also consider adjacent occupied bins that each
use a single machine, with different machines on the two sides.
Mark each such pair as a single interval. Split the pairs by
parity of the first bin in the occupied list, and count the
three families separately, so marks within a family are disjoint.
Put
\[
             G_q=\min\{q/\delta,1/\sqrt c\}
\]
with the second entry infinite if $c=0$.

\begin{lemma}\label{lem:imp-pack}
In one block and one scale the number of marks is $O(J^2G_q)$.
\end{lemma}
\begin{proof}
Normalize processing requirements by $B$, densities by $r$ and the objective
by $(1+1/\sigma)rB^2$. Abbreviate $\mu=M_G/B$,
$\Delta=\Delta_G/r$, $v_0$ the normalized top density,
$H_0=H(rv_0)/(rB)$. We have $\mu\Delta\le\delta^2$.
When slow work $\xi$ is moved to the fast machine and fast
work $\zeta$ to the slow machine by exchanging two jobs in the
block, the linear change is
\begin{equation}\label{eq:imp-swap}
    (\zeta-\xi)\,[H_0+c v_0(\zeta+\xi)/2]+O(q\Delta).
\end{equation}
This follows by replacing the marginal integral at both jobs
by its value at the top and the density in the diagonal by $v_0$.
The quadratic change is $O((\zeta-\xi)^2+q^2\Delta)$, by the
net transfer below the block.

The trivial count is $O(q/\delta)$. Suppose $c>0$.
Fix one disjoint family, viewing each mark as the union of
its full work bin or of the two bins and the interval between
them. Use full width $\delta$ even at an end of the range.
Group these disjoint intervals by dyadic length $[w,2w)$.
In each group keep every twentieth interval in increasing order
of position. Consecutive kept intervals have a gap at least
$19w$. Pair consecutive kept intervals disjointly and group
these pairs again by the dyadic length $[\tau_g ,2\tau_g )$ of their gap.
There are $O(J)$ groups in each grouping step. The discarded
end allowances cost only constant factors and $O(J)$ terms.
Each resulting pair permits swaps of either sign with magnitude
of net transfer between $\tau_g $ and $3\tau_g $, because each of its two
intervals contains both machine labels.

Fix $m_0$ such pairs of a common gap scale in their work order.
It suffices to show $m_0=O(1/\sqrt c)$. We may take $m_0$ larger
than an absolute constant. Since $\mu\ge m_0 q/2$,
$q\Delta=O(\delta^2/m_0)$. For any midpoint $u$ of a possible
swap in one pair, put $L(u)=H_0+c v_0u$. We have $|L(u)|=O(\tau_g )$.
Indeed optimality in \eqref{eq:imp-swap} with each orientation
bounds $L$ from below at one midpoint and above at the other by
a constant times $\tau_g $, using $\delta\le \tau_g $.
The two midpoints differ by $O(\tau_g )$ and $|L'|\le2$.

Choose positive swaps from the first $\lfloor m_0/4\rfloor$
pairs, one per pair, and negative swaps from the last such group.
There are nonempty sublists with total positive and negative
magnitudes $X,Y$ satisfying $|X-Y|=O(\tau_g /m_0)$.
Starting at zero, add an unused positive increment if the
current sum is nonpositive, otherwise use an unused negative one.
Take $\lfloor m_0/4\rfloor$ steps. The sums stay in $[-3\tau_g ,3\tau_g ]$,
so two are within $O(\tau_g /m_0)$. The intervening steps use both signs
since their individual magnitudes are at least $\tau_g $.

Apply all the selected swaps. The largest positive-swap midpoint
$u_L$ and smallest negative-swap midpoint $u_R$ obey
$u_R-u_L=\Omega(m_0 \tau_g )$ by the intervening disjoint gaps.
The total linear change is at most
\[
 L(u_L)X-L(u_R)Y+O((X/\tau_g )\delta^2/m_0)
     \le -\Omega(c m_0 \tau_g  X)+O(\tau_g ^2/m_0+X\delta^2/(m_0\tau_g )).
\]
Here $Y=O(X)$ and $X\ge \tau_g $. The quadratic change is at most
$O(\tau_g ^2/m_0^2+((X/\tau_g )q)^2\Delta)$, since the transfer inside the
block is at most $O((X/\tau_g )q)$, and below it is $X-Y$.
The term involving $\Delta$ is $O(X\delta^2/(m_0\tau_g ))$ since
$(X/\tau_g )q=O(m_0q)=O(1)$.
Consequently the total change is at most
$-\Omega(c m_0 \tau_g  X)+O(\tau_g X/m_0)$.
Optimality gives $c m_0^2=O(1)$ as claimed.
\end{proof}

\subsection{Counting changes at each load difference}
\label{sec:imp-count}

At the start of a block of top density $v_0$ in original units set
\[
           T_G=\max\{|D_{\mathrm{cut}}|/B, |H(v_0)|/(rB)\}.
\]
We have $T_G<2$, since
$|H(v_0)|\le v_0\sum_{a\ge t}P_a+\sum_{a<t}W_a<2r_t B_t$.
Use dyadic levels
$\eta=\lambda,2\lambda,\ldots,1$.
For analysis only, start the class with the level satisfying
$\eta\le\max(T_G,\lambda)<2\eta$, and keep it until
$\max(T_G,\lambda)$ leaves $(\eta/2,4\eta]$, then choose anew.
There are $O(1/\lambda)$ changes by total variation. Call
$\lambda$ the fine level and the others coarse.
At the output of an oversized singleton use the largest level
instead, charging this step and its successor separately.

Label an update by its receiving machine if all its jobs have
one receiver in the optimum, and otherwise by either machine.
Charge a failure when the preceding level or label differs,
on a mixed update and its successor, at a class start, and
at an oversized singleton and its successor.

\begin{lemma}\label{lem:imp-changes}
At a given coarse level $\eta$ the number of failures in a
class is
\[
               O\big(J^3(K^\beta+K^{1/3}/\eta)\big).
\]
\end{lemma}
\begin{proof}
First, only $O(1/\lambda+\delta^{-1}\sqrt b/\eta)$ blocks
at this level contain two jobs of work at most $bB$ on different
machines. The same count holds for adjacent pairs of blocks
at this level containing such a pair across their boundary.
For the latter split by parity to work with disjoint objects.
Omit the $O(1/\lambda)$ objects of density span over $\lambda r/8$.
No block under consideration is an oversized singleton since
$b=o(\lambda)$. By the one-job tests the object's interval
meets $|H|\le2rbB$. The changes in $H/(rB)$ and $D_{\mathrm{cut}}/B$
are at most $\lambda/8$ and $\lambda/32$, respectively.
Since $T_G\ge\eta/2$ at its start and $\eta\ge2\lambda$,
the discrepancy has constant sign and magnitude above $\eta B/3$
throughout, for sufficiently large $K$.

Consider the maximal runs of cuts of one sign and discrepancy
magnitude at least $\eta B/6$ reaching $\eta B/3$.
There are $O(1/\eta)$ by total variation. On the intervening
density gaps $H$ is monotone with slope of magnitude at least
$\eta B/6$. The parts meeting the stated window for $H$
have total density width $O(rb/\eta^2)$. At tied densities
include the actual cuts in order. Count end objects and apply
\eqref{eq:imp-block} on the interiors. This proves the claimed
count, which is $O(K^{1/3}/\eta)$ since
$d_0-\beta/2=1/3$.

There are $O(K^\beta)$ individual updates above $bB$.
Their interruptions and all level changes fit the lemma.
In the rest, boundaries between blocks, between dyadic size
ranges and at the final unrestricted fractional updates cost
$O(J K^{1/3}/\eta)$ by the preceding count.
Within one range, failures are bounded by a constant times
the number of marks. Indeed a mixed bin accounts for itself
and neighboring transitions, and adjacent pure bins with
different labels were expressly marked.

Fix a work scale $q$ and one disjoint family of marks.
Put $h_0=\lceil 16(q/\delta)^2\rceil$.
If $h_0q>\eta/48$, count all $O(1/q)=O(h_0/\eta)$ jobs
of this scale. Otherwise consider each discrepancy run above
that contains marks at level $\eta$. Order them by block and
then by bin. Set aside the first and last $h_0$ marks and their
two inner boundary blocks. By Lemma~\ref{lem:imp-pack} the boundary
blocks contribute $O(J^2G_q/\eta)$ marks over the runs.
If they overlap there is no interior. Assume first that the
discrepancy is positive. Take one slow job per earlier mark
and one fast job per later mark. By the same partial-sum
argument as in Lemma~\ref{lem:imp-pack} on the two lists
of sizes in $(qB/2,qB]$, sublists have totals
\[
      qB/2\le X,Y\le h_0qB,\qquad |X-Y|\le 2qB/h_0.
\]
Exchange their machines. Between the two selections the
transfer is $X$. Above the lowest selected density it stays
between zero and $X$, since any remaining later job exceeds
$|X-Y|$. If the discrepancy is negative, take fast jobs first,
then slow jobs, and reverse the direction of transfer.

In units dividing cost by $1+1/\sigma$, the change of the
integral term on the run above the last selection is nonpositive.
On the density interval of the interior it is at most
$-\Omega(\eta B X)$ per unit of width since
$X\le\eta B/48$. At the lowest selected density $v_*$ we have
$|H(v_*)|=O(qrB)$ by the two machine labels in its block,
since that block has span at most $2\delta^2 r/q$.
The tail contribution is at most
\[
 |X-Y|\,|H(v_*)|+v_*(X-Y)^2/2=O(rBX q/h_0).
\]
The entire diagonal change is at most $O(c rB q X)$ since
$Y=O(X)$. Thus optimality bounds the interior width per run by
$O(r(cq+q/h_0)/\eta)$.

Apply \eqref{eq:imp-block} and Lemma~\ref{lem:imp-pack} on
these interiors and include the boundary allowances. The
number of marks is at most
\[
 O\left(\frac{h_0}{\eta}+
   J^2G_q\left(\frac1\eta+\frac1\lambda+
                \frac{\sqrt{cq+q/h_0}}{\delta\eta}\right)\right)
                   =O(J^2 K^{1/3}/\eta).
\]
Indeed $G_q\sqrt{cq+q/h_0}=O(\sqrt q)$,
$h_0=O(K^{2d_0-2\beta})=O(K^{1/3-s})$ and
$G_q/\lambda\le O(K^{d_0-\beta+\ell})=O(K^{1/4+s/4})$.
Sum over the three families and $O(J)$ dyadic scales.
\end{proof}

\subsection{Comparison by translated grids}
\label{sec:imp-grid}

At a query $x$ use the following score for an entry
of slow work $u$ and cost $C$ under $\mathcal F'$,
\[
                 Q(x)=C+(u-x)^2/(2\gamma\sigma),
                        \qquad \gamma=1/r .
\]
This section describes the accuracy requirement of each minimization.
The next section implements it. Start with the empty schedule at all
initial queries. At a new query minimize the new score over old
entries and allowed choices of the update, up to additive losses
totaling $O(F/K)$ on any path. Keep a pointer to a winner.
At a class change minimize the new score directly over old entries.
Return an entry of least final cost.

At each cut of total prefix work $A$ keep all levels, centered
at $\alpha A$. A grid of origin $o$, spacing $h$ and radius $R_0$
is the intersection of $o+h\Z$ with
$[\alpha A-R_0,\alpha A+R_0]$. In particular moving the center
does not change the lattice. Use a fine grid of origin zero, radius
$C_1\lambda B$ and spacing $h_f\asymp B K^{-3d_0/2}$.
For every coarse level use two grids, one per machine label,
with radius $C_1 B\min(\eta,\sigma)$ and spacing
\[
              h_\eta\asymp B K^{-2/3}\min(\eta,\sigma)/J^2 .
\]
Use a sufficiently large absolute $C_1$. Each coarse grid has
as origin the sum of displacements for its label over all updates
already processed in the class, reduced modulo the spacing.
For work $p$ and weight $W$, displacements are $p+\gamma W$
for slow and $-\gamma\sigma W$ for fast.
Origins reset between classes. The total size at a cut is
$R=O(K^{2/3}J^3)$ since $3d_0/2-\ell=2/3$.

For the comparison assignment with slow work $u^*$ and remaining
weights $Y_s,Y_f$ at a cut in update order, use
$x^*=u^*-\gamma(Y_s-\sigma Y_f)$. It translates by the stated
displacement for a pure update, and by
$z+\gamma((1+\sigma)v-\sigma W)$ for a mixed update of slow
work $z$ and slow weight $v$. In the original order at a block start,
\[
 x^*-\alpha A=(1+(1+\sigma)v_0/r)D_{\mathrm{cut}}
                         -(1+\sigma)H(v_0)/r.
\]
This gives a bound $O(\eta B)$ at the chosen level. Inside
a nonsingleton block any permutation shifts the ideal query
and center by $O(\lambda B)$. At the output of an oversized
singleton one uses the largest level. Independently the bounds
on slow prefix work and slow suffix weight at class endpoints
give $|x^*-\alpha A|=O(\sigma B)$ in every update order.

In the analysis start a class at a nearest query, then translate
by the ideal displacement and round to neighboring points on
the indicated level and label with conditional mean unchanged.
A pure coarse update repeating both label and level translates
exactly. By Lemma~\ref{lem:imp-changes}, the conditional variance
charge on one coarse level, including initialization, is at most
\[
 O\left(J^3(K^\beta+K^{1/3}/\eta)h_\eta^2\right)
                   =O(B^2\sigma/(KJ)).
\]
Here $K^\beta\sigma^2=K^{1/3}\sigma$ and
$\min(\eta,\sigma)^2\le\eta\sigma$. The fine charge is
$O(\delta^{-1}h_f^2)=O(B^2\sigma/K)$. The deterministic sum
of absolute error bounds over a class is
\[
   O(B K^{-d_0/2}+BJ^2 K^{-1/3})=o(\lambda B)
\]
by multiplying the same counts by spacings and summing.
Thus the compared queries exist for large enough radii.
This bound is deterministic within every class. Sections
\ref{sec:twoimplicit}, \ref{sec:smallmarks} and
\ref{sec:weighted} therefore do not need the
$n\ge K^{d+4}$ branch for a union bound over classes;
their time sums use that each nonempty class has a job.
Sections~\ref{sec:fullgrid} and~\ref{sec:minty} use that branch
to bound the number of classes when a probabilistic union
bound is needed.
The second moment of the final offset $Z=x-x^*$ is
$O(B^2\sigma/K)$ by the conditional means.

For the tracked entry let $g$ be the excess over the comparison
in $\mathcal F'$ on appending its suffix. Apply
Lemma~\ref{lem:grid-potential} in the scalar inner product
$\langle u,v\rangle=uv/\sigma$, with state $a=u$ and suffix
vector $v=Y_s-\sigma Y_f$. Indeed the interaction with the
suffix is $u(Y_s/\sigma-Y_f)$ up to a constant.
Appending the reference update preserves $g,u-u^*$; the
translation and rounding just proved verify part 2.
At a class change direct score minimization is no worse than
the old tracked history, whose new score is at most the
transfer upper bound in part 3 of the lemma. Thus the
boundary charge is given by~\eqref{eq:base-boundary} in the
scalar norm. The sum of the variance and boundary charges
is $O(F/K)$ by~\eqref{eq:imp-conv}, together with the stated
selection losses. In this application all comparison queries
exist by the deterministic bound on their offsets, so no
conditioning on survival or nonnegativity of the fractional
excess is needed. The expected final potential bounds the
excess of some final fractional history. Its cost under
$\mathcal F'$ is at most $\OPT+O(F/K)$ by~\eqref{eq:imp-upper}.
The separate integral recovery argument is given in
Section~\ref{sec:imp-recovery}.

\subsection{Implicit representation and evaluation of a bin}
\label{sec:imp-implementation}

We first describe the searches for individual jobs, unrestricted
fractional lists, and class changes. Suppose an update has work $p$,
weight $W$, and maximum density $r^+$. The preceding jobs have total
work $A$. For a source with slow work $u$ and a destination $x$, let
$t_j$ be the work of job $j$ assigned to the slow machine and
$z=\sum_j t_j$. For an unrestricted list the part of the score
depending on the choices is
\begin{align*}
 &\tfrac12 a z^2+\chi  z+\sum_j b_j(u)t_j,\\
 &a=(1+1/\sigma)r^++1/(\gamma\sigma),\\
 &\chi =-r^+p+(u-x)/(\gamma\sigma),\\
 &b_j(u)=((1+1/\sigma)u-A)\rho_j+(1/\sigma-1)w_j/2 .
\end{align*}
The other terms, included in all source comparisons, are displayed
below for the counted case. For any total $z$, fill the capacities
$p_j$ in increasing order of $b_j(u)$ with ties by index. This
minimizes the linear term. The minimizing total is unique by strict
convexity in $z$ and is found in linear time by deterministic
median selection~\cite{selection}. For a median key, compute the
interval of cumulative work occupied by that key. Test whether
$-(\chi +b_j(u))/a$ lies in this interval. If so it is the minimizer.
If it lies to the left discard that key and all larger keys.
Otherwise fill that key and all smaller keys and retain the volume
filled in subsequent tests. Each round discards at least half the
remaining keys. When none remain, the filled volume is optimal.
Ties are filled in the stated order, leaving at most one split job.

At a fixed $x$, raising $u$ by $v\ge0$ increases every key and
hence every work-weighted quantile of the keys by at most
$(1+1/\sigma)r^+v$. The coefficient $\chi $ increases by
$v/(\gamma\sigma)$. If the old minimizing total $z$ exceeds $v$,
the new left derivative at $z-v$ is at most the old left derivative
at $z$, since $av$ offsets both increases. The old derivative was
nonpositive. Thus the new minimizing total is at least $z-v$,
which also holds if $z\le v$. In particular the final slow work
is nondecreasing in the old slow work. For a fixed choice of
machine on an individual job, and at a class change with no new
job, this monotonicity holds directly. As detailed below, it gives
a Monge matrix search in $O(R\log(2R))$ evaluations per update.
Each evaluation costs at most linear time in the update length,
or constant time at a class change.

\paragraph{An integral count constraint.}
Let the bin have $h$ jobs, total work $p$, total weight $W$
and maximum density $r^+$. Use $x$ for a destination query,
$A$ for total prefix work before the update and $u$ for
slow work in a given old entry of cost $C$. Set
$z=\sum_j p_j x_j$ within the bin. For each integer count
$0\le m_1\le h$ impose $0\le x_j\le1$ and $\sum_jx_j=m_1$.
By expansion the score is
\begin{align*}
 &C+(A-u)W+\tfrac12 r^+p^2+\tfrac12\sum_j p_jw_j
       +(u-x)^2/(2\gamma\sigma)\\
 &\quad +\tfrac12 a z^2+\chi  z+
 \sum_j\big[((1+1/\sigma)u-A)w_j+
                            (1/\sigma-1)p_jw_j/2\big]x_j,\\
 & a=(1+1/\sigma)r^++1/(\gamma\sigma),
   \qquad \chi =-r^+ p+(u-x)/(\gamma\sigma).
\end{align*}

\paragraph{Separating sources into buckets.}
For minimization only, write
$u_0=M_G\lfloor u/M_G\rfloor$ and replace $u w_j$
in the last sum by $u r^+p_j+u_0(w_j-r^+p_j)$.
The error is at most $(1+1/\sigma) M_G p\Delta_G$
for every candidate, hence the loss in selection is at most
twice this. Summed over the bins, these errors are $O(F/K)$
by \eqref{eq:imp-upper}. Store the actual incremental cost
without the replacement.

Within a bucket the terms to minimize, dropping constants, become
\begin{equation}\label{eq:imp-min}
\begin{gathered}
             a z^2/2 + D_0z+\sum_j A_j x_j,\qquad
 D_0=\chi +(1+1/\sigma)ur^+,\\
 A_j=(1+1/\sigma)u_0(w_j-r^+p_j)-Aw_j+(1/\sigma-1)p_jw_j/2 .
\end{gathered}
\end{equation}
Only $D_0$ depends on $u,x$ in this display. The minimizing
total $z$ is unique since the feasible set is convex and $a>0$.
For fixed $x$, increasing $u$ by $v$ within a bucket increases
$D_0$ by $av$. The minimum linear cost at prescribed $z$ is
convex as a function of $z$, with the feasible interval as domain.
Consequently the minimizing $z$ decreases by at most $v$,
by monotonicity of the subgradients, including normal cones
at the endpoints. Thus $u+z$ is nondecreasing. In distinct
buckets of the same parity the source loads differ by at least
$M_G\ge p$, so $u+z$ is nondecreasing there as well.

Fix the count and bucket parity. Sort columns by old slow work
and rows by query. Including all constants, the derivative of
the minimum score in $x$ is $(x-u-z)/(\gamma\sigma)$.
This follows by testing the optimizer at a nearby query in
both directions and using continuity of the unique minimizing
total on the fixed compact feasible set.
The derivative ordering just proved gives the Monge inequality
by integration. The first minimizing column is nondecreasing
in the row index. We use the elementary divide-and-conquer
search for monotone matrices (see also~\cite{monge}). Search the middle row over the full column
range and recurse on the two halves, sharing its winning
column as the boundary. This takes $O(R\log(2R))$ evaluations
for each count and parity. Merge the winners across counts and
parities at each destination.

\paragraph{The ordered list shared by all counts and queries.}
In one bucket consider the lines
\[
                            A_j+\theta p_j .
\]
Sweep $\theta$ from $-\infty$ to $+\infty$ maintaining their
order from smallest to largest. Identical lines retain index
order. At a crossing reverse the order of the different slopes
in a tied group by adjacent swaps of unequal slopes. Store
each successive permutation implicitly in a persistent balanced
binary tree over the fixed rank positions~\cite{persistence}, copying only the
two root-to-leaf paths for a swap. Subtrees store sums of
$p_j,w_j,p_jw_j$, sufficient also for sums of $A_j$.
There are $O(h^2)$ crossings including multiplicities.
For example sort all nonparallel pair events by coordinate,
then by common height at that coordinate, and process
equal groups together. For a tied group with at least two
slopes the pair events identify all its jobs. Locate their
contiguous ranks from the current inverse permutation.
Stable insertion in the new slope order does one swap per
inversion, leaving identical lines in order.
Each pair of distinct slopes is inverted only once.
Building every version, including intermediate permutations
at simultaneous events, takes $O(h^2\log(2h))$ time and space.
A prefix of $m_1$ jobs and its sums can be queried by rank
in $O(\log(2h))$ time without listing its members.

For any $\theta$ an assignment to the first $m_1$ jobs minimizes
the linear objective with the displayed keys. At a crossing
one can also interpolate between choices at that crossing.
A feasible vector minimizing the linear objective at
$\theta=a z+D_0$ with its own total $z$ is optimal in
\eqref{eq:imp-min}, by convexity.
For fixed count, the work of the prefix is nonincreasing
throughout the sweep. Within each simultaneous group of events
it changes in a sequence of nonincreasing steps, too, since
a larger slope is always exchanged for a smaller one if
membership changes. Compare this prefix work with the strictly
increasing target $(\theta-D_0)/a$.

For precision about the search, record one entry for each
adjacent swap, consisting of its coordinate and the version
after the swap. Binary search for the first entry at which the
prefix work is at most the target at that coordinate.
If none exists the last version gives the required optimum
on the final ray. At the selected entry compare the previous
version's work with the target there. If that work is at most
the target, the equality occurs on the preceding interval
using that version, including the initial ray if necessary.
Otherwise interpolate across the selected swap to reach the
target exactly. Both versions minimize the linear objective
there. They differ in the chosen set only by one job exchanged
for one other job of different work. This gives either an
integral choice or two complementary fractions, with the
work difference at most $\delta B$. A sweep with no swaps
uses the unique stored version. Each evaluation takes
$O(\log^2(2h))$ operations, including the sums needed for
the true incremental cost. A winning assignment is specified
by the count, bucket, version and optional interpolation
parameter. It can be expanded during backtracking by traversing
the selected tree.

\paragraph{Amortized cost.}
There are at most $1+B/M_G$ buckets since all source loads are
bounded by total prefix work, at most $B$. Each of the $h$
jobs exceeds $\delta B$ and $M_G\ge p$, so the number is
$O(1/(h\delta))$. Thus the entire preprocessing for this bin
takes $O(h\delta^{-1}\log(2h))$ operations. In particular
$h\le\delta^{-1}=O(K^{7/12})$. Searching all counts and
parities takes $O(h R\log(2R)\log^2(2h))$ operations.
The total of update lengths is $n$. Within a class, only the $O(\delta^{-1})$ jobs above
$\delta B$ require sorting by size. Unrestricted lists use linear
selection. The following accounting makes the six logarithms explicit:
\[
\begin{array}{c|l}
J^3 & R=O(K^{2/3}J^3):\ J^2\text{ in spacing, }J\text{ levels}\\
J & \text{Monge search }\log(2R)\\
J^2 & \text{persistent-order evaluation }\log^2(2h)
\end{array}
\]
Sum the search costs over bin lengths, which sum to at most $n$.
Preprocessing $O(n\delta^{-1}J)$ is no greater than the
search bound since $\delta^{-1}\le K^{7/12}$.
Sorting, the remaining updates and recovery therefore fit
$O(n\log(2n)+nK^{2/3}J^6)$ time.

\paragraph{Procedure: update a two-machine table.}
The following procedure implements one update of the table in
Section~\ref{sec:imp-grid} (also used in Section~\ref{sec:smallmarks}).
Its inputs are the occupied incoming records, the next set of
query positions with their grid keys, the current class, and
the update's ordered list of jobs. Its output has the invariant
stated above.
\begin{enumerate}
\item Sort incoming records by actual slow work $u$ (break ties
      by their old keys). Sort the destination queries by
      their scalar positions, retaining their keys. Create an
      empty array for the output. Labels and levels determine
      positions but impose no feasibility restrictions on
      the assignment decisions.
\item For an integral singleton, evaluate its two assignments
      for every required matrix entry; apply monotone matrix
      search separately for each receiver. For an unrestricted
      fractional list use the median-selection evaluation
      above and apply monotone matrix search once.
\item For a counted bin, group incoming records by
      $\lfloor u/M_G\rfloor$. For each nonempty bucket construct
      the persistent versions of the sorted lines
      $A_j+\theta p_j$. For each $m_1=0,\ldots,h$ and each
      bucket parity, search the corresponding monotone matrix.
      To evaluate one entry use the bucket's versions and
      binary search at the count $m_1$, interpolating if
      necessary across one event. Include the
      source-dependent constants in the score.
\item At each destination compare the winners of these
      searches in the score used for that update. Round
      only the winning decision as specified in
      Section~\ref{sec:imp-recovery}, recompute its actual
      modified cost and load, and store the predecessor and
      implicit decision. Empty source lists produce no offers.
\item At a class boundary, use a zero-job update with the new
      value of $\gamma$, comparing the new score over old
      records by the same monotone matrix search. Do not
      change the assignment. Return the resulting table.
\end{enumerate}
For a full run, start with the empty prefix at the initial queries
and iterate this procedure for the predetermined updates. The
number of occupied sources and possible destinations is at most
$R$ for each such call. Sorting and the searches meet the
preceding bounds. This procedure never uses the comparison
receivers and does not construct an explicit matrix.

\subsection{Precision and recovery}
\label{sec:imp-recovery}

Use a dyadic unit $\tau=2^{-\lceil C_2\log_2(2nk)\rceil}$
with sufficiently large fixed $C_2$. Compare the continuous minima using
the stored old costs. Round only the winner at a destination.
In a counted bin, round the interpolation fraction down
to a multiple of $\tau$ and keep its complement, then recompute
the actual incremental cost. In an unrestricted list round
the total slow work down on the same lattice and fill in key order.
Store the actual slow work and round each added cost to this unit.

All work and weight totals of full jobs and sums of their products
are polynomially bounded integers. Each comparison of lines and
events, each prefix-sum evaluation and each scalar optimizer uses
fixed rational expressions on these integers, the stored dyadics
and the short query and speed parameters. A partial exchange adds
only one rational fraction. Lattice origins use cumulative integer
work and weight totals of the class. In particular rational
denominators do not multiply along histories. The change in work
or weight of a rounded exchange is at most $\tau$ times the sum
of the two corresponding job sizes. All coefficients of the
score, all coordinates on the feasible intervals and all first
derivatives of the true and modified scores are bounded by a fixed
polynomial in $2nk$, since $1/\sigma\le K$ and the input bounds
are polynomial. Thus each rounding loss is at most a fixed
polynomial times $\tau$. The stored cost of any actual history
differs from its true cost under $\mathcal F'$ by at most $n\tau$.
A sufficiently large $C_2$ bounds the aggregate selection and
rounding loss beyond the bucket error by $O(1/K)=O(F/K)$.
All arithmetic uses a constant number of words per value.

Reconstruct the chosen fractional schedule. Compute the linear
coefficients of $\mathcal F$ at it in the original density
order, rounding the terms of a suffix sum separately.
In detail the integral $H(\rho_j)$ equals $\rho_j$ times
the prefix discrepancy plus the sum of remaining
$\rho_i(z_i-\alpha p_i)$ at the cut. Round terms of this suffix
sum to $\tau$ and use the exact work prefix. The coefficient
errors are $O((1+1/\sigma)n\tau)$, negligible after summing
against all work changes.

A fractional update now leaves one scalar decision on a closed
interval. For an unrestricted list this is the slow work of
one split job of size at most $\delta B$. For a counted bin
the two alternatives exchange two jobs. Use as scalar the
increase in total slow work above the lower alternative.
Its interval is $[0,|p_i-p_j|]$ of length at most $\delta B$.
A zero length can be settled by the cheaper linear choice.
The linearized cost is affine in the scalar. For $p_i>p_j$
and approximate coefficients $a_i,a_j$ per unit of slow work
its slope is $(p_i a_i-p_j a_j)/(p_i-p_j)$.
The current scalar is a multiple of
$\tau$. Process these decisions in update order within each
class, leaving at most one pending. With two pending, vary
their scalars oppositely to an endpoint preserving their sum
and not increasing the approximate linearized cost.
At least one becomes integral and the other scalar stays
on the dyadic lattice. At the class end take the cheaper
endpoint of the last pending decision. This takes linear
time without carrying any growing rational denominator.

At every whole-block prefix of the class only the one pending
decision when that cut was passed can subsequently change the
total, by at most $\delta B$. In the original order at a density
threshold an additional $M_G$ covers a partially intersected
block over width at most $\Delta_G$. Hence the quadratic
increase is bounded by
\[
 O\left(\frac{\delta^2}{\sigma}
       \int_0^\infty\left(\sum_{t:2r_t\ge v}B_t\right)^2\,dv
       +\sum_G M_G^2\Delta_G/\sigma\right)=O(F/K)
\]
by \eqref{eq:imp-conv} and \eqref{eq:imp-upper}.
The approximate linear term did not increase, and its total
precision error is $O(F/K)$ by choice of $C_2$.
The resulting integral assignment in Smith order therefore
costs at most $\OPT+O(F/K)$. Since $F\le2\OPT$, this gives the
desired approximation in the current speed range.

\subsection{The case of a small speed}\label{sec:slow}

We now complete the proof for $1/K\le\sigma\le K^{-1/6}$.
Keep the same fractional objective and score, with
$\delta=\sqrt{\sigma/K}$ up to dyadic rounding. In each class
take longest consecutive blocks with
\[
        M_G\le P_t/\sqrt K,\qquad
        \Delta_G\le r/\sqrt K,
\]
keeping oversized jobs as integral singletons. There are $O(\sqrt K)$
blocks by pairing consecutive blocks and charging either work or
span. Within each remaining block visit jobs above $\delta B$
individually and use one unrestricted fractional update on all
other jobs. Use the same upper objective $\mathcal F'$ as before.

Here we need an upper bound on $\mathcal F'-\mathcal F$ only for
the integral optimum used for comparison. If it puts $P_{Gi}$
work of the block on $i$, the increase on that machine is at most
$\Delta_G M_G P_{Gi}/s_i$ by expansion of the pairs within $G$.
A singleton has zero increase. Since $\Delta_G M_G\le rP_t/K$
and $\sum_{G\text{ in }t}P_{Gi}\le s_i B$ by
Lemma~\ref{lem:move}, the sum is $O(F/K)$ by
Lemma~\ref{lem:scales}. For every fractional solution we still
have $\mathcal F\le\mathcal F'$.

Use one grid, with origin given by the accumulated fast-machine
displacements, center zero, radius $C_1\sigma B$ and spacing
$\sigma B/H_0$, where $H_0$ is the smallest power of two at least
$\max\{\sqrt K,K^{3/4}\sqrt\sigma\}$. By the bounds at the
class endpoints, $|x^*|=O(\sigma B)$ even after reordering.
Individual jobs assigned to the fast machine translate exactly.
There are at most $\sigma/\delta=O(\sqrt{K\sigma})$ individual
jobs above the threshold assigned to the slow machine. The
oversized singletons and fractional updates account for
$O(\sqrt K)$ further roundings. Their total absolute error is
$O(\sqrt K\,\sigma B/H_0)=O(\sigma B)$, so all required
positions exist. The total variance including initialization is
\[
         O\left(\sqrt K\,\sigma^2B^2/H_0^2\right)
                 =O(\sigma B^2/K).
\]
The potential calculation of Section~\ref{sec:imp-grid} therefore
gives the same error bound for the fractional schedule.

For recovery visit the split jobs in the original Smith order
within each class, using the one pending decision rule in
Section~\ref{sec:imp-recovery}. Each update leaves at most one
split job and every such job has work at most $\delta B$. Thus
at every original prefix, including prefixes inside a block, the
change in slow work from that class is at most $\delta B$.
The quadratic increase is $O(\delta^2F/\sigma)=O(F/K)$
by~\eqref{eq:imp-conv}, with no partial-block charge. The
linear cost and arithmetic errors are bounded as before.
Since $H_0=O(K^{2/3})$, the search of
Section~\ref{sec:imp-implementation} uses
$O(n\log(2n)+nK^{2/3}\log(2K))$ operations in this case.
Together with the fastest-machine schedule when $\sigma<1/K$,
this completes the proof of Theorem~\ref{th:twoimplicit}.\qed

\section{Fewer changes on two identical machines}
\label{sec:smallmarks}

In this section we prove Theorem~\ref{th:smallmarks}.

We use the implicit bin updates of Section~\ref{sec:twoimplicit}.
The new exchange accounts for how many different work bins in a
block require both receivers. With many such bins, there are two
gains. The marginal integral is smaller, and a nearly balanced
exchange can be chosen to transfer more work across the intervening
blocks. The second gain comes from excluding the most recent partial
sums in a greedy construction.

\paragraph{Algorithm in execution order.}
Use the two-machine algorithm of the preceding section, with the
new parameters and blocks below. For each cut maintain the fine grid
and all coarse grids with their three type labels. For each update,
consider every allowed destination and label, using singleton updates
or the preceding section's implicit bin search, as appropriate.
Use the same score, class transfers, and recovery of fractional
assignments. The proofs of
Lemmas~\ref{lem:sm-boundaries} and~\ref{lem:sm-marks} bound the
number of grid roundings for an optimum; no test for the existence
of the comparison exchanges is required by the implementation.

\paragraph{Table entries.}
Use the same records $(u,C,\text{predecessor},\text{decision})$
as for the two-speed algorithm. The key on the fine grid
has only a query index; a coarse-grid key additionally
contains the level and the three receiver labels.
The labels determine the origin, not the actual assignment.
A label change is allowed by the transition; the analysis
bounds how often it is necessary along the comparison path.

\subsection{Blocks and labels}

Use $\sigma=1$ and continue to call the two machines slow and fast
solely as labels. In particular $c=0$ and $\alpha=1/2$. Round $K$
up to a power of $2^8$, use $J=\log_2(2K)$, and set
\[
      \delta=K^{-1/2},\qquad b=K^{-1/4},\qquad
      \lambda=K^{-1/8},\qquad L=\lceil 256 K^{1/4}\rceil .
\]
\begin{center}\small
\begin{tabularx}{0.95\textwidth}{@{}l l X@{}}
\toprule
Parameter & Value & Role \\
\midrule
$\delta$ & $K^{-1/2}$ & Work-bin width, fractional recovery \\
$b$ & $K^{-1/4}$ & Large-job threshold \\
$\lambda$ & $K^{-1/8}$ & Span cap and smallest level \\
$L$ & $\lceil256K^{1/4}\rceil$ & Number of partial sums in exchange \\
$h_f/B$ & $K^{-3/4}$ & Fine grid spacing \\
$h_\eta/B$ & $\eta K^{-5/8}/J$ & Coarse grid spacing \\
\bottomrule
\end{tabularx}
\end{center}
The fine grid accommodates $O(\sqrt K)$ updates with squared
error $O(B^2/K)$. The marked-bin argument will give
$O(J^2 L/\eta)$ charges on level $\eta$. Thus choosing
$h_\eta/B\asymp\eta/(J\sqrt{KL})$ gives the same order of
error after summing over geometric levels. Since $L=\Theta(K^{1/4})$,
the number of positions on each coarse grid is $O(K^{5/8}J)$.

Use longest consecutive blocks with
\[
          \Delta_G\le \lambda r/64,\qquad
                      M_G\Delta_G\le \delta^2 rB .
\]
There is no work cap. For $f$ disjoint portions of total density
width $wr$, the number of blocks met is
\begin{equation}\label{eq:sm-width}
                    O(f+w/\lambda+\sqrt{Kw}).
\end{equation}
This follows from Lemma~\ref{lem:block-count} with the work
cap omitted, $D_0=\lambda r/64$ and $A_0=\delta^2rB$,
using density width $wr$.
This also gives $O(\sqrt K)$ blocks in the class. Portions may be
specified by cuts to distinguish tied densities.

Use the same updates as in Section~\ref{sec:twoimplicit} with
these thresholds. The three types are individual jobs above $bB$,
counted bins in $(\delta B,bB]$ and unrestricted fractional lists
at or below $\delta B$. There are $O(\sqrt K)$ updates in a class.
The estimate~\eqref{eq:imp-upper} holds by the product cap.
For the comparison path use the levels of
Section~\ref{sec:imp-count}, with the change that the quantity
being tracked at a block start is
\[
        T'_G=\max\{T_G,M_G/B\}.
\]
This still has bounded total variation, since $\sum_G M_G/B\le1$.
Thus there are $O(1/\lambda)$ level changes by the same rule.
In particular $T'_G\le4\eta$ at the selected level $\eta$,
and $T'_G\ge\eta/2$ if $\eta>\lambda$.
Even inside a block, in any update order, the ideal query
is within $O(\eta B)$ of the center. Indeed at the block start
this follows from $T_G\le4\eta$, and inside the block the total
change of the query and center is $O(M_G)$.

Use a separate receiver label for each of the three types. For a
type the comparison path remembers the receiving machine of its
latest update, choosing either machine on a mixed update, and a
fixed default at initialization. Before a type first occurs it
contributes zero to the origin, so its label can be set freely
for that occurrence. We charge a possible rounding
at initialization, at a change of level, on each individual or
mixed update, and on the next update of that same type after a
mixed update. The only other charges are changes of receiver
between consecutive pure updates in the subsequence of a type.
If the level changed in between, charge to one such change,
at most once per type for each level change.

\subsection{Exchanges across a run}

In this and the next subsection divide work by $B$, density by $r$, discrepancy
by $B$ and the marginal integral by $rB$. We use $D,H$ for these
normalized quantities. The normalized sizes in the class sum to
at most one. Each slow job of work $p$ satisfies $H\le p$ at
its density, and each fast job satisfies $H\ge-p$.
In units of $2rB^2$ the change of cost from moving a net amount
$x(v)$ of work at densities at least $v$ away from the slow
machine is
\[
                \int_0^\infty \big(x(v)^2/2-x(v)D(v)\big)\,dv .
\]
This identity uses equality of the speeds, so that the diagonal
cost is invariant.

Fix a coarse level $\eta$. An interval of whole blocks that starts
at this level, contains a job of each label with work at most
$q\le b$ and has both total work and total span at most $\eta/64$
has the following property. The interval meets $|H|\le q$ by
the one-job inequalities and continuity. Since $|D|\le1$,
the marginal integral has magnitude at most $q+\eta/64$ at its
start. For large $K$, the coarse-level test therefore implies
$|D_{\mathrm{cut}}|\ge\eta/2$ there. Throughout the interval the
discrepancy has fixed sign and magnitude above $\eta/3$.
For any disjoint family of intervals only $O(1/\eta)$ fail
the two caps by total work and span.

As in Section~\ref{sec:imp-count}, the maximal runs of fixed
discrepancy sign and magnitude at least $\eta/6$ reaching
$\eta/3$ number $O(1/\eta)$. On each, $H$ is monotone on
the density gaps with slope of magnitude at least $\eta/6$.
Read jobs in the original density order in this analysis,
including through ties.

We will use the following exchange estimate. In a run with
positive discrepancy take earlier slow jobs of total work $X$
and later fast jobs of total work $Y$, and switch their machines.
For a negative run interchange the machine names. Suppose
\[
              X\le \eta/48,\qquad |X-Y|<\min_j p_j
\]
where the minimum is over the selected jobs.
Let $v_*$ be their lowest density, and $\omega $ the width between
the earlier and later groups in normalized density.
Above $v_*$ the transfer in the indicated direction is between
zero and $X$. Indeed whenever a later job is still pending its
work exceeds $|X-Y|$. The change is nonpositive there and at most
$-\Omega(\eta X)$ per unit of width between the groups. Below
$v_*$ the transfer is $X-Y$ in the indicated direction.
Optimality therefore implies
\begin{equation}\label{eq:sm-transfer}
        \omega =O\left(\frac{|X-Y|\,|H(v_*)|+(X-Y)^2}{\eta X}\right).
\end{equation}

\begin{lemma}\label{lem:sm-boundaries}
At this level the unrestricted lists cause $O(L/\eta)$ charges.
Changes of receiver between pure counted bins in different
blocks or different work ranges of a block cost
$O(J^2 L/\eta)$ charges, counting only pairs with no intervening
level change.
\end{lemma}
\begin{proof}
For the unrestricted lists consider a mixed block list as one
object. For a change between consecutive pure lists use the
interval from the first through the second block, even if some
intervening blocks have no such list. Split consecutive pairs
by parity for disjointness. Apply the two caps above, charging
exceptions separately. The remaining objects each meet
$|H|\le\delta$ in a run. Their number is bounded by counting
the blocks meeting this window on the runs, allowing two end
objects per run. Its total width is $O(\delta/\eta^2)$, so
\eqref{eq:sm-width} gives
\[
 O\left(1/\eta+\delta/(\lambda\eta^2)+\sqrt{K\delta}/\eta\right)
      = O(L/\eta).
\]

For changes between counted bins in different ranges of a single
block take that whole block. For changes between blocks use the
interval of whole blocks between and including the two endpoints.
The interblock changes split into two disjoint families by parity
in the list of blocks containing counted bins. Separate the two
kinds of objects and classify them by the ordered pair of dyadic
work ranges on the slow and fast machines at the two bins causing
the change. For the first kind, at most one object in a block
has a given pair, since ranges are processed consecutively.
There are $O(J^2)$ classes. Let $q$ be the larger upper endpoint.
Each object has a witness job on each machine in the specified
range, so one witness exceeds $q/2$, and each exceeds $\delta$.

Fix one disjoint family and class. Charge cap failures as above.
All remaining objects lie on the runs and meet $|H|\le q$.
Drop the first and last object on each run. By monotonicity,
$|H|\le q$ on all remaining objects there. If $Lq>\eta/48$,
the direct count $2/q=O(L/\eta)$ suffices. Otherwise take
the first $L$ and the last $L$ objects on a run, charging
these directly. Runs of at most $2L$ objects need no further
analysis. Choose a job of the required machine from each object
for~\eqref{eq:sm-transfer}. Starting at zero, add an unused
earlier work if the current sum is nonpositive, otherwise
subtract an unused later work. After $L$ steps the $L+1$
partial sums in $[-q,q]$ have two within $2q/L$.
The intervening steps use both signs since $2q/L<\delta$.
Thus $X,Y\le Lq$, $|X-Y|\le 2q/L$ and $X\ge q/4$
because one side contains a work above $q/2$.
The interior objects lie between the selected groups, so
\eqref{eq:sm-transfer} bounds their total span on this run
by $O(q/(L\eta))$. Count them by
\eqref{eq:sm-width}, summed over runs, including the end charges.
This gives
\[
 O\left(L/\eta+q/(L\lambda\eta^2)+\sqrt{Kq/L}/\eta\right)
           =O(L/\eta)
\]
since $q\le K^{-1/4}$, $L\asymp K^{1/4}$ and
$\eta\ge\lambda=K^{-1/8}$.
\end{proof}

\subsection{Excluding recent partial sums}

\begin{lemma}\label{lem:sm-marks}
At any coarse level $\eta$ the mixed counted bins and the changes
between consecutive pure bins in one block and one range contribute
$O(J^2 L/\eta)$ charges.
\end{lemma}
\begin{proof}
Use the three disjoint mark families of Section~\ref{sec:twoimplicit}.
Fix one family and a range $(q/2,q]$.
Group blocks by a power of two $s$ such that the number of marks
in the block is in $[s,2s)$. Then $s\le q/\delta\le L/256$
because the range is partitioned into full bins of width $\delta$.
There are $O(J^2)$ choices of range and group.

We first show that in every such block
\begin{equation}\label{eq:sm-slope}
                              |H|=O(q/s).
\end{equation}
The normalized span $\Delta$ is at most $2\delta^2/q$ by
the product cap. The block has both labels, so the one-job
tests give $|H|\le q+\Delta$, sufficient for bounded $s$.
For larger $s$ take a consecutive group of five marks in work
order spanning at most $O(q/s)$ in work. This is possible by
forming disjoint groups of five, since the mark intervals are
disjoint and lie in a range of length at most $q$. The two
outer marks are separated by at least $3\delta$. Choose opposite
receivers from them, in either orientation, and swap these two
jobs. The absolute difference $d'$ between their sizes is in
$[3\delta,O(q/s)]$. Choose the sign of the transfer to agree
with $H$ at the block top. Writing that integral as $H_0$,
the change in normalized cost is at most
\[
                -d'|H_0|+O(q\Delta+(d')^2)
\]
by~\eqref{eq:imp-swap} with $c=0$ and its quadratic bound.
Optimality gives $|H_0|=O(d'+\delta^2/d')=O(q/s)$.
Since $\Delta=O(\delta)$ this proves~\eqref{eq:sm-slope}.

If $Lq>\eta/48$ use $2/q=O(L/\eta)$ as before.
Otherwise set aside blocks violating either cap $\eta/64$
on work and span. Their marks cost $O(s/\eta)=O(L/\eta)$.
The other blocks of the group lie on the runs.
On each run take whole blocks from the beginning of the group
until at least $L$ marks have been taken, and do the same from
the end. Each collection has fewer than $L+2s$ marks and at
most $L/s+1$ blocks. If either collection cannot be formed or
the two overlap, all marks are already covered by $O(L)$.
Otherwise keep exactly $L$ marks from each collection.
Use one job per mark of the required machine for the earlier
and later selections in~\eqref{eq:sm-transfer}.

Within either list of $L$ candidates, every interval of job sizes
of length $16q/L$ contains $O(L/s)$ jobs. Indeed $16q/L\le
\delta/16$, and in any one block the jobs come from distinct
bins of width $\delta$. In particular such an interval contains
at most $2(L/s+1)\le4L/s$ candidates from a list.

Starting at zero, take $\lfloor L/2\rfloor$ signed steps, with
the same sign rule as in Lemma~\ref{lem:sm-boundaries}.
At each step exclude any choice that would put the next sum
within $8q/L$ of one of the most recent $\lfloor s/32\rfloor$
sums, including the current sum when that count is positive.
Each forbidden interval for the next sum excludes at most $4L/s$
candidates on the required side. In total at most $L/8$ choices
are excluded and at least $L/2$ jobs on that side are unused.
The construction therefore succeeds and all sums lie in $[-q,q]$.

Two sums are within $8q/L$ by their number. The intervening
steps have length at least $\lfloor s/32\rfloor+1$ in indices,
and use both signs since all sizes exceed $q/2$. Consequently
their positive and negative work totals obey
\[
            X,Y\le Lq,\qquad |X-Y|\le 8q/L,\qquad
                             X=\Omega(sq).
\]
The last assertion follows from $X+Y=\Omega(sq)$ and
$|X-Y|<q/4$. The lowest selected density satisfies
\eqref{eq:sm-slope}. Thus the span of the interior blocks on
this run is bounded by
\[
 O\left(\frac{(q/L)(q/s)+(q/L)^2}{\eta s q}\right)
                          = O\left(\frac{q}{\eta Ls^2}\right).
\]
Summing widths over the runs and using~\eqref{eq:sm-width}
with at most $2s$ marks per block gives the count
\[
 O\left(\frac L\eta+\frac{s}\eta+
        \frac{q}{\lambda\eta^2 Ls}
              +\frac{\sqrt{Kq/L}}\eta\right)
                         =O(L/\eta).
\]
This is the count for a fixed range, group and family.
Summing gives the lemma.
\end{proof}

\subsection{Implementation and cost}

Take a fine grid with the previous center and radius
$C_1\lambda B$, origin zero and spacing $B K^{-3/4}$.
At each coarse level use radius $C_1\eta B$ and spacing
\[
                         h_\eta=B\eta K^{-5/8}/J .
\]
There are eight coarse origins per level. Enumerate the
$2^3$ maps of types to machines. For each map sum the
displacements for those predictions over all previous updates
in this class, modulo the spacing. After updating the relevant
type totals, rebuild the destination queries for all maps and
apply the two-machine update procedure of
Section~\ref{sec:imp-implementation}. All other input records,
including the fine grid, are eligible sources. The labels
only distinguish the grids and need not agree with the
actual assignments of a stored history. The sums
use integer work and weight totals separately for the three types.
Start the comparison path with arbitrary defaults and follow
its three labels. When the current update is pure, its type
label repeats and the level is unchanged, the displacement is
exact on the corresponding grid. The origin only uses the current
prediction for each type, even for its past updates. Hence the
charge rules above cover every possible rounding.

The individual updates cost $O(1/b)=O(L)$ charges. Levels
change $O(1/\lambda)$ times. By
Lemmas~\ref{lem:sm-boundaries} and~\ref{lem:sm-marks}
the total at a coarse level is $O(J^2 L/\eta)$.
For the fine level use the entire class update count.
With the comparison rounding of Section~\ref{sec:imp-grid},
the sum of conditional variances in a class including the initial
squared offset is at most
\[
 O\left(B^2\sqrt K K^{-3/2}
        +\sum_{\eta>\lambda}(J^2 L/\eta) h_\eta^2\right)
                      =O(B^2/K).
\]
Here $\sum_{\eta>\lambda}\eta=O(1)$.
The deterministic sum of lengths is at most
$O(B(K^{-1/4}+J^2 K^{-3/8}))=o(\lambda B)$,
so the earlier coverage proof applies. The score and transfer
argument of Section~\ref{sec:imp-grid} and the same integral
recovery give total error $O(F/K)$.

All grids together have $R=O(K^{5/8}J^2)$ entries per cut.
For a counted bin of $h$ jobs, the sweep preprocessing still
takes $O(h\delta^{-1}\log(2h))$ operations, since the number of
source buckets is at most $1+B/M_G$ and $M_G>h\delta B$.
Allowing blocks of larger mass only decreases this upper bound.
The search takes $O(hR\log(2R)\log^2(2h))$ operations,
and the other updates, sorting and recovery fit the same total
allowance as in Section~\ref{sec:twoimplicit}. As $h\le\sqrt K$, the logarithmic factors in the search
are $J^2$ for the total grid size (spacing and levels),
$J$ for Monge search and $J^2$ for evaluation, giving $J^5$.
The sweep preprocessing $O(n\sqrt K J)$ is smaller.
The approximation argument above and the integral recovery
bound yield cost $\OPT+O(F/K)\le(1+\varepsilon)\OPT$;
all operations together take
$O(n\log(2n)+nK^{5/8}J^5)$ time.
This proves Theorem~\ref{th:smallmarks}.\qed

\section{Counting changes on three or more identical machines}
\label{sec:weighted}

In this section we prove Theorem~\ref{th:weighted}.

The algorithm processes a bin one job at a time. It keeps grids
for several possible groupings of machines with similar loads.
To bound changes between groups we count a bin with
many changes several times \emph{when choosing jobs for an exchange}.
Count preservation supplies distinct witnesses for all these uses.
Only the intervening bins will be bounded by a sum of square roots.

\paragraph{Algorithm in execution order.}
\begin{enumerate}
\item Apply the identical-machine grouping procedure of
      Appendix~\ref{app:group}. Form density classes, blocks, and
      the three job types with the parameters below.
\item Construct the data-dependent orders of the jobs within bins
      using Lemma~\ref{lem:order}. Construct the hierarchy of
      grids and labels described in Appendix~\ref{app:hierarchy}.
\item Process the jobs in those orders. From each occupied entry,
      append the current job to each machine in turn, offering the
      new history at neighboring query points with the new label.
      At block boundaries perform the upward and downward transfers
      in the hierarchy. At class boundaries use the full grids and
      the separable squared-distance transform.
\item Recover a cheapest final history, expand all groups and
      restore Smith order on each machine. The fixed diagonal term
      of the objective must be that of the original jobs.
\end{enumerate}
The comparison schedule and the repeated witnesses in the following
proof determine one path through these tables, not a choice the
algorithm must know in advance.

\paragraph{Table entries.}
The key consists of a cut, hierarchy node, map from the
three types to receivers, and the $d$ integer query indices
in that node's basis. The value is a cost $f$, the actual
machine times $U$ (or, equivalently, integer machine work
totals) and a predecessor pointer with the last machine
decision. The full grids used between classes have no
receiver labels. Every history assigns each processed
grouped job integrally. A hierarchy conversion changes its
key but leaves its actual cost and loads unchanged.

\subsection{Setup and the comparison schedule}
Take $K$ a power of $2^{20}$ within a constant factor above a
sufficiently large multiple of $k$, and put
\[
 J=\log_2(2K),\quad \delta=K^{-1/2},\quad b=K^{-3/10},
 \quad\lambda=K^{-1/10},\quad L=K^{3/10}.
\]
\begin{center}\small
\begin{tabularx}{0.95\textwidth}{@{}l l X@{}}
\toprule
Parameter & Value & Role \\
\midrule
$\delta$ & $K^{-1/2}$ & Bin width \\
$b$ & $K^{-3/10}$ & Large-job threshold \\
$\lambda$ & $K^{-1/10}$ & Last hierarchy level and block cap \\
$L$ & $K^{3/10}$ & Repeated-witness exchange length \\
$h/C$ & $K^{-13/20}/J$ & Base spacing in hierarchy \\
\bottomrule
\end{tabularx}
\end{center}
The component-change bound will be $O_m(J^2L/z)$
at level $z$. With spacing $z^{3/4}h$ the resulting
variance sum is $O_m(J^2 Lh^2\sum_z\sqrt z)$.
The exponent $13/20$ is determined by
$J^2L h^2=C^2/K$. The final unresolved coordinates use
spacing $\lambda h$ because every grouped job may cause
rounding on such an axis.

Use unit speeds and the class scales of~\eqref{eq:classes}.
By Lemma~\ref{lem:scales}, $\sum_t r_t \widehat B_t^2=O_m(\OPT)$.
Apply Lemma~\ref{lem:group-identical} once, preserving work
and weight totals with $O_m(\sqrt K)$ jobs per class. Denote the
original and grouped diagonal constants by $D_0$ and $D_g$
respectively: for a set of jobs the diagonal constant is
$\frac12\sum_j p_j w_j$. For
$L_i(v)$ the work on $i$ at densities at least $v$, this step
raises the optimum of $\Phi=\sum_i\int L_i(v)^2\,dv/2$ by
$O_m(\OPT/K)$. The DP uses the actual prefix cost of the grouped instance;
at every cut the grouped prefix diagonal is independent of
its assignment. At the final cut first restore Smith order
on the grouped machines; this cannot increase the actual
cost, and it makes the cost exactly $\Phi+D_g$ by
\eqref{eq:profile}. Subtract $D_g$, expand (which cannot
increase $\Phi$), and restore $D_0$.
In a class abbreviate $B=B_t,r=r_t,C=\widehat B_t$. Use the three caps
of Section~\ref{sec:twoimplicit}, with the new parameters. Thus
\eqref{eq:imp-block} holds. Use the same three size types as
in Section~\ref{sec:smallmarks}. Process the large jobs individually,
then the counted bins in the same order of scales and bins, then
the small list in density order. Inside each counted bin of $\ell$
jobs use the planar order of Lemma~\ref{lem:order} on
$(1/p_j,\rho_j)+(\xi j,\xi j^2)$ with a positive infinitesimal.
There is no further division into pieces. All jobs use individual
integral transitions in the algorithm.

Fix a grouped optimum. We construct a comparison schedule
with the following properties. The integral
comparison schedule keeps each large job on its old machine.
In a bin it preserves each machine's \emph{number} of jobs, and
has $O_m(\sqrt\ell)$ changes of machine. In the final list it
has $O_m(1)$ changes, using only machines present in that list
in the grouped optimum. Its cost in the specified order is
within $O_m(\OPT/K)$ of the grouped optimum. At block boundaries
its prefix loads and its remaining weights scaled by $1/r$ differ
from those of that optimum by $O_m(C/\sqrt K)$.

To prove these properties, take $H_i(v)=\int_0^v L_i(w)\,dw$
in the grouped optimum, linearize $H_i$ in each block using
its value at the top density and the prefix load as slope.
The error per unit work is at most $M_G\Delta_G$. Minimize the
resulting linear cost fractionally in each bin subject to fixed
loads and job counts per machine. In the notation of
Lemma~\ref{lem:support-order}, the coefficients $b_i$ are the
initial loads and $c_i=0$. The lemma gives a fractional assignment
no more expensive in the linearization than the original one, at
most $2m$ split jobs, and $O_m(\sqrt\ell)$ changes for every
supported choice. Its cycle rounding preserves counts and marginals.
The work diameter is $O_m(\delta B)$ since the split jobs have
work differences at most $\delta B$. In the small list preserve
only work, filling consecutive portions by increasing initial load.
This minimizes the linearization by rearrangement, since the jobs
are in decreasing density order and the constant term per machine
is fixed by the work quota. Round the at most $m-1$ split jobs
with their marginals. The same diameter bound applies.
Couple the choices by Lemma~\ref{lem:pending}.
This preserves marginals and bounds whole-block work errors
within each class by $O_m(\delta B)$.
For the expected cost, the linear term in the change of
$\Phi$ equals that of the fractional assignment by the preserved
marginals. The error in the linearization is $O(M_G^2\Delta_G)$
in each block. The integrated squared error from whole blocks is
$O_m(F/K)$ by~\eqref{eq:imp-conv}. At a density inside $G$,
the additional work error on any machine is at most $M_G$.
Reordering pairs within $G$ changes their costs by at most
$M_G^2\Delta_G$. Thus these contributions sum to
$O_m(\sum_G M_G^2\Delta_G)=O_m(\OPT/K)$ by the product cap.
Fix an integral outcome of at most the expected cost.
For the remaining weights use one
density per block and summation by parts. Restoring actual densities
costs at most $2\sum_G M_G\Delta_G=O(rB/\sqrt K)$ in the class
by the product cap and Cauchy--Schwarz on the square roots.
Summing the work and weight errors across classes gives the stated
bound with $C$.

\subsection{Counting with repeated witnesses}

Within the class use units of $B$ for work and $r$ for density.
For a pair $i,j$ write $D$ for their prefix work difference
and $H(v)=\int_0^v D(a)\,da$ using the grouped optimum in these
units. Use actual cuts within ties. For each dyadic level
$z=1,1/2,\ldots,\lambda$ keep an edge active when
$\max(|D|,|H|)\le8z$ at the block start, inactive at values
at least $16z$, and otherwise keep its previous state, initially
inactive. The components form nested partitions. The root at
one is connected, and the number of changes at $z$ is
$O_m(1/z)$ by total variation. There are $O_m(1/\lambda)$
changes of the hierarchy.

\begin{lemma}\label{lem:weighted}
At each level $z$ the number of changes of receiving component
in the comparison schedule, counted separately in the subsequence
of each of the three types, is $O_m(J^2 L/z)$ per class.
\end{lemma}
\begin{proof}
Charge changes of partition directly, at most once per type per
change. The large type has $O(1/b)=O(L)$ jobs. For the others
work with fixed pairs $i,j$ in distinct components. We give details
of the intervals used to count changes across bins.

In the grouped optimum a job on $i$ of normalized work $p$ satisfies
$H\le2p$ at its density, and a job on $j$ satisfies $H\ge-2p$,
by moving it. An interval of whole blocks containing one such job
on each machine of size at most $q\le b$ meets $|H|\le2q$.
For disjoint intervals charge separately the $O(1/z)$ of work
or density span exceeding $z/4$. On the rest, if the machines
are separated at the start then $|D|>8z$ there, since $|D|\le1$
and $2q+z/4<8z$. Hence the discrepancy is of constant sign
and exceeds $6z$ in magnitude throughout. There are $O(1/z)$
maximal runs of cuts of one sign and magnitude at least $z$
reaching $6z$, by total variation. The function $H$ is monotone
on the gaps of each run, with absolute slope at least $z$.
For a single block carrying both witnesses the caps already
give the needed work and span bounds.

For the small type count the mixed lists and transitions between
successive pure lists with different components. Each machine
used has a witness in the grouped optimum. For a transition take
the interval from the first block through the second. Split
consecutive pairs by parity to give disjoint intervals, treating
mixed lists separately. For each machine pair the window
$|H|\le2\delta$ has total width $O(\delta/z^2)$ on the runs.
Each interval meets this window, so \eqref{eq:imp-block}
and the two end allowances per run bound their number by
$O(1/z+1/\lambda+\sqrt{K\delta}/z)=O(L/z)$.
Each mixed list costs only constantly many changes.

For counted bins in different blocks or different dyadic ranges
of the same block, use the same intervals and parity split as
in Lemma~\ref{lem:sm-boundaries}. Classify by machine pair and
the two ranges of the witnessing jobs. There are $O_m(J^2)$
classes. Each class within a block has at most one boundary
of the indicated ranges. Let $q$ be the larger range endpoint.
One witness exceeds $q/2$, and each exceeds $\delta$.
If $Lq>z/8$, count the $O(1/q)=O(L/z)$ larger jobs.
Otherwise drop the two end intervals of each run so $|H|\le2q$
on the remaining intervals there. Take the first and last $L$
intervals, allowing $O(L)$ for short runs. With $D>0$ take
one earlier job on $i$ per interval and one later job on $j$
per interval, reversing names if $D<0$. Alternately add unused
earlier job sizes at nonpositive partial sums and subtract unused
later job sizes otherwise. Two of the $L+1$ sums in $[-q,q]$
are within $2q/L<\delta$. Thus the intervening terms include
both signs and give totals $X,Y\le Lq$ with $X\ge q/4$.
Exchange these jobs. Above the lowest selected density $v_*$
the transfer $x(v)$ is between zero and $X$ in the indicated
direction. Indeed while a later job remains, its work exceeds
the mismatch. The change in $\Phi$ in units of $rB^2$ has
integrand $x(v)(x(v)-|D(v)|)$ there. Across the interior
it saves at least $7Xz/8$ per unit width. Below $v_*$ the
increase is at most
\[
                2(X-Y)^2+|X-Y|\,|H(v_*)| .
\]
Thus the interior width is $O(q/(Lz))$ per run. Counting blocks
again gives $O(L/z+1/\lambda+\sqrt{Kq/L}/z)=O(L/z)$
per class of boundaries.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{0.9mm}
\begin{picture}(147,39)
\put(3,34){\vector(1,0){140}}
\put(70,37){\makebox(0,0){increasing work within a range}}
\put(4,17){\framebox(33,9){$i, i$}}
\put(37,17){\framebox(33,9){$i, j$}}
\put(70,17){\framebox(33,9){$j, j$}}
\put(103,17){\framebox(33,9){$i, i$}}
\put(38,28){\line(1,0){31}}
\put(53,30){\makebox(0,0){mixed}}
\put(72,12){\line(1,0){62}}
\put(72,12){\line(0,1){3}}
\put(134,12){\line(0,1){3}}
\put(103,8){\makebox(0,0){pure adjacent bins}}
\put(54,4){\makebox(0,0){internal change}}
\put(54,6){\vector(0,1){10}}
\end{picture}
\caption{Example of marks within a work range. Here $i$ and $j$
belong to different receiving components. The mixed bin is
charged for its internal change and adjacent boundaries;
the last two pure bins receive a separate mark. The two
parity families of pure-bin pairs are counted separately
to ensure disjoint witnesses.}
\label{fig:marks}
\end{figure}

It remains to count changes in a block within a range $(q/2,q]$;
Figure~\ref{fig:marks} illustrates the marks used in this case.
Mark a bin using two or more components and give it weight
one plus its number of internal component changes. A weight
covers the internal changes and, up to a constant, both adjacent
boundaries. Among the remaining pure bins mark each adjacent
pair with distinct components, with weight one, in two parity
families as before. Work within one of the three disjoint families.

A mark of weight $w$ on $\ell$ jobs has $w=O_m(\sqrt\ell)$.
Choose a pair of machines in distinct components with at least
$\lceil w/c_m\rceil$ jobs each in the mark in the grouped
optimum, for a sufficiently large constant $c_m$. Indeed each
of the $w-1$ internal changes in a mixed bin has a pair of
actual machines at its ends. Some pair occurs
$\Omega_m(w)$ times and a job participates at most twice.
The counts on each machine in the bin are preserved.
The assertion for a pair of pure bins follows using one job
on each side. Give the mark this many copies, with disjoint
witnesses on each machine across the copies. All copies of one
mark are assigned to the same pair.

Fix such a machine pair and the range. Group blocks by the dyadic
$t$ satisfying
\[
            t\le\max(\delta,|H(v_0)|)<2t
\]
at top density $v_0$. Here $t=O(q)$ and $|H|\le 4t$
throughout, by both witnesses and span at most $2\delta^2/q$.
A block has $O(q/t)$ distinct marks of this group.
For $t=O(\delta)$ this is the bin count. Otherwise group each
five consecutive marks in work order disjointly. The outside
two allow a swap with either sign of net work transfer and
magnitude $d'$ between $3\delta$ and the work span of the group,
using the full bin intervals. Choose the favorable sign.
The normalized cost change is at most
\[
             -d' |H(v_0)|+O((d')^2+q\Delta)
\]
where $\Delta$ is normalized block span. This follows by using
the marginal at the block top for both jobs, then integrating the
squared net transfer below the block and the squared within-block
transfer on it. Since $q\Delta\le2\delta^2$, optimality gives
$t=O(d')$. The disjoint group spans sum to at most $q$.

If $Lq>z/8$ again count all jobs of this size. Otherwise
take the first $L$ and last $L$ \emph{copies} on each run,
in whole-block order, allowing an arbitrary order within a block.
Charge $O_m(L)$ per run, including the two inner boundary blocks.
Indeed one block contains at most
\[
 O_m\left(\sum_{\mathrm{marks}}\sqrt{\ell}\right)
       =O_m\left(\sqrt{(q/\delta)(2/q)}\right)
       =O_m(K^{1/4})
\]
copies by disjointness and Cauchy--Schwarz. If the two collections
meet in a block this already accounts for the run.

Repeat the preceding signed-sum exchange using one distinct
earlier or later witness per copy on the appropriate machine.
Now $X\ge q/2$, $|X-Y|\le2q/L$ and $|H(v_*)|\le4t$.
Since $q/L\le\delta$, the interior width per run is $O(t/(Lz))$.
Over all runs the number of \emph{distinct} interior marks
is at most
\[
         O\left(\frac qt\left(\frac1z+\frac1\lambda+
                         \frac{\sqrt{Kt/L}}z\right)\right)
\]
by \eqref{eq:imp-block}. At most $2/q$ jobs occur in these
marks. Only now apply Cauchy--Schwarz to their weights to get
\[
 O_m\left(\sqrt{\frac1{tz}+\frac1{t\lambda}
                        +\frac{\sqrt{K/(tL)}}z}\right)
                   = O_m(L/z).
\]
Indeed $t\ge K^{-1/2}$, $\lambda=K^{-1/10}$ and $L=K^{3/10}$.
There are $O(J^2)$ choices of $q,t$. This proves the lemma.
\end{proof}

\subsection{Grids and cost}

Use the hierarchy of grids in Appendix~\ref{app:contrast}
with one label per type and base spacing
\[
                           h=C K^{-13/20}/J .
\]
\begin{figure}[htbp]
\centering
\setlength{\unitlength}{0.9mm}
\begin{picture}(145,58)
\put(47,46){\framebox(51,8){$\{1,2,3,4\}$}}
\put(59,46){\line(-1,-1){16}}
\put(87,46){\line(1,-1){16}}
\put(26,22){\framebox(34,8){$\{1,2\}$}}
\put(86,22){\framebox(34,8){$\{3,4\}$}}
\put(34,22){\line(-1,-1){10}}
\put(51,22){\line(1,-1){10}}
\put(94,22){\line(-1,-1){10}}
\put(111,22){\line(1,-1){10}}
\put(15,4){\framebox(18,8){$\{1\}$}}
\put(52,4){\framebox(18,8){$\{2\}$}}
\put(75,4){\framebox(18,8){$\{3\}$}}
\put(112,4){\framebox(18,8){$\{4\}$}}
\put(105,50){\makebox(0,0)[l]{level $1$}}
\put(123,26){\makebox(0,0)[l]{level $z$}}
\put(132,8){\makebox(0,0)[l]{finer}}
\end{picture}
\caption{An example of nested machine partitions on four
machines. Each strict binary split adds a coordinate comparing
the mean loads of its two children. Coordinates resolved
above a conversion retain their basis and spacing. Other
hierarchy choices are also tried by the algorithm.}
\label{fig:hierarchy}
\end{figure}
Figure~\ref{fig:hierarchy} shows one possible hierarchy.
We detail the dependence on the parameters. The coordinates come
from binary splits of components, using the differences of means
on the two children as coefficients. For a split first introduced
at $z$ take radius $O_m(z C)$ with a sufficiently large constant
and spacing $z^{3/4}h$ up to dyadic rounding. Use the same rule
for unresolved coordinates at intermediate nodes and spacing
$\lambda h$ for final unresolved coordinates. Include a full
table of spacing $h$ for class transfers. Each nonfinal
axis contributes $O_m(z^{1/4}C/h)$ positions and each final
unresolved axis contributes $O_m(C/h)$. Summing the levels
geometrically per axis and allowing the boundedly many binary
tree shapes and $m^3$ label choices gives $O_m((C/h)^d)$
positions in total, including the intermediate nodes.

Let $\bar U,\bar V$ denote centered prefix loads and centered
remaining weights, respectively, and put $\gamma=1/r$.
The comparison query $\bar U^*-\gamma\bar V^*$ translates
by $(p_j+\gamma w_j)(e_i-\mathbf 1/m)$ for receiver $i$.
The origin sums these translations over all previous jobs of
the class with each type's predicted receiver. A split coefficient
translates exactly when the latest receiver of that type and the
new one lie in the same component at the split level. At a
partition change allow one additional charge per type. The
upward and downward passes through the hierarchy of tables
permit a change of hierarchy with total conditional variance
$O_m(h^2)$ and sum of lengths $O_m(h)$ by geometric summation
on each path. For an oversized singleton ascend to the root, perform its update
on the full range there and then descend. Charge both conversions
and the update separately. Together with hierarchy changes these
cost $O_m(1/\lambda)$
events.

As in Lemma~\ref{lem:grid-potential}, round to neighboring corners
with the exact conditional mean for the analysis. On resolved axes use
Lemma~\ref{lem:weighted}. For the final unresolved axes charge
each of the $O_m(\sqrt K)$ grouped jobs. This bounds the variance
sum by
\[
 O_m\left(h^2\left[1+1/\lambda+J^2 L\sum_z z^{1/2}
                             +\sqrt K\lambda^2\right]\right)
                       =O_m(C^2/K).
\]
The sum of absolute error bounds is
\[
 O_m\left(h\left[1+1/\lambda+J^2 L\sum_z z^{-1/4}
                       +\sqrt K\lambda\right]\right)
                       =o(\lambda C).
\]
Thus the comparison stays in range. Indeed within a component
the two normalized differences are $O_m(z)$ at the block top,
which bounds the corresponding contrasts of the ideal query
by the identity $H_i(v_0)=v_0 U_i+V_i$ in original units.
Allow the comparison errors at block cuts and $O(\lambda B)$
inside nonsingletons. Each split compares children in a parent
component one level higher.

Apply Lemma~\ref{lem:grid-potential} with unit speeds,
$a=\bar U$ and $v=\bar V^*$. The previous estimates verify
the variance bound and the grid coverage, and the class transfers
of Appendix~\ref{app:contrast} satisfy part 3 of the lemma.
The initial and boundary charges are bounded by the same
class-scale estimates. Thus some final history has excess
$O_m(\sum_t r_t\widehat B_t^2/K)=O_m(\OPT/K)$ over the
integral comparison in the specified order. It costs
$\OPT+O_m(F/K)$ after expansion and restoration of the
original diagonal term. Choosing the constant in $K=\Theta_m(k)$
gives cost at most $(1+\varepsilon)\OPT$.

All these passes and direct offers take linear time in total
table size per grouped job on the word RAM, with the origin
computed from the three pairs of type totals.
The factor $J^d$ in $(C/h)^d=K^{13d/20}J^d$
comes from the spacing factor $1/J$ on each axis.
The weighted sum over hierarchy levels is geometric, so no
extra $J^d$ is needed here. The planar order
construction costs $O(\ell^3\log(2\ell))$ per bin. As
$\ell\le\sqrt K$, its cost per job is $O(K\log(2K))$,
within the claimed bound for $d\ge2$. Grouping, sorting and
expansion fit the stated time. This proves
Theorem~\ref{th:weighted}.\qed

\section{Choosing orders for small jobs on uniformly related machines}
\label{sec:minty}

In this section we prove Theorem~\ref{th:minty}.

Put $Q=\binom m2$. We use one projection for each pair of machines.
For the smaller jobs we try orders adapted to the starting times
of the block. The comparison can choose its order before any
table rounding takes place. To afford the trials, we group query
positions together with the times of their actual histories.
We localize the computation separately for each group. For the other
jobs we combine the exchange for unequal speeds in
Section~\ref{sec:twoimplicit} with the counting of repeated witnesses
in Section~\ref{sec:weighted}. We give the details, including the
dependence on the slowest eligible speed.

\paragraph{Algorithm in execution order.}
\begin{enumerate}
\item If the instance satisfies the large-instance threshold, run
      Lemma~\ref{lem:large-n}. Otherwise form the density classes,
      their blocks, and the job types as below.
\item For each ordinary job or bin use the predetermined order and
      the hierarchy of tables. Try assignment to every machine
      from each occupied query. Merge offers by the actual
      quadratic score; transfer between hierarchies at block
      boundaries and between full grids at class boundaries.
\item For each second-type list, try every radius in the specified
      finite sequence. In each leaf table group incoming entries
      into cells, select a representative history in each cell,
      delete the entries failing the specified test, and try the
      slope vectors near the representative. Apply the description
      of orders below to the restricted tables, merging the
      alternatives by minimum score after processing the same set
      of jobs. Merge again over the cells, slopes and radii.
\item Retain the winning pointers throughout. Return the final
      integral history of least actual cost and restore Smith order.
\end{enumerate}
The comparison schedule chooses one of the tested possibilities
for the analysis. Its loads and weights are not input to the
algorithm; the tested slopes and radii are constructed from job
data and stored histories only.

\paragraph{Table entries.}
Use the same integral records as in Section~\ref{sec:weighted}
with one label for each job type defined below. The type count
depends only on $m$. During a second-type list the temporary
table key additionally identifies a radius, one incoming cell,
a slope trial and a node of the order description. These
are iteration indices, not extra fields in the final full
grid. Table entries in alternative computations may be merged
only after they have processed exactly the same set of jobs;
at such a merge the cumulative type totals and grid origins
agree. The score compares actual histories, independent of
the order by which they reached that key.

\subsection{A family of orders for fixed projections}

A computation on a set of jobs can concatenate computations on
disjoint subsets covering that set. It can also branch between
computations on the same set, taking the pointwise minimum at
the end. Count all occurrences of jobs in this description,
including every branch. An order represented by the description
chooses one alternative at each branch visited.

\begin{lemma}\label{lem:projection-orders}
For $q\ge1$ fixed, let $q$ strict orders be given on $\ell$ jobs.
One can construct a description with
$O_q(\ell\log^{q-1}(2\ell))$ job occurrences in
$O_q(\ell\log^q(2\ell))$ time. For any one threshold in each order,
some represented order has
$O_q(\log^{q-1}(2\ell))$ runs of constant threshold signs.
The property holds on any subsequence with the same bound.
\end{lemma}
\begin{proof}
For $q=1$ use the given order.
Otherwise take the ranks in the first two orders as integer points
in a square of power-of-two side at most $2\ell$.
Recursively divide into four equal squares through side one.
At each nonempty nonsingleton node try three alternatives.
Concatenate its nonempty children in a fixed order, or solve the
same subset with either of the first two orders removed, using
the construction for $q-1$. Use one job at a singleton.
A job belongs to $O(\log(2\ell))$ ancestor squares. This proves
the occurrence bound by induction and allows fresh sorting of
the subsets for the stated time. For given thresholds use a
reduced description wherever either test is constant. At a given
depth at most one square has both tests nonconstant, since both
rank intervals must straddle their respective cuts. Hence only
$O(\log(2\ell))$ reduced descriptions or singletons are visited.
Induction gives the run bound. Deleting jobs cannot increase it.
\end{proof}

\subsection{Scales and comparison orders}

Use a power of two $K$ within a constant factor above a sufficiently
large multiple of $k$, and $J=\log_2(2K)$. For $n\ge K^{d+4}$
use Lemma~\ref{lem:large-n}. Henceforth $n<K^{d+4}$.
Normalize maximum speed to one, put $s_*=\min_i s_i$, and take
\[
 u=\min\{1/7,\log_K(1/s_*)\},\quad
 c=3(1+u)/8,\quad \beta=(1+c)/2,\quad
 L=\lceil K^c\rceil,\quad \lambda=K^{-(1-c)/2}.
\]
\begin{center}\small
\begin{tabularx}{0.96\textwidth}{@{}l l X@{}}
\toprule
Parameter & Value & Role \\
\midrule
$u$ & $\min\{1/7,\log_K(1/s_*)\}$ & Speed-range exponent \\
$c$ & $3(1+u)/8$ & Small-work threshold exponent \\
$\beta$ & $(1+c)/2$ & Base spacing exponent \\
$L$ & $\lceil K^c\rceil$ & Exchange length \\
$\lambda$ & $K^{-(1-c)/2}$ & Last hierarchy level \\
$h_v/C$ & $K^{-\beta}/(J\sqrt{b_v})$ & Speed-dependent base spacing \\
\bottomrule
\end{tabularx}
\end{center}
The level-$z$ change bound will be $O_m(J^2L/z)$.
The corresponding variance bound uses
$K^{-2\beta}L=O(1/K)$. The choice of $\lambda$
ensures that $K\lambda^2=K^c=\Theta(L)$ even when every
one of $O_m(K)$ updates is charged on an unresolved axis.
The speed-dependent grid saves a factor $K^{u/2}$ in the
total number of positions. The remaining constraint on
$c$ is the signed exchange estimate below; the cap
$u\le1/7$ allows a uniform bound for all speed ratios.

Thresholds and spacings can all be powers of two to constant
factors. In particular $3/8\le c\le3/7$. Write $F$ for the
cost on a fastest machine in density order. Then
$\OPT\le F\le m\OPT$ by the load profile identity.

Use the density classes of Section~\ref{sec:classes}, now indexed
by $a$. There are $O_m(J)$ classes by the bound on $n$ and the
polynomial input bound. In particular
$\sum_a r_a \widehat B_a^2=O_m(F)$ by Lemma~\ref{lem:scales}.
Within one class put $r=r_a$, $B=B_a$, $C=\widehat B_a$.
Until the table description use units $B$ for work and time, $r$
for density, $rB$ for weight and $rB^2$ for cost, except where
original units are indicated.

Fix an integral optimum in density order throughout.
Let $U_i$ be its prefix work divided by speed and $V_i$ the
remaining weight divided by speed. Write $U_i(v)$ for the time
through densities at least $v$ and
$H_i(v)=\int_0^v U_i(y)\,dy$. At cuts in the class,
$U_i\le1$, $V_i\le 2$ and $H_i(v)=v U_i+V_i$
at the cut density, also within ties.
A job $j$ assigned to $i$ satisfies
\begin{equation}\label{eq:proj-flip}
 H_i(\rho_j)-H_l(\rho_j)\le w_j/s_l
\end{equation}
by Lemma~\ref{lem:move}.
In particular total class work on $i$ is at most $s_i$.

Form longest consecutive blocks $G$ of work $M_G$ and density
span $\Delta_G$ satisfying
\[
     \Delta_G\le 1/(J\sqrt K),\qquad M_G\Delta_G\le 1/K.
\]
For $f$ disjoint portions of the list of total density width $w$
the number of blocks met is
\begin{equation}\label{eq:proj-block}
               O(f+J\sqrt{Kw}).
\end{equation}
Apply Lemma~\ref{lem:block-count} in normalized class units
with $B=1$, the work cap omitted, $D_0=1/(J\sqrt K)$
and $A_0=1/K$. Since $w\le1$, we have $w\le\sqrt w$.

Write $M_{Gi}$ for original optimum work on $i$ in $G$, and set
\[
 R_G=\sum_i M_{Gi}/\sqrt{s_i},\qquad
 A=\sqrt{F/(rK)}.
\]
The quantity $A$ is in original units. We use
\begin{equation}\label{eq:proj-sum}
 \sum_G R_G\le m,\qquad
 \sum_G\Delta_G R_G^2\le m\sum_{G,i}\Delta_G M_{Gi}^2/s_i
                    \le m^2/K .
\end{equation}
Choose for comparison a dyadic $D$ in original units with
\begin{equation}\label{eq:proj-d}
                  A+B R_G\le D<2(A+B R_G).
\end{equation}
The algorithm tries all dyadic values covering this range for
$0\le R_G\le m$, only $O_m(J)$ trials since $rB^2=O_m(F)$.

Use the speed norm $\|x\|_s^2=\sum_i s_i x_i^2$ and a bar for
centering by the speed-weighted mean. Let $U^0$ denote the
original optimum times just before $G$. Choose a vector $a$
in the centered space approximating these times, in class units,
with
\begin{equation}\label{eq:proj-approx}
                  \|B(a-\bar U^0)\|_s=O_m(D).
\end{equation}
The precise fixed rounding will be given below. It depends only
on the original optimum, the chosen radius and the block hierarchy.

Partition each block by the set
$I_j=\{i:p_j\le s_i K^{-c}\}$. There are at most $m+1$ sets.
For the empty set process the jobs in density order. For each
other set put $s=\min_{i\in I_j}s_i$ and $\delta=\sqrt{s/K}$.
Use two separate types for this set, processing one at a time
in a fixed order.
\begin{enumerate}
\item For $p_j>\delta$ use consecutive dyadic ranges $(q/2,q]$,
then consecutive work bins of width $\delta$ within each range,
and pieces of at most $\lceil K^{7/20}\rceil$ jobs within each
occupied bin, filling all but the last. Within a piece use the
lifted order on $(1/p_j,\rho_j,w_j)$ of
Lemma~\ref{lem:order} with the perturbation of
Lemma~\ref{lem:support-order}.
\item For $p_j\le\delta$ use Lemma~\ref{lem:projection-orders}
with the $Q$ orders given by all pairs $i,l$, $i<l$,
sorting by the values
\begin{equation}\label{eq:proj-tests}
 (a_i-a_l)\rho_j+
       (1/s_i-1/s_l)w_j/2+\xi(i-l)j .
\end{equation}
Here $\xi$ is a positive infinitesimal, so ties in the rational
part are ordered by the last coefficient.
\end{enumerate}
All table updates use integral jobs and try every machine.
Only for comparison freeze each job assigned outside its set
in the original optimum, leaving its machine unchanged.
There are $O_m(L)$ frozen jobs per class by the bound on work
per machine.

\paragraph{Choosing an integral comparison.}
Omit the frozen jobs in the modifications. Linearize the fractional
objective~\eqref{eq:profile}. In each piece of
the first type preserve the original counts and work per machine,
minimizing the linear cost with coefficients per unit work
\[
       H_i(v_0)+U_i^0(\rho_j-v_0)+w_j/(2s_i)
\]
where $v_0$ is the block top. Perturb the job sizes also in the quota
constraints, using the same original assignment for the perturbed
right sides. A limiting vertex solution along fixed supports has
linear cost at most that of the original assignment. Perturb the starting slopes
by $i\xi$ as well to separate tied machines. Lemma~\ref{lem:support-order} gives at most $2m$ split jobs and
$O_m(\sqrt \ell)$ changes on any supported rounding of a piece
of $\ell$ jobs. Use count-preserving cycle rounding with the
given marginals.

In each list of the second type preserve only the work quotas,
replacing $U^0_i$ by $a_i$ and adding $\xi i j$ per unit work.
A vertex splits at most $m$ jobs. The work quota dual prices
add one constant per machine, so support comparisons are threshold
tests on \eqref{eq:proj-tests}. For each pair at most one job
ties since all values are distinct. Take a sequence of positive
perturbations tending to zero with the same vertex and threshold
signs, including equality, passing to a subsequence if necessary.
There are finitely many vertices of the fixed feasible polytope
and finitely many sign records. The vertex minimizes the true
unperturbed linearization with slope $a$. For a fixed pair the infinitesimal perturbation makes the
job keys distinct. Place each dual-price threshold
to either side of a possible tied job. Away from the $O_m(1)$
ties the receiver is determined by the signs. Choose the order
in Lemma~\ref{lem:projection-orders} for these thresholds.
Every supported rounding has $O_m(J^{Q-1})$ changes in it,
excluding frozen jobs. Round the split jobs with their marginals.
The prescribed orders of both types include the frozen jobs
in their original positions in those orders.

For each machine $i$ the diameter of the work outcomes per
piece or list is
\begin{equation}\label{eq:proj-diam}
               O_m(\min\{\sqrt{s_i/K},s_i K^{-c}\}).
\end{equation}
For the first type use count preservation, the bin width and
eligibility. For the second use the job bound and eligibility.
Couple the distributions throughout each class in prescribed order
by Lemma~\ref{lem:pending},
normalizing coordinates by these minima. At most $m$ distributions
are pending at any whole-piece or whole-list cut, by linear
dependence of $m+1$ probability transfers. Thus all marginals
are preserved and work errors since the class start have the
same bound at all such cuts.

We check the cost in the chosen orders. The exact marginal per
unit work in the fractional load profile with linear diagonal is
$H_i(\rho_j)+w_j/(2s_i)$. Using the block linearization initially
with $U^0$ costs at most $\Delta_G M_{Gi}/s_i$ per unit.
Changing to $a$ introduces at most $O_m(\Delta_G D/(B\sqrt{s_i}))$
per unit after removing the common shift, which cancels for each
job. Both allocations use $M_{Gi}$ work. Hence the expected
linear increase in original units over all blocks of a class
is at most
\[
 O_m\left(r B^2\sum_G\Delta_G R_G^2+
             r B A\sum_G\Delta_G R_G\right)
      = O_m\left(\frac{rB^2}K+
                  \frac{\sqrt{rF} B}{KJ}\right)
\]
by \eqref{eq:proj-sum}, \eqref{eq:proj-d} and the span cap.
Summing gives $O_m(F/K)$.

For the quadratic remainder, the cumulative work errors on $i$
from whole blocks at density $v$ in original units are bounded by
$O_m(\sqrt{s_i/K}\sum_{a:2r_a\ge v}B_a)$.
The integral of the square of the sum is $O_m(F)$ by geometric
decay in the class distance. The partial block adds
$O_m(M_{Gi}+\sqrt{s_i/K})$ in class units over width $\Delta_G$
by monotonicity and the endpoint bounds. Integrating its square
divided by $s_i$ uses \eqref{eq:proj-sum} and
$\sum_G\Delta_G\le1$. Reordering the jobs within each block
costs at most the span times the sum over machines of squared
rounded work divided by speed, covered by the same calculation.
Fix an integral outcome of cost at most $\OPT+O_m(F/K)$.
All radii, slopes, orders and receivers on this comparison
are now fixed independently of the tracking process below.

At whole-block cuts the change from the original optimum in each
time or remaining weight divided by speed and by $r$ in original
units is $O_m(CK^{-c})$, by the second bound in
\eqref{eq:proj-diam}. For weights use one density per block
and sum by parts, with restoration of actual densities costing
$O_m(rB/\sqrt K)$ per machine after division by speed by the
span cap. Sum using $C$. Also at a block start the speed norm
of the time error in original units is $O_m(C/\sqrt K)=O_m(A)$
by the first bound of \eqref{eq:proj-diam}. At every cut
inside the block the comparison time vector is within $O_m(D)$
in speed norm of $B U^0$, by monotonicity and
\eqref{eq:proj-d}. The sum of the speed norms of all centered
time and scaled weight increments in this block is $O_m(D)$
by the same endpoint bounds and $1\le\rho_j\le2$.

\subsection{Counting changes with different speeds}

Use the original optimum at each block start. Put
\[
 b_G=\max_i M_{Gi}/s_i,\qquad
 T_{il,G}=\max\{b_G,|U_i^0-U_l^0|,|H_i(v_0)-H_l(v_0)|\}.
\]
At dyadic levels $z=1,1/2,\ldots,\lambda$ activate edge $il$
for $T_{il,G}\le8z$, deactivate for $T_{il,G}\ge16z$ and
otherwise keep its previous status, initially inactive.
Components are nested with one root at level one.
Since $\sum_G b_G\le m$ and the time and integral coordinates
are bounded and monotone, each pair sequence has bounded variation.
The partition changes $O_m(1/z)$ times at level $z$ and the
hierarchy changes $O_m(1/\lambda)$ times in all.

\begin{lemma}\label{lem:proj-changes}
At each level $z$, in the subsequences of the types in one class,
the comparison has a total of $O_m(J^2 L/z)$ changes of
receiving component. The number of individual receiver changes
is $O_m(K)$.
\end{lemma}
\begin{proof}
Charge the frozen interruptions directly and any intervening
partition changes at most once per type. Omit frozen jobs below.
The individual count follows from the second type's run bound
and \eqref{eq:proj-block}, since $J^Q\sqrt K=O_m(K)$
and the first type has only
$O_m(K^{(1+u)/2})$ jobs. Indeed in any nonempty range of that
type, writing $q=K^{-v}$ and $s=K^{-u'}$, one has up to
$O(1/J)$ slack
\begin{equation}\label{eq:proj-range}
             c+u'\le v\le (1+u')/2,\qquad u'\le u .
\end{equation}
The last inequality follows from minimum speed when uncapped
and otherwise from $u'\le 1-2c=1/7$.

We first count blocks in which the comparison uses different components. A pair $i,l$ in different
components with an original job each in a block, both taking at
most $K^{-c}$ time on the opposite machine, witnesses
$|H_i-H_l|\le2K^{-c}$ somewhere by \eqref{eq:proj-flip}.
If $b_G\le z$, separation then gives $|U_i^0-U_l^0|>8z$ since
the variation of the integral difference is at most $\Delta_G$
and $K^{-c}=o(\lambda)$. Throughout that block the discrepancy
$U_i-U_l$ has constant sign and magnitude above $6z$.
By total variation there are $O(1/z)$ maximal runs of one sign
and magnitude at least $z$ reaching $6z$. On each, the integral
difference is monotone on the density gaps with slope of magnitude
at least $z$. The windows $|H_i-H_l|\le2K^{-c}$ on these runs
have total width $O(K^{-c}/z^2)$. Counting by
\eqref{eq:proj-block}, including $O_m(1/z)$ exceptional blocks
with $b_G>z$, gives
\[
                 O_m((1+J K^{(1-c)/2})/z)
\]
blocks. This also bounds transitions between successive nonempty
blocks of one type with distinct components, by using their whole
intervening interval including both blocks and splitting pairs by
parity. Omit intervals of span or sum of $b_G$ above $z$ at cost
$O_m(1/z)$. On the rest the same start and run argument applies.
Allow the end intervals of each window when counting by
\eqref{eq:proj-block}. Witnesses exist by work preservation and
supported rounding. This pays for all second-type changes and
$O(J)$ boundaries of dyadic ranges per mixed block. Indeed
$c-(1-c)/2\ge 1/16$, so even
$J^{Q+1}K^{(1-c)/2}=O_m(L)$.

Fix a first-type range and use the disjoint mark families of
Section~\ref{sec:weighted}. Mark each bin using multiple
components in the comparison, weighting it by one plus its number
of internal component changes. This covers adjacent boundaries up
to constants. Among the pure bins mark adjacent pairs of different
components with weight one, in two parity families. For a mark
on $\ell$ jobs its weight is
$O_m(\sqrt \ell+\ell K^{-7/40})$ by summing piece bounds.
Here $\ell$ can include the frozen jobs in the original bin.
The second terms over the range sum to $O_m(K^{v-7/40})=O_m(L)$
by \eqref{eq:proj-range}. For the rest truncate each weight
at $C_m\sqrt \ell$ for a sufficiently large constant $C_m$.
Each mark gets a number of copies comparable to its truncated
weight, with distinct original witnesses on each of two machines
$i,l'$ in different components per copy.
Indeed some machine pair accounts for a constant fraction of
the changes, each job participates at most twice and counts are
preserved. For a pair of bins use one witness per side.
Work in one family with a fixed pair, hereafter denoted $i,j$.
Their slower speed is $s_0\ge s$. Put
\[
 h=1/s_i+1/s_j,\qquad
 \kappa=|1/s_i-1/s_j|/h,\qquad
 \mu=s_0/s,\qquad
 G_q=\min\{q/\delta,\sqrt{\mu/\kappa}\}
\]
with the second entry infinite at $\kappa=0$.

\paragraph{Marks in one block.}
We claim that there are $O(J^2G_q)$ distinct marks of this
pair in one block. The trivial bound is $O(q/\delta)$.
We give the speed dependence in the packing argument of
Section~\ref{sec:imp-pack}. Divide cost by $h$, name the
slower machine first and put $H_0=(H_i-H_j)(v_0)/h$.
Swapping a slower job of work $\xi$ with a faster one of
work $\zeta$ in the block gives linear change
\[
  (\zeta-\xi)[H_0+\kappa v_0(\zeta+\xi)/2]+O(s_0q\Delta_G).
\]
Indeed $1/h\le s_0$, the integral difference changes by at
most $\Delta_G$ and $q=O(s_0)$. The quadratic change is
$O((\zeta-\xi)^2+q^2\Delta_G)$.

Treat a mark as its whole bin interval or the span of its two
bins, using full widths even at ends. Group by dyadic lengths
$[w,2w)$, keep every twentieth interval in increasing order and
pair consecutive kept intervals disjointly. Group pairs by dyadic
gap $[b,2b)$. There are $O(J^2)$ groups and the omissions cost
constant factors and $O(J)$ end terms. Each pair permits a swap
of either sign with magnitude in $[b,3b]$ since its gap is at
least $19w$. In a group of $t$ pairs,
$s_0q\Delta_G=O(\mu\delta^2/t)$ by the product cap.
If $t\le \mu$ a direct estimate of the swap slopes need not
be $O(b)$, so retain the error explicitly. For any possible
swap midpoint $x$ in a pair, the two orientations and optimality
give
\[
 |H_0+\kappa v_0 x|
          =O(b+\mu\delta^2/(tb)),
\]
since the midpoints differ by $O(b)$.

For $t$ above a constant take positive swaps on the first
$\lfloor t/4\rfloor$ pairs and negative ones on the last such
group. Alternate adding unused positive magnitudes at nonpositive
partial sums and subtracting unused negative magnitudes otherwise.
Among $\lfloor t/4\rfloor+1$ sums in $[-3b,3b]$ two are within
$O(b/t)$. Their intervening swaps have positive and negative
totals $X,Y\ge b$ with $|X-Y|=O(b/t)$.
The extreme midpoints of the two collections are separated by
$\Omega(tb)$ in favorable order. The total linear change is
therefore at most
\[
 -\Omega(\kappa t b X)+
 O\left((b+\mu\delta^2/(tb))b/t+
                (X/b)\mu\delta^2/t\right).
\]
The quadratic change is $O(b^2/t^2+((X/b)q)^2\Delta_G)$,
since transfers are bounded by $O((X/b)q)$ within the block
and $O(b/t)$ below it. All selected jobs on either machine
total $O((X/b)q)$. For the faster machine this volume is
also $O(s_0)$, since the number of swaps times $q$ is bounded
by twice their slower-machine volume. Thus the quadratic error
is $O(b^2/t^2+(X/b)\mu\delta^2/t)$.
Using $b\ge\delta$, $X\ge b$ and $\mu\ge1$, optimality gives
$\kappa t^2=O(\mu)$ as claimed.

\paragraph{Marks on a run.}
If $Lq>s_0 z/64$ count all copies by distinct witnesses on
the slower machine, at most $2s_0/q=O(L/z)$.
Otherwise omit the $O_m(1/z)$ blocks with $b_G>z$.
A whole block costs at most
$O_m(\sqrt{(q/\delta)/q})=O_m(K^{(1+u')/4})=O_m(L)$
copies by Cauchy--Schwarz. On each discrepancy run take
the first and last $L$ copies in block order, charging these and
their two inner boundary blocks directly. If they meet or there
are too few copies this covers the run.

For positive $U_i-U_j$ take a distinct earlier witness on $i$
per earlier copy and a distinct later witness on $j$ per later
copy. Reverse the roles for the other sign. As in the partial
sum argument above take $L$ steps with job sizes in $(q/2,q]$.
This gives sublists of totals $X,Y\le Lq$ with $X\ge q/2$
and $|X-Y|\le2q/L$. Exchange these jobs. Above the lowest
selected density $v_*$ the transfer in the indicated direction
stays between zero and $X$ since any remaining later job exceeds
the mismatch. In units dividing by $h$ the integral change has
integrand $x^2/2-x|U_i-U_j|/h$ at transfer $x$ there.
It is nonpositive and at most $-\Omega(Xs_0 z)$ per unit
width between the selections. At $v_*$,
\[
 |(H_i-H_j)(v_*)|/h=O(q+s_0\Delta_G)=O(\mu q)
\]
using the two witnesses of its block, \eqref{eq:proj-flip},
$\Delta_G=O(1/(Kq))$ and $q\ge\delta$.
The tail costs $O(\mu q X/L)$ and the diagonal change costs
$O(\kappa q X)$. Optimality bounds the interior width on this
run by $O((\kappa+\mu/L)q/(s_0z))$.

By \eqref{eq:proj-block} and the preceding packing bound
the number of distinct interior marks is at most
\[
 O\left(\frac{J^3}z G_q
       \left(1+\sqrt{K(\kappa+\mu/L)q/s_0}\right)\right)
      = O\left(\frac{J^3}z
              \left(G_q+\sqrt{Kq/s}\right)\right).
\]
Indeed $G_q\sqrt{\kappa}\le\sqrt\mu$ and
$q/\delta=O(K^{1/2-c-u'/2})=O(\sqrt L)$.
Cauchy--Schwarz with $O(1/q)$ jobs now bounds their copies by
\[
 O_m\left(\frac{J^{3/2}}{\sqrt z}
       \left(K^{(1+u')/4}+K^{(1+v+u')/4}\right)\right)
                 =O_m(J^{3/2}L/\sqrt z)
\]
by \eqref{eq:proj-range} and the choice of $c$.
For fixed eligibility set, $u'$ is fixed. In summing the
first term with exponent $(1+u')/4$ over $O(J)$ ranges,
the slack $c-(1+u')/4\ge1/8$ absorbs this factor. The terms
with exponent $(1+v+u')/4$ form a geometric progression since
$q$ is dyadic. The direct $O_m(L/z)$ charges per range
sum to $O_m(JL/z)$. Summing the boundedly many families, types
and pairs gives the lemma.
\end{proof}

\subsection{Localizing the projection trials}\label{sec:local-trials}

Return to original units. The table score of a history with
actual prefix cost $f$ and centered time vector $p$ at query $x$
is
\[
      S(p;x)=f+\|p-x\|_s^2/(2\gamma),\qquad \gamma=1/r .
\]
Here and below a history denoted by $p$ includes its cost and
pointer. In particular two histories may have the same times.
The comparison query is $x^*=\bar U^*-\gamma\bar V^*$, with
times and remaining weights divided by speed taken in the fixed
integral comparison in original units. Assigning a job $j$ to
$i$ translates this query by
\[
      (p_j+\gamma w_j)(e_i/s_i-\mathbf 1/\textstyle\sum_l s_l).
\]

Use the grids of Appendix~\ref{app:contrast} with one
latest-receiver label per type and the following parameters.
Resolve each hierarchy into binary splits. A split into $P,Q'$
of speed sums $S_P,S_{Q'}$ has contrast
\[
 v=(S_{Q'}\mathbf 1_P-S_P\mathbf 1_{Q'})/(S_P+S_{Q'}).
\]
The coefficient of a vector is the difference of the two
speed-weighted means. The contrasts are orthogonal. Set
\[
 b_v=\min\{1,\max\{K^{-u},\min(S_P,S_{Q'})\}\},\qquad
 N=J,\qquad h_v=C K^{-\beta}/(N\sqrt{b_v}).
\]
In particular $\|v\|_s^2\le m b_v$ and $\|v\|_\infty\le1$.
At an axis introduced at level $z$ take radius $C_m z C$
and spacing $z h_v$, with $C_m$ large. Use the same rule for
the unresolved axes of an intermediate node at its current level
and at the final level. The full class-boundary grid has a fixed
basis with $z=1$. Each axis has $O_m(N K^\beta\sqrt{b_v})$
indices, and some axis has $b_v=K^{-u}$ by the split with a
slowest machine as singleton child. By
Appendix~\ref{app:contrast} there are $O_m(J^d)$ nodes in the
tree of all hierarchies. Each strict refinement adds an axis
and the current level is recorded by unresolved axes.
The number of entries at a cut is
\begin{equation}\label{eq:proj-volume}
                   O_m(J^d N^d K^{d\beta-u/2}).
\end{equation}

Predict all jobs already processed in the class using the
latest receiver of their respective type. The origin in every
nonboundary grid is the sum of these predicted translations
modulo the spacings. Try each machine from every leaf entry,
change the corresponding label and offer the actual history to
neighboring corners at the translated position, minimizing
actual score. At a block boundary allow hierarchy changes by
the upward and downward tree passes with zero displacement and
the same labels, preserving inherited axes.
Class-boundary tables have zero origin. For a change of class
transfer using the old score plus squared query distance in
speed norm divided by twice the increase in $\gamma$, minimizing
by separable scans as in~\eqref{eq:hier-transfer}.
Keep pointers to the winning histories.

Only the second-type lists need additional operations.
The hierarchy stays fixed within a block. For every leaf
and every trial $D$ consider the entries just before such a
list. In the rest of this subsection use $z_v$ for the level
of axis $v$ and choose a dyadic $d_v$ within a factor two of
$D/\|v\|_s$. The true norm here may be much smaller than
$\sqrt{b_v}$. The comparison choice in \eqref{eq:proj-approx}
is to round $B\bar U^0$ in this leaf to a nearest multiple of
$d_v$ on each axis, then divide by $B$. Orthogonality gives
\eqref{eq:proj-approx}.

We describe the operations with fixed large constants depending
only on $m$. The tracking argument below specifies how to choose
them. Omit incoming entries with a coefficient of $p$ exceeding
a constant times $z_v C+d_v$ in magnitude.
Group the others by the cell of $x+p$ on the grid of sides $d_v$.
In a nonempty cell with center $y$ find a history $p_0$
minimizing
\[
      T_y(p)=\gamma f+\|p\|_s^2-\langle p,y\rangle_s
\]
over its entries. Keep only those within a sufficiently large
constant times $D$ in speed norm of $p_0$. The identity
\begin{align}
 \gamma\big(S(p_0;x)-S(p;x)\big)
   &=T_y(p_0)-T_y(p)-\tfrac12\|p_0-p\|_s^2\notag\\
   &\hspace{12mm}+\langle p_0-p,y-p-x\rangle_s
                         \label{eq:proj-drop}
\end{align}
will justify the deletion. It is not necessary to transfer the
history $p_0$ to queries in other cells or labels.

Each remaining $x$ is within $O_m(D)$ of $y-p_0$.
For this cell try as $Ba$ all grid vectors of steps $d_v$
within a sufficiently large constant times $D$ of $p_0$,
only $O_m(1)$ vectors by orthogonality. For each, construct
the description of Lemma~\ref{lem:projection-orders} and
use the usual job updates, restricting every intermediate grid
to a sufficiently large fixed box about $y-p_0$ of half widths
constant multiples of $d_v$, intersected with the ordinary
leaf ranges. Concatenations pass the table forward. Alternatives
start with the same incoming table and merge at the end by
least actual score per position and label. The origins agree
there because the processed job sets agree, including their
type totals. This applies also to the final merge over all
cells, slope vectors and radii at the list end. Pointer recovery
uses the actual order of the chosen histories.

The cell count per leaf for one radius is at most
\[
 O_m\left(\prod_v (1+z_v C/d_v)\right).
\]
Allocate one array of this size to form the groups.
For a nonempty group the restricted table size per description
node is at most
\[
 O_m\left(\prod_v
       \left(1+\frac{\min\{d_v,z_v C\}}{z_v h_v}\right)\right).
\]
Both $z_v C$ and $d_v$ are at least a constant times $z_v h_v$.
Indeed all tested $D$ are $\Omega(A)$,
$C=O_m(\sqrt{F/r})$, $\beta>1/2$ and
$\|v\|_s^2\le m b_v$. Thus the product of the two displayed
bounds is at most a constant times the ordinary leaf size.
Group formation can scan all incoming entries twice. Local tables
are indexed by the ordinary indices restricted to the indicated
boxes, with the appropriate origin per label. In particular no
search among orientations or intersection of nearly parallel
lines is needed.

\paragraph{Procedure: process a second-type list.}
The input is the list, the incoming integral tables at its
start, the fixed hierarchy, the class scales, and the
finite sequence of trial radii described in
Section~\ref{sec:minty}. The output consists of the ordinary
leaf tables at the end of the list.
\begin{enumerate}
\item Initialize empty final arrays for all leaf keys. For
      each radius $D$ and each leaf, compute the side lengths
      $d_v$. Scan the incoming records and discard records
      failing the coefficient test on $p$. Insert each
      remaining record in the array cell for $x+p$.
\item In each nonempty cell compute its center $y$ and a
      minimizer $p_0$ of $T_y$ by a scan of its records.
      Retain the records passing the norm test relative
      to $p_0$. Enumerate the allowed lattice vectors
      $Ba$ near $p_0$. Each trial starts from the same
      retained incoming records; it never replaces the
      original input to the other trials.
\item For this $a$, sort the list in each of the $Q$
      projection orders~\eqref{eq:proj-tests}, using the
      prescribed index perturbation. Construct the
      description of Lemma~\ref{lem:projection-orders}.
      Evaluate it recursively: a singleton calls the
      integral job-update procedure of
      Appendix~\ref{app:hierarchy} on the restricted arrays;
      a concatenation passes its output forward;
      alternative children receive the same input and
      merge their completed arrays by minimum score.
      Intersect every intermediate grid with the local box.
\item At the end of the list merge the output from this
      trial into the final arrays by minimum score at each
      ordinary key. Store the winning pointer and discard
      losing temporary live arrays (records required for
      recovery may be retained).
\end{enumerate}
In step 3 the processed job sets agree at each alternative
merge. In step 4 all trials have completed exactly the
input list, so the grid origins agree for a given key and
the minimum comparison is well defined. The ordinary
table size, the cell counts and the restricted table-size
bounds proved immediately above are the bounds on the
arrays used in this procedure.

\subsection{Survival and accuracy}

Track the fixed comparison on the unbounded lattices of its
chosen hierarchies and orders. At a class start choose a nearest
full point to $x^*$. At each translated or zero-displacement step
round to neighboring corners with conditional mean the precise
translated point. Write $Z=x-x^*$ for the resulting offset.
Using the prescribed labels, an axis introduced at $z$ translates
exactly whenever the old and new receivers of that type are in the
same level-$z$ component. Indeed the old and new predictions for
all earlier jobs of that type agree on this axis.
On a final unresolved axis the same receiver suffices for exact
translation. Charge the $O_m(K)$ individual changes on those
axes at spacing $\lambda h_v$. Charge intervening partition
changes once per type per change.
At a hierarchy conversion the sum of squared step lengths in
speed norm is $O_m(C^2K^{-2\beta}/N^2)$ by geometric summation
on the tree path. Hence by Lemma~\ref{lem:proj-changes} the
per-class sum of conditional variance bounds, including the
initial squared offset, is at most
\[
 O_m\left(\frac{C^2K^{-2\beta}}{N^2}
       \left[1+1/\lambda+
        J^2 L\sum_z z+K\lambda^2\right]\right)
                       =O_m(C^2/K).
\]
This also bounds every stopped second moment of $Z$ within
the class, by conditional mean zero after initialization.
For the exit argument use the \emph{fixed machine coordinates}
$Z_i$, $1\le i\le m$, of the centered vector in $\R^m$,
not the changing coefficients in the hierarchy basis.
At a conversion or job update the error has conditional mean
zero as a vector in this fixed space; hence each $Z_i$ has
conditional mean-zero increments. If an error is written
$e=\sum_v e_v v$ in its current basis, then
$e_i^2\le d\sum_v e_v^2$, since $\|v\|_\infty\le1$.
The preceding charge calculation actually bounds
$\sum\E\sum_v b_v e_v^2$ by $O_m(C^2/K)$ (the factors
$b_v$ cancel the $1/b_v$ in $h_v^2$).
As $b_v\ge K^{-u}$, the sum of conditional variances in
each fixed machine coordinate is $O_m(C^2K^{-1+u})$,
including the initial squared offset. This remains true
when stopped. Every hierarchy coefficient is a difference
of two speed-weighted means and so is bounded in absolute
value by $2\max_i|Z_i|$.

For ordinary grid coverage, at each block start the original
times and normalized remaining weights divided by speed and by
$r$ differ within each level-$z$ component by $O_m(zB)$ in
original units, by the edges and the identity for $H_i$.
Comparison changes these by $O_m(CK^{-c})=O_m(\lambda C)$.
A nonsingleton component at $z$ implies $b_G\le16z$, so within
the block all comparison coordinates in it move by $O_m(zC)$.
Thus each coefficient of $x^*$ at an axis introduced at $z$
is $O_m(z C)$ since the parent was a component at $2z$.
The same reasoning applies to unresolved axes and conversion
paths through a common ancestor, and full-table coordinates
are $O_m(C)$. Ordinary grid exits require an ambient offset
larger than $\lambda C$ for sufficiently large radii.
For a fixed machine coordinate, stop at its first crossing
of a constant times $\lambda C$. Its squared value at the
stop is then at least a constant times $\lambda^2C^2$.
Markov's inequality and the stopped bound give probability
$O_m(K^{-1+u}/\lambda^2)=O_m(K^{-c+u})$.
A union bound over $m$ fixed coordinates and $O_m(J)$
classes gives $O_m(JK^{-c+u})=o(1)$, since $c-u$ is bounded
away from zero for $0\le u\le1/7$.
Also stop for $\|Z\|_s>H A$ in a class, for a large constant $H$.
By the speed-norm bound, the probability of such an exit anywhere
is $O_m(\sum_a r_a \widehat B_a^2/(H^2F))=O_m(H^{-2})$.

Let $g$ be the excess over the comparison cost when the tracked
history is completed with the comparison suffix. Use the potential
\[
             P=g+\|p-\bar U^*-Z\|_s^2/(2\gamma).
\]
At a fixed query and cut it differs from $S(p;x)$ by an
entry-independent quantity, by expansion of the suffix delay.
This holds also across orders with the same processed set
and across different labels if the same suffix is appended.
The resulting complete schedule is feasible even if its order
differs from density order. Thus $P\ge-C_0 F/K$ for some
constant $C_0$ for every such history, even one whose table
does not contain that query.

Until stopping, appending the comparison job or making an
ordinary conversion charges only the conditional variance
divided by $2\gamma$ in expectation before score minimization.
For a class change completing the square charges at most
\[
 \frac{\|Z_{\mathrm{new}}-Z_{\mathrm{old}}\|_s^2}
      {2(\gamma_{\mathrm{new}}-\gamma_{\mathrm{old}})}
 \le \frac{2\|Z_{\mathrm{new}}\|_s^2}{\gamma_{\mathrm{new}}}
      +\frac{2\|Z_{\mathrm{old}}\|_s^2}{\gamma_{\mathrm{old}}},
\]
since $\gamma_{\mathrm{new}}\ge2\gamma_{\mathrm{old}}$.
Stop also on $P>H F/K$, checking after minimization.
For an offset exit or a missing corner one may stop at the
candidate before minimization. A failure of an additional
restriction can be counted as a stop at its incoming entry
or the offered candidate. The same charge bounds apply through
each stop. This follows by the one-step potential comparison
of Lemma~\ref{lem:grid-potential}, with the boundary squared
offsets on surviving paths bounded in expectation by the
unbounded-path second moments. In particular the expected
stopped or final $P$ is at most
$O_m(\sum_a r_a \widehat B_a^2/K)=O_m(F/K)$, independently of $H$.
Since $P+C_0F/K$ is nonnegative the probability of a potential
exit is $O_m(1/H)$.

We verify that the additional restrictions cannot be the
first failure. Take the radius \eqref{eq:proj-d} at the start
of a second-type list. On the surviving path
\[
 \|p-\bar U^*\|_s
       \le H A+\sqrt{2(H+C_0)}A .
\]
The comparison is within $O_m(D)$ in speed norm of $B\bar U^0$,
so the incoming coefficient test passes, by the ordinary component
bounds for the time vector. In the group of this entry
$\|y-p-x\|_s=O_m(D)$. If $\|p_0-p\|_s$ exceeds a sufficiently
large multiple of $D$, \eqref{eq:proj-drop} would decrease
the potential at this same query by more than $(H+C_0)F/K$,
since $D^2/\gamma\ge F/K$. Completing $p_0$ with the same
suffix contradicts the lower bound on $P$. Thus the entry
survives the deletion. Moreover the preselected $Ba$ is within
a constant times $D$ of $p_0$ and is tried. While processing
that particular description the unrounded comparison query
moves a total distance $O_m(D)$ by the endpoint bounds above.
The offsets on the surviving path have norm at most $H A$.
Hence every chosen corner lies in the enlarged local box unless
an offset exit occurs. An incoming minimum selected from a
different order still has the same processed set and the
prescribed query and labels, as needed for this argument.

Choose $H$ first so the two probabilities involving it total
less than $1/4$, then the deletion, trial and box constants
large enough in this order. The constants in the comparison
cost and variance bounds were independent of all these choices.
For sufficiently large $K$ survival has probability at least
one half. Apply~\eqref{eq:survival-conclusion} with
$E_0=C_0F/K$, $E_1=O_m(F/K)$, and $p_0=1/2$.
There is an actual final history of cost $\OPT+O_m(F/K)$.
The algorithm takes the cheapest actual final schedule and
restores density order. Increasing the initial multiplier of
$k$ gives the required approximation without randomization.

\paragraph{Time and precision.}
For each radius and leaf, write $V_{\mathrm{leaf}}$ for the
ordinary table size, and $T_D$ for the bound on the restricted
table size per cell given in Section~\ref{sec:local-trials}.
The number of possible cells times $T_D$ is $O_m(V_{\mathrm{leaf}})$.
In fact $T_D=\Omega_m(J)$: on every axis
\[
 \frac{C}{h_v}=J K^\beta\sqrt{b_v}\ge J K^{\beta-u/2},
 \qquad
 \frac{d_v}{z_v h_v}
   =\Omega_m\left(J K^{\beta-1/2}\right).
\]
For the latter use $d_v=\Theta(D/\|v\|_s)$,
$D\ge\Omega(A)$, $A=\sqrt{F/(rK)}$,
$C=O_m(\sqrt{F/r})$, $z_v\le1$, and
$\|v\|_s^2\le m b_v$. Since $\beta>1/2$, the restricted
array size bound has at least $\Omega_m(J)$ positions;
this is a bound on the allotted array size, whether or
not they are all occupied.

For a second-type list of $\ell$ jobs, a fixed cell and
slope trial has a description with
$O_m(\ell J^{Q-1})$ job occurrences by
Lemma~\ref{lem:projection-orders} and
$O_m(\ell J^Q)$ construction time. Unary concatenations
may be contracted: every remaining internal node has at
least two children, so the number of merge and transfer
nodes is of the same order as the number of occurrences.
The table passes for all cells of one leaf and radius
take $O_m(\ell J^{Q-1}V_{\mathrm{leaf}})$ time.
Construction also fits this bound, because the number of
cells is $O_m(V_{\mathrm{leaf}}/T_D)=O_m(V_{\mathrm{leaf}}/J)$
and there are only $O_m(1)$ slope trials per cell.
This accounts even for independent sorting when constructing
an order for every cell. Scanning the original array to
form the cells costs $O_m(V_{\mathrm{leaf}})$, covered since
$\ell\ge1$. There are $O_m(J)$ radii. Thus the total
per-job bound from~\eqref{eq:proj-volume} is
\[
 O_m\bigl(J^Q\cdot J^d N^d K^{d\beta-u/2}\bigr)
   =O_m\bigl(J^{2d+Q} K^{d\beta-u/2}\bigr).
\]
Here $J^Q$ counts order occurrences over radii, $J^d$ counts
hierarchy nodes, and $N^d=J^d$ comes from the finer spacing. The power of $K$ is
\[
 d\beta-u/2=11d/16+(3d/16-1/2)u\le e_d
\]
by evaluating the endpoints of $[0,1/7]$.
The lifted order costs $O(K^{21/20}J)$ per job amortized
by Lemma~\ref{lem:order}, within the bound for $d\ge2$.

Dyadic approximations can be found by comparisons of bounded
integer powers and doubling since $K^u=\min\{K^{1/7},1/s_*\}$.
One may start the radius trials at a dyadic lower approximation
to $A$, using squared comparisons. The true contrast norms
enter the algorithm only through their rational squares and
dyadic approximations. The rounded slope coordinates are
multiples of dyadic steps divided by $B$, using only a fixed
number of basis vectors. Comparing \eqref{eq:proj-tests}
requires one rational sign and a tie rule, irrespective of how
close two directions are. Prefix costs use a common denominator
from the fixed speeds. Type totals are sums of original integers.
Predicted translations, origin residues and basis conversions
are recomputed from these totals and the current indices.
The ceilings in $\widehat B_a$ are summed as integers before scaling.
Thus no series of rational interpolations is stored. All indices,
dyadic exponents interpreted as powers of two, numerators and
denominators are bounded in magnitude by a fixed polynomial
in $2nk$, using a constant number of words per operand.
This proves Theorem~\ref{th:minty}.\qed

\subsection{A bound using preliminary grouping}

\begin{corollary}\label{cor:grouped}
Assume the standing input model of Section~\ref{sec:overview}.
For $m\ge2$ fixed, write $(a_P,b_P)=(5/8,5)$ if $m=2$, and
$(a_P,b_P)=(13d/20,d)$ otherwise. Write $(a_Q,b_Q)=(2/3,6)$ if
$m=2$, and $(a_Q,b_Q)=(e_d,a_d)$ otherwise, with $e_d,a_d$ as in
Theorem~\ref{th:minty}. The refined running times can be strengthened
to the following word operation bounds, including schedule recovery:
\begin{align*}
 \Pproblem{m}:&\quad O_m\left(n\log(2n)+
 \min\{n,\sqrt k\log(2k)\}\, k^{a_P}\log^{b_P}(2k)\right),\\
 \Qproblem{m}:&\quad O_m\left(n\log(2n)+
 \min\{n,k\log(2k)\}\, k^{a_Q}\log^{b_Q}(2k)\right).
\end{align*}
\end{corollary}
\begin{proof}
Choose the internal parameter $K=\Theta_m(k)$ large enough to pay for
both grouping and the remaining approximation error. If $n\ge K^{d+4}$,
Lemma~\ref{lem:large-n} gives the desired bound, for either machine
environment. Otherwise there are $O_m(\log(2K))$ original classes
and all integer totals are polynomially bounded in $K$.

For uniformly related machines, Lemma~\ref{lem:group-uniform} reduces
each class to $O_m(K)$ jobs. It increases the optimum by at most
$O_m(F/K)$ and expansion never increases the objective. Run the
refined algorithm on the resulting $O_m(\min\{n,K\log(2K)\})$ jobs.
If some machines were removed by the grouping procedure, use the
appropriate theorem for the remaining number (or Smith's rule for
one machine). The stated exponents and logarithmic powers are
nondecreasing with the number of machines. The two approximation
losses and expansion imply the required ratio.

For identical machines with $m\ge3$, the algorithm of
Theorem~\ref{th:weighted} already performs precisely the
grouping of Lemma~\ref{lem:group-identical} once. Its expensive
per-job operations therefore run on only
$O_m(\min\{n,\sqrt K\log(2K)\})$ jobs in the remaining
$n<K^{d+4}$ case. The cost and diagonal accounting are in
Section~\ref{sec:weighted}. No additional grouping or call to
the full algorithm on a second grouped instance is necessary.

For two identical machines apply Lemma~\ref{lem:group-identical}, reducing
each class to $O_m(\sqrt K)$ jobs. There is one extra point to check:
that lemma bounds the loss in $\Phi=\frac12\sum_i\int L_i(v)^2\,dv$,
not the full objective on the grouped jobs. Write $D_0=\sum_j p_jw_j/2$
for the constant diagonal contribution on the original instance, and
$D_g$ for the diagonal contribution on the grouped instance. Let
$\Phi^*=\OPT-D_0$ and let $\Phi_g^*$ denote the minimum grouped
value of $\Phi$. The lemma gives $\Phi_g^*\le\Phi^*+O_m(F/K)$.

Let $F_g$ be the grouped cost on one machine. We have $F_g\le4F$:
within the same original density class each new pairwise density
minimum is at most twice every original minimum, and between distinct
classes the sum of pairwise contributions is unchanged because total
work and weight are preserved. Therefore the grouped integral
$\int P_g(v)^2\,dv$ is at most $2\int P(v)^2\,dv$. The grouped
diagonal sum is at most its integral (the diagonal terms are included
there). This proves the claimed bound on $F_g$ by~\eqref{eq:fast}.
The refined algorithm on the grouped instance yields cost at most
$\Phi_g^*+D_g+O_m(F_g/K)$. Subtract $D_g$, expand the assignment (which
cannot increase $\Phi$ by Lemma~\ref{lem:group-identical}), and restore
$D_0$. The resulting cost is at most
\[
 D_0+\Phi_g^*+O_m(F_g/K)\le\OPT+O_m(F/K).
\]
As $F\le m\OPT$, the fixed choice of $K$ gives the required ratio.
The number of grouped jobs is $O_m(\min\{n,\sqrt K\log(2K)\})$.
Run Theorem~\ref{th:smallmarks} on these grouped jobs. In both environments sorting,
grouping, expanding and restoring Smith order cost $O_m(n\log(2n))$,
so the expensive part has exactly the stated reduced job count.
\end{proof}

\paragraph{Grouping combined with the simple dynamic program.}
One can also combine the same grouping step with Theorem~\ref{th:fullgrid},
without any of the translated-grid or exchange arguments of the
refined algorithms. In a class with $n_t$ original jobs the two
grouping procedures leave at most $O_m(\min\{n_t,L\})$ jobs,
where $L=\sqrt k$ on identical machines and $L=k$ on uniformly
related machines. All group densities remain in their original
factor-two class. When the classes of the grouped instance are
constructed anew, any new class intersects at most three original
classes: if it intersected four, the fourth base would be at least
eight times the first, whereas every density in the new class is
within a factor two of every other. The total number of new jobs
from any original class is at most its group count. Convexity, or
$(a+b+c)^q\le3^{q-1}(a^q+b^q+c^q)$ for $q=1+d/2$, gives
the bound
\[
 O_m\left(n\log(2n)+k^{d/2}\sum_t
                  \min\{n_t,L\}^{1+d/2}\right).
\]
Indeed apply the cost-loss and expansion arguments of
Corollary~\ref{cor:grouped}, with Theorem~\ref{th:fullgrid} in
place of the refined algorithms. The bound also holds when the
large-instance branch is used since it takes only the sorting
term. This gives another simple alternative whose expensive
term is at most $O_m(k^{(3d+2)/4}\log(2k))$ for identical machines
and $O_m(k^{d+1}\log(2k))$ for uniformly related machines (for
$n<K^{d+4}$). In general the refined bounds in
Corollary~\ref{cor:grouped} are stronger for large classes.

\section{Implicit arrays of translated lines for two machines}
\label{sec:packed-lines}

\begin{theorem}\label{th:packed-lines}
Assume the standing input model of Section~\ref{sec:overview}.
Let $\ell_{\max}$ be the largest number of jobs in a factor-two
density class. For two machines of arbitrary speeds there is a deterministic
$(1+\varepsilon)$ approximation with word-operation bound
\[
 O\left(n\log(2n)+n\sqrt k
            \left(1+\frac{\sqrt{\ell_{\max}}\log(2\ell_{\max})}{\log(2k)}\right)\right).
\]
In particular the target time holds when
$\sqrt{\ell_{\max}}\log(2\ell_{\max})=O(\log(2k))$.
\end{theorem}

We keep a value and two slopes at every point of a fine array.
The representation uses common affine terms on short intervals of
the array. It allows unrelated decisions at adjacent points and
computes all decisions of one short interval together. A curvature
term enforces an order on the slopes without introducing a large
loss in the schedule. All simultaneous operations below apply to
fields fitting in constantly many ordinary RAM words.

The bound holds also with $\ell_{\max}$ measured before the
rational reduction of Section~\ref{sec:prelim}. Indeed the original
densities in a rounded class have ratio at most
$2(1+1/(32k))^2<4$. They meet at most three original classes,
since the base of a fourth would be at least eight times the first
base. Thus the largest class size grows by at most a factor three.
Write the speeds as $\sigma,1$ with
$0<\sigma\le1$. Let $M$ be a power of two within a constant factor
above a sufficiently large multiple of $\sqrt k$. If $n>M$,
the polynomial data bound gives $O(\log(2nk))=O(\log(2n))$
classes. Hence $\ell_{\max}=\Omega(n/\log(2n))$ and
$\sqrt{\ell_{\max}}\log(2\ell_{\max})/\log(2k)
=\Omega(k^{1/4}/\sqrt{\log(2k)})$. In this case
Theorem~\ref{th:twoimplicit} fits the claimed time.
Assume $n\le M$ henceforth.

\subsection{Fine and coarse positions}

Process jobs in Smith order in the classes of
Section~\ref{sec:classes}. By Lemma~\ref{lem:scales},
$\sum_t r_tB_t^2=O(\OPT)$. Abbreviate $B=B_t$, $r=r_t$ and
$\gamma=1/r$ in a class of $\ell$ jobs.

For an actual prefix, write $c$ for its cost and $u$ for its
slow-machine work. Use a star for a fixed global optimum.
At a cut let $Y_1,Y_2$ be the remaining weights in this optimum.
Throughout this class
\[
 u^*\le\sigma B,\qquad Y_1\le2\sigma r B,\qquad Y_2\le2r B.
\]
These inequalities follow from Lemma~\ref{lem:move}.

Choose a dyadic $h$ within a factor two below
$B\sqrt{\sigma}/(M\sqrt \ell)$. In units of $h$ the fine positions
are all integers in $[-N,N]$, where $N$ is the least multiple of
$b=\lceil\sqrt \ell\rceil$ at least $5\sigma B/h+\ell+2b$.
The coarse positions are the multiples of $b$ in that interval.
The counts are $O(M\sqrt{\sigma \ell}+\ell)$ and $O(M)$ respectively.
The ideal fine coordinate is the real number
\[
             i^*=\frac{u^*-\gamma(Y_1-\sigma Y_2)}{h},
                   \qquad |i^*|\le5\sigma B/h .
\]

For an actual prefix use the affine function
\[
 L_{c,u}(x)=\frac{\gamma\sigma c}{h^2}
                   +\frac{u^2}{2h^2}-\frac{u}{h}x .
\]
When appending a job of work $p$ and weight $w$ with total work
$P$ already processed, the updated function is exactly
$L_{c,u}(x-d)+\alpha+\beta x$, where
\[
\begin{array}{c|ccc}
 &d&\alpha&\beta\\ \hline
 \text{slow}&(p+\gamma w)/h &(\gamma w p+p^2/2)/h^2 &-p/h\\
 \text{fast}&-\gamma\sigma w/h&\gamma\sigma w(P+p)/h^2&0 .
\end{array}
\]
These identities follow by substitution including the job's completion
cost. The ideal point increases by $d$ for the optimum's choice.

\subsection{The values and two slopes}

At a class start there is a list of $O(M)$ genuine prefixes from
the preceding class, initially just the empty prefix. Evaluate their
minimum affine function on the fine positions, recording a winning
prefix at each. At a class end we reconstruct the actual assignments
at just the coarse positions. They form the next list. After the last
class take the cheapest reconstructed assignment.

Put $D=(2\ell)^8$ and $A_j=(\ell+j)/(8\ell^3)$ after $j$ jobs in this
class. Store triples $(F_i,s_i,t_i)$ on the lattice of multiples
of $1/D$. The subscript $i$ denotes an array position.
The first coordinate estimates the value of the
selected prefix line at $i$, and $t_i$ tracks its true slope.
The auxiliary slope $s_i$ satisfies the support inequality
\begin{equation}\label{eq:packed-support}
       F_z\le F_i+s_i(z-i)+A_j(z-i)^2
            \qquad(-N\le i,z\le N\text{ integers}).
\end{equation}
At initialization round each winning value and both copies of
its slope to the lattice. Errors at most $1/D$ suffice, because
the unrounded winning line dominates the minimum everywhere
and $3/D\le A_0$.

\paragraph{Interpolating between positions.}
Set $A=A_j$ before the next job.
Take the minimum of the parabolas on the right of
\eqref{eq:packed-support} at each real argument. It agrees with
the stored values at integer positions. After subtracting $Ax^2$
these parabolas are lines with slopes $s_i-2Ai$ nonincreasing
in $i$, by adding the two support inequalities for each pair.
In an interval between two consecutive positions the minimum
is attained by one of the corresponding two parabolas. Indeed the
left one beats all earlier lines starting at its own position,
and the right one beats all later lines up to its own position.

Outside the interval, start with the endpoint parabola.
At the right endpoint continue it only until its derivative reaches
$\max(s_N,t_N+\delta)$, where $\delta=(\ell+1)/D$. Thereafter
continue linearly with that derivative. At the left use
$\min(s_{-N},t_{-N}-\delta)$ in the same way, moving left.
Call the resulting function $G$. Then $G(x)-Ax^2$ is concave.
The exterior extensions after subtraction are concave and their
endpoint slopes are the extreme slopes of the interior lines.
Every interior candidate parabola still dominates $G$ on the whole
line, since at each exterior argument we only lowered the original
minimum. At any exterior argument the parabola of coefficient $A$
through $G$ with its derivative also dominates $G$ everywhere,
by concavity after subtraction. At an endpoint use its own
parabola.

\paragraph{One job.}
At each new position $i$, take
$G(i-d)+\alpha+\beta i$ for each of the two machine choices.
For an interior nonintegral argument use both adjacent candidates
in the minimum. At an exact position one candidate suffices.
For an exterior argument use its endpoint extension.
Each candidate supplies a value, a derivative (including $\beta$)
and the old $t$ at its source plus $\beta$. Compute each of these
three quantities within $1/D$ on the new lattice. Choose a candidate
of least computed value and store this triple, with the choice
of machine and source. These rules allow approximate computations
but always compare the computed values exactly.

Write $G_+$ for the unrounded minimum of the two translated
functions including their affine terms. Each unrounded candidate at
$i$ gives an upper support for $G_+$ everywhere, with its own value,
derivative and quadratic coefficient $A$. This is true even if
the approximate selection chooses a candidate just above the minimum.
The new stored value at $z$ is at most $G_+(z)+1/D$. Consequently
\eqref{eq:packed-support} holds at step $j+1$, since for
$z\ne i$ the errors cost at most
$(2+|z-i|)/D\le(A_{j+1}-A_j)(z-i)^2$.

\begin{lemma}\label{lem:packed-slope}
After $j$ jobs, for each selected actual prefix line $L=L_{c,u}$
at position $i$,
\[
 |t_i-L'|\le (j+1)/D,\qquad
 |s_i-L'|\le 2\delta+j(1/D+2A_\ell)\le 1/\ell,
 \qquad F_i\ge L(i)-4j-1 .
\]
\end{lemma}
\begin{proof}
The first inequality follows by adding the same $\beta$ as the
true slope changes by at each step. An interior step changes the
slope error before rounding by at most $2A_\ell$, as the displacement
from the chosen position is at most one. For an exterior step the
derivative before adding $\beta$ is between the old auxiliary slope
and either that same slope or $t_{\pm N}\pm\delta$.
The latter differs from the true slope by at most $2\delta$.
These observations and the initialization prove the two slope
bounds. For a displacement $q$ from the chosen old position, the
parabola's increment minus that of the true line is at least
\[
                -|q|/\ell + A q^2\ge -1/(4\ell^2 A)\ge-2.
\]
Beyond a cap the difference cannot decrease further in the exterior
direction, by the first slope bound and the definition of the cap.
This proves the last assertion by induction including the value
rounding.
\end{proof}

\subsection{Approximation}

At a cut let $L^*$ be the optimum prefix line in the current
class units, and put $\omega=h^2/(\gamma\sigma)$.
For a true prefix with line $L$ consider
\[
  \omega\big(L(i)-L^*(i)+(i-i^*)^2/2\big)
           =g+\frac{(u-u^*-Z)^2}{2\gamma\sigma},
       \qquad Z=h(i-i^*) .
\]
Here $g$ is the excess cost on completing this prefix with the
fixed optimum suffix. Indeed its interaction difference with that
suffix is $(u-u^*)(Y_1/\sigma-Y_2)$, proving the identity.
Use the same expression on the left with $F_i$ in place of
$L(i)$ for the stored potential.

Track a random position solely for comparison. At class start
take the nearest fine position to $i^*$. Follow the machine
choices of the optimum, rounding $i+d$ to adjacent fine positions
with mean $i+d$. Every such position is present by the bound
on $i^*$ and the margin in $N$. For rounding error $q$ the
unrounded translated comparison function at the new position
is at most
$F_i+s_i q+A_j q^2+\alpha+\beta(i+d+q)$.
The optimum line changes by the exact translation rule.
Thus the conditional expected increase in stored potential is
at most $\omega(A_j+1/2+1/D)$ by $\mathbb{E} q=0$ and $|q|\le1$.
At the end similarly round to adjacent coarse positions with the
correct conditional mean. Inequality~\eqref{eq:packed-support}
bounds the expected increase there by
$\omega(A_\ell+1/2)b^2$. Switching to the true reconstructed
prefix at that position costs at most $(4\ell+1)\omega$ more
by Lemma~\ref{lem:packed-slope}. The total class loss is
$O(\ell\omega)=O(r B^2/M^2)$. Also
$\mathbb{E} Z^2\le h^2(1+\ell+b^2)=O(\sigma B^2/M^2)$
at the end by conditional mean zero.

In the first class the initial potential costs at most
$\omega(1/2+1/D)$. For a class change the actual prefix at
the old tracked coarse position is available in the new list.
Using it before selecting a minimizer leaves $g$ and $e=u-u^*$
unchanged. Since $\gamma_n\ge2\gamma_o$ for the new and old classes,
the increase in true potential is bounded by
\[
 \frac{(e-Z_n)^2}{2\gamma_n\sigma}-
 \frac{(e-Z_o)^2}{2\gamma_o\sigma}
 \le \frac{(Z_n-Z_o)^2}{2(\gamma_n-\gamma_o)\sigma}
 \le \frac{2Z_n^2}{\gamma_n\sigma}+\frac{2Z_o^2}{\gamma_o\sigma}.
\]
This is $O((r_n B_n^2+r_o B_o^2)/M^2)$ in expectation by the
old second moment and the nearest new fine position.
Minimizing at that position and initializing the stored triple
adds at most $\omega_n/D_n$. The final true potential dominates
actual excess. Summing the class and boundary bounds proves
expected excess $O(\OPT/M^2)$, and the algorithm deterministically
takes the cheapest final prefix. Choosing the constant in $M$
gives the claimed accuracy.

\subsection{Word implementation}

The rest of the proof gives explicit details of the short-interval
representation. Put $J_0=\log_2 M$. We can assume $M$ sufficiently
large, adjusting constants in the theorem. All processing requirements,
weights, speed data and true prefix records have $O(\log M)$ bits
under $n\le M$, using a common denominator for the two speeds.
Every scale can be found by doubling and rational comparisons
including squaring, in $O(\log M)$ word operations per class.
Integer logarithms and ceilings for array dimensions can likewise
be found by doubling and binary search. The values and slopes
are on a common lattice and polynomially bounded in $M$.
For slopes this follows from Lemma~\ref{lem:packed-slope}.
For values it follows from the job formulas, since an increment
uses a polynomially bounded affine term, slope times displacement
and quadratic correction, and there are at most $n$ increments.
Each single unrounded calculation is a bounded-size rational
expression in short numbers before a new snap. Use a constant
number of words for all such calculations.

\paragraph{Costs outside the job updates.}
At a class start sort the $O(M)$ true lines by slope.
They can be sorted by their integer loads on the slow machine using a fixed
number of stable radix passes in base $M$, in $O(M)$ time.
The common factors in the slopes allow the same order.
Delete duplicate slopes except for a minimum intercept.
Build the lower envelope by a stack, inserting in decreasing
slope order and deleting a last line if the intersection occurs
no later than the beginning of that line's range. Each deletion
removes a line with no necessary range, and each line is inserted
and deleted at most once. Scan the result in increasing position
order to initialize all fine triples and record each winning
start index explicitly. This costs $O(M+N)$ word operations.
At the end of a class, trace the $\ell$ decisions from each coarse position
back to the winning start index and replay the jobs in order
to obtain genuine prefixes with their work and cost. Store the
local decisions and the preceding coarse pointer for reconstruction.
This costs $O(\ell M)$ time per class.
We have $N=O(M\sqrt{\sigma \ell}+\ell)=O(\ell M)$, so these costs fit.

\paragraph{How many entries fit.}
For $\sigma \ell<1$, $N=O(M)$ and ordinary scalar updates already
suffice. Otherwise let
\[
       R=\min\!\left\{\lceil\sqrt \ell\rceil,
             \left\lfloor\frac{c_0 J_0}{\lceil\log_2(2\ell)\rceil}
                      \right\rfloor\right\}
\]
for a sufficiently small absolute constant $c_0>0$.
If $R<2$, use scalar updates. In this case either $\ell$ is bounded
or $\log(2\ell)=\Omega(\log M)$, so $O(N)$ per job suffices for
the theorem. Assume $R\ge2$ in what follows.

Cut the index interval into regular blocks of length $R$,
the last possibly shorter. Within each, split further at
changes of the integer
\[
                   \left\lfloor (s_i-2A_j i)/\ell\right\rfloor .
\]
These integers are nonincreasing by \eqref{eq:packed-support}.
Their total range is $O(M)$ since
$|s_i|\le B/h+1=O(M\sqrt{\ell/\sigma})=O(M\ell)$ and
$A_j N=O(M\ell)$. There are therefore
$O(M+N/R)$ pieces in all. In a piece with first index $a$,
use two full bases $F_a,s_a$ and keep the three differences
\[
   F_i-F_a-s_a(i-a),\qquad s_i-s_a,\qquad t_i-s_a
\]
as small lattice fields. They have magnitude polynomial in $\ell$,
by the slope band, Lemma~\ref{lem:packed-slope} and applying
\eqref{eq:packed-support} in both directions. Thus the fields
for one piece use $O(R\log(2\ell))$ bits. The endpoints and the
two full bases use a constant number of additional words.
Initialization can create this layout in one ordinary scan.

\paragraph{Lookup convention.}
A fixed number of arrays of $R$ fields holding integers of
magnitude at most $(2\ell)^{C_0}$, plus a fixed number of short
parameters of the same kind, can be processed by a lookup.
Here $C_0$ is any fixed constant chosen large enough for the
operations below. Allow a valid length and pad unused fields
with zeros, including at the short last regular block.
For each specified operation enumerate all encodings on
$O(R\log(2\ell))$ bits. On valid inputs compute the answers by
ordinary scalar loops with rational arithmetic and a polynomial
number of operations in $\ell$. Invalid inputs get a dummy output.
The operations below use a bounded number of output words or
a list of $O(R)$ short descriptions, returned by pointer and
length. A list is read in time linear in the number of descriptions
used. Choose $c_0$ so small that both the table sizes and their
construction times, including these polynomial factors, are
$O(M)$ per class. This is possible since
$R\log(2\ell)=O(c_0\log M)$ for $R\ge2$ and the exponents and
number of operations are fixed. In particular these tables
are built on the input, without advice. Offsets and masks fit
in ordinary words. Powers of two, shifts, masking and combining
disjoint fields can equally use precomputed powers of two,
integer division, multiplication and addition on a constant
number of words.

\paragraph{Producing the candidates.}
For each of two machines the relevant source indices in the
interior are two fixed integer translates of the destination
index, or one for an integral shift. Clip these translated
partitions to the interior range. Split the two exterior ranges
at the corresponding caps, using exact rational comparisons
and division on short numbers. Overlay the resulting constant
number of sorted lists of endpoints with the regular blocks
of the destination. A simultaneous scan gives $O(M+N/R)$
intervals of length at most $R$. On each interval the list of
at most four candidate branches is fixed and each interior
branch reads a consecutive subarray of a single source piece.
A lookup extracts any such subarray and rebases it at its
first position by subtracting its local affine terms. The
corrections to its two full bases are then scalar operations.

We explain why one branch on an interval, in local indices
$0\le a<R$ up to its valid length, can be computed in constant
time in the following temporary form. There are two full lattice
bases $B_0,B_1$ and three packed arrays of small lattice fields.
The value is $B_0+B_1a$ plus its field, and the two slopes
are $B_1$ plus their fields. For an interior branch the argument
is a fixed rational displacement $q$, $|q|\le1$, from the chosen
source index. Write $E_a,H_a,T_a$ for the three source fields
after rebasing, and $F,s$ for its bases. With $i_0$ the first
destination index the exact expressions are
\begin{align*}
 &F+s q+A_j q^2+\alpha+\beta i_0+(s+\beta)a+E_a+qH_a,\\
 &s+\beta+2A_j q+H_a,\qquad s+\beta+T_a .
\end{align*}
Compute the full constant and linear terms of the first formula
exactly by scalar arithmetic and take their lattice floors as
$B_0,B_1$. Only remainders smaller than $1/D$ now enter the
lookup, together with $q$ and the small fields. In particular
the product $s q$ involving a possibly large slope has already
been computed exactly.

On an exterior portion the value is a single quadratic or
affine expression. Use its constant and linear coefficients in
the local coordinate $a$, again computing the full quantities
exactly before taking the two lattice floors. The quadratic
coefficient is $A_j$ or zero. The first slope is its derivative,
and the second is the source endpoint's $t$ plus $\beta$.
The difference of this second slope from the full linear coefficient
is bounded by a constant by the slope estimates and the cap.
Thus in this case too only small parameters enter the lookup.

Any short rational parameters remaining after these scalar
operations can be replaced by approximations with denominator
$(2\ell)^{C_1}$ for an absolute constant $C_1$. For clarity,
the only interior products with such approximate parameters
multiply a remainder by $a$ or $q$ by a source slope field or
$2A_j$. The exterior formulas use the small remainders, the
bounded slope difference and the exact quadratic coefficient.
The error before final rounding is thus at most
$(2\ell)^{C_2-C_1}$ for a fixed $C_2$ independent of $C_1$.
Choose $C_1$ so this is at most $1/(4D)$ and choose the
encoding exponent $C_0$ large enough afterwards. A lookup can
evaluate these small formulas and round to the nearest lattice
values for errors below $1/D$ overall. Each branch has the
required temporary form with all fields bounded by a fixed
polynomial in $\ell$.

\paragraph{Comparisons with different full bases.}
To combine two branches, suppose their value fields have
absolute value at most $E$, a fixed polynomial in $\ell$ at
least one. Write the difference of the full affine parts as
$a_0+a_1 a$. If $|a_1|>4E$, the sign settles the winner
except possibly for one integer index with
$|a_0+a_1 a|\le2E$. Locate the sign change and this possible
index by scalar divisions, evaluate the latter with its two
extracted fields, and split into constantly many consecutive
parts using the winning bases. If $|a_1|\le4E$ and
$|a_0|>4E(R+1)$, one branch wins throughout. Otherwise all
differences of bases are polynomial in $\ell$ on the lattice.
Rebase to the first branch and perform the comparisons,
including copying both winner slopes and its decision, by
lookup. This increases the polynomial field bounds by at most
a polynomial factor. Repeat on the constantly many resulting
intervals for the remaining branches, rebasing at their first
positions. There are only constantly many rounds. All required
exponents in the lookup convention are therefore fixed.

\paragraph{Restoring the partition and recording pointers.}
For a winning interval with first index $i_0$, the transformed
slope used in the band test is
$B_1-2A_{j+1} i_0$ plus a small field and $-2A_{j+1}a$.
The first term's band quotient and remainder are available by
scalar division. The remainder is a small lattice quantity, as
$D A_{j+1}$ is integral. A lookup reports the subdivisions at
all band changes with subarrays rebased at their first
positions. Read the resulting lists in order. Their total size
is $O(M+N/R)$ by monotonicity and the count of overlaid
intervals. Coalesce successive pieces from the same regular
block and band immediately. For this merge the differences of
slopes and the affine-corrected differences of values of their
first positions are small by the same two support inequalities
used for the representation. Compute these differences by
scalar arithmetic and concatenate the adjusted fields by
lookup. This restores the stated partition regardless of how
many changes the intermediate winning intervals had.

Each regular block also gets a constant number of decision bits
per valid position, placed at the corresponding field offsets as
winning intervals are produced. Each position is written once
and unused positions are zero. The bits specify one of the two
machines and the floor, ceiling or exterior endpoint source.
The two shift offsets for each machine, as well as the array
bounds, are stored once per job. A backtrack needs only the
block number and field offset of its present index to recover
the exact preceding index in constant time. No search in an
old variable-length partition is needed.

This proves $O(M+N/R)$ operations per job when using packed
pieces. In particular it costs
\[
 O\left(M\left(1+\frac{\sqrt \ell\log(2\ell)}{\log M}\right)\right)
\]
per job, using $\ell\le M$ and the definition of $R$.
The scalar branches satisfy the same bound. The class
initialization, lookup construction and reconstruction costs
already fit $O(\ell M)$ per class. This proves
Theorem~\ref{th:packed-lines} after sorting.\qed

The logarithm in the denominator comes from the actual number
of bits in a word. When $\sqrt{\ell_{\max}}\log(2\ell_{\max})$ exceeds that scale
the representation can require more than $O(\sqrt k)$ pieces
per job. Also, the proof that adjacent source positions suffice
uses an ordered family of one-dimensional lines.

\section{Two identical machines with several interacting densities}
\label{sec:condtwo}

Section~\ref{sec:packed-lines} controls the cost of processing jobs
within a factor-two density class. Here we group jobs by exact
density and associate a list of attainable load differences with
each level. The objective couples the lists through a quadratic form.
We minimize it without enumerating their Cartesian product. The
search cost depends on relative gaps between densities and allows
arbitrary job sizes and arbitrary ratios between the largest and smallest
densities.

\begin{theorem}\label{th:condtwo}
Assume the standing input model of Section~\ref{sec:overview}.
On two identical machines, apart from at most $a$ jobs, let the
nonempty density levels be $r_1>\cdots>r_N$, for fixed $a,N$.
For $I=\{i_1<\cdots<i_s\}\subseteq [N]$ write
\[
 \Delta_I=\prod_{v=1}^{s-1}(1-r_{i_{v+1}}/r_{i_v}),
 \qquad \Delta_\emptyset=1.
\]
Set $M=\lceil\sqrt k\rceil$. A deterministic $(1+\varepsilon)$
approximation takes
\[
 O_{a,N}\left(n\log(2n)+nM+
       \min_{I\subseteq[N]}\frac{M^{N-|I|}}{\Delta_I}\right)
\]
word operations. In particular the target time holds if
$\Delta_{[N]}\ge 1/(nM)$, or if deleting one density leaves a
product at least $1/n$. This includes any fixed number of levels
with successive ratios bounded away from one, together with one
additional level of arbitrary density.
\end{theorem}

\subsection{Quadratic minimization with predecessor queries}

Let $A$ be a symmetric positive definite $N\times N$ matrix with
$1\le A_{ii}\le4$. Write $A_I$ for its principal submatrix on $I$,
$D_I=\det A_I$, $D_\emptyset=1$ and
\[
 d_{i,I}=(A_I^{-1})_{ii}=D_{I\setminus\{i\}}/D_I
 \quad (i\in I).
\]
We have $D_I\le 4^{|I|}$ and $d_{i,I}\ge1/A_{ii}\ge1/4$.
Precompute all the principal inverses and numbers $s_{i,I}$ that
are powers of two satisfying
$\sqrt{d_{i,I}}\le s_{i,I}<2\sqrt{d_{i,I}}$.
For short rational entries and fixed $N$ this takes
$O_N(\log(2nk))$ operations by doubling and comparisons of squares.

\begin{lemma}\label{lem:gapsearch}
Let each $X_i\subset\R$ be a nonempty finite list with constant-time
predecessor and successor queries, including equality.
For any $I\subseteq[N]$ and linear term $f$, a minimizer of
\[
       \tfrac12 x^T A_I x+f^T x,\qquad x\in\prod_{i\in I}X_i,
\]
can be found in $O_N(1/D_I)$ operations after the indicated
preprocessing. The entries of $A,f$ and the list elements are short
rationals.
\end{lemma}

\begin{proof}
For nonempty $I$ let $\mu=-A_I^{-1}f$ be the unconstrained center,
$\|v\|_{A_I}^2=v^TA_Iv$, and $\delta$ the minimum of
$\|x-\mu\|_{A_I}$ over the lists. Denote $d_{i,I},s_{i,I}$ by
$d_i,s_i$ when the index set is clear. Cauchy--Schwarz gives
\begin{equation}\label{eq:coordbound}
 |x_i-\mu_i|\le \sqrt{d_i}\,\|x-\mu\|_{A_I}.
\end{equation}

\paragraph{Estimating the distance.}
Use nearest entries to compute
$\eta=\max_{i\in I}\operatorname{dist}(\mu_i,X_i)$.
If $\eta=0$ return the center. Otherwise, by~\eqref{eq:coordbound}
and the triangle inequality applied to the vector of nearest entries,
\[
 \eta/\max_i s_i\le\delta\le2N\eta.
\]
Try radii $t$ starting at $2N\eta$ and halving through the first
radius at or below the lower bound. For each trial, fix coordinates
in index order. With $J$ still free let $\nu$ be their current
unconstrained center after substituting the fixed coordinates.
For the next coordinate $j$ branch on the closest entry of $X_j$
to each point $\nu_j+qt$ for integers
$|q|\le\lceil(2+4N)s_{j,J}\rceil+1$.
Evaluate the original squared distances at the leaves.

If $t\ge\delta$, some leaf has distance at most $(1+4N)t$.
Indeed, start from an optimum and follow a branch changing each
coordinate by at most $2t$. Each such change increases the original
norm distance by at most $4t$. For the resulting mixed vector the
norm distance of its remaining coordinates to $\nu$ in $A_J$ is at
most its original distance to $\mu$, by completing the square with
the fixed coordinates held constant. Thus~\eqref{eq:coordbound}
for $J$ places the next original coordinate within
$(1+4N)t s_{j,J}$ of $\nu_j$. A mesh point lies within $t$ of that
entry, so its closest list entry is within $2t$, as required.
Use the smallest tried $t$ having a leaf of distance at most
$(1+4N)t$. Since some tried radius lies in $[\delta,2\delta)$,
\begin{equation}\label{eq:scalebound}
             \delta/(1+4N)\le t\le2\delta.
\end{equation}
A trial costs $O_N(D_I^{-1/2})$, because along the fixed order
the product of the $\sqrt{d_{j,J}}$ telescopes to $D_I^{-1/2}$,
and each factor is at least $1/2$. The number of trials is
$O_N(1+\log(4^N/D_I))$ by $d_i\le 4^N/D_I$, so the total cost is
$O_N(1/D_I)$.

\paragraph{Finding a coordinate exactly.}
Take a minimizer $x$ and let $g=A_I(x-\mu)$. From
$\delta^2=\sum_{i\in I}g_i(x_i-\mu_i)$ and~\eqref{eq:coordbound},
some $i$ satisfies $|g_i|\ge\delta/(N\sqrt{d_i})$.
In the direction $-\operatorname{sign}(g_i)$ from $x_i$ no list
entry lies at strictly positive distance less than
$2|g_i|/A_{ii}$, since that move would strictly improve the objective.
Thus $x_i$ is an endpoint of a gap, possibly unbounded, of length
at least $t/(4N s_i)$. Also
$|x_i-\mu_i|\le(1+4N)t s_i$ by~\eqref{eq:scalebound}.

For every $i$ probe both adjacent entries at mesh points
$\mu_i+q t/(8N s_i)$ covering this last interval and extending one
step past either end. Some probe captures the required $x_i$, since
one step into the indicated gap suffices. The number of probes
for index $i$ is $O_N(1+s_i^2)=O_N(d_i)$. For every candidate fix
that coordinate, solve the remaining problem recursively, and return
the best result. The empty problem costs constant time. Induction on
$|I|$ proves the claimed cost since
\[
      \sum_{i\in I} d_i/D_{I\setminus\{i\}}=|I|/D_I.
\]
All centers, mesh points and comparison operands have short rational
representations. The recursion depth is bounded in terms of $N$,
trial radii use only powers of two times $2N\eta$, and comparisons
of norms use squared values throughout.
\end{proof}

\subsection{Application to the scheduling lists}

\begin{proof}[Proof of Theorem~\ref{th:condtwo}]
Use unit speeds. Enumerate the assignments of the exceptional jobs.
If the exceptional jobs are unspecified, try the constantly many
choices of $N$ levels among the at most $a+N$ observed densities,
checking the number of discarded jobs and choosing a feasible set
minimizing the time bound. Any exceptional job at a chosen density
can simply be included in that level.
For level $i$ let $P_i$ be its total work and $z_i$ its signed work,
the difference of the loads assigned to the two machines. The Smith quadratic identity
gives the assignment-dependent objective on these levels as
\[
 \tfrac14\sum_{i,j=1}^N\min(r_i,r_j)z_i z_j
       +\tfrac12\sum_{i=1}^N z_i
          \sum_{e\text{ exceptional}}\min(r_i,\rho_e)z_e,
\]
where $z_e=\pm p_e$ is fixed. Also
$\sum_i r_iP_i^2\le4\OPT$, by deleting all cross-level and
exceptional costs and balancing work fractionally within each level.

Construct a list by bracketing the attainable subset sums
independently in each level. Trimming a list of subset sums is a
classical approximation technique~\cite{ik}. Here we keep both
extremes in each interval, as in Horowitz and Sahni~\cite{hs},
so that we can round in either direction.
Partition $[0,P_i]$ into $M$ cells of width $P_i/M$,
including $P_i$ in the last cell. Start with zero and at each job
merge the retained subset sums with their translate by the job's
work. Keep both extremes in every occupied cell, with witnesses.
Any attainable subset work is retained or lies in a retained bracket
of width at most $P_i/M$. Indeed a previous bracket translates to a
bracket before trimming. Any gap wider than a cell after trimming
was already empty of candidates before trimming, since its endpoints
are the facing extremes of different cells. Such a gap therefore
cannot contain an attainable work. This proves the assertion by
induction. Two scans of the final cells store the next and previous
occupied cell, so both adjacent entries to any rational query are
available in constant time by division and a constant number of
comparisons. Construction and backpointers cost $O(nM)$.

In the branch of an optimum, independently round its subset work in
each level to the two bracket ends with probabilities preserving its
mean. The signed work has unchanged mean and variance at most
$P_i^2/M^2$. Mixed and linear terms retain their expectations, so
some list tuple increases the optimum by at most
$\sum_i r_i P_i^2/(4M^2)\le \OPT/k$.

Choose powers of two $b_i$ with $b_i^2\le r_i<4b_i^2$ and set
$x_i=b_i z_i$. Queries on these lists reduce to subset-work queries
by an increasing affine change. Twice the displayed objective is in
the form of Lemma~\ref{lem:gapsearch}, with
\[
       A_{ij}=\frac{\min(r_i,r_j)}{b_i b_j}.
\]
For every $I$ the principal determinant is
\[
 D_I=\left(\prod_{i\in I} r_i/b_i^2\right)\Delta_I.
\]
Indeed, before scaling, subtract the preceding row times the ratio
of the current to preceding density from each row except the first,
working from the bottom up. This gives an upper triangular matrix
with the stated determinant before the $b_i$ factors. In particular
all principal minors are positive and $1\le A_{ii}<4$.

Choose $I$ minimizing the bound in the theorem. Enumerate the
$O_N(M^{N-|I|})$ tuples on its complement and substitute their
coordinates, changing only the linear and constant terms on $I$.
The lemma finds the best completion in $O_N(1/\Delta_I)$ time per
tuple. Compare the resulting true costs including constants, and
recover the best assignment using the stored witnesses. The
preprocessing for the lemma and the powers of two costs
$O_N(\log(2nk))$, absorbed by the displayed bound. Integral processing requirements
and weights of the stipulated sizes give short rational operands
throughout. Only a fixed number of levels enter any cost expression.
\end{proof}

\section{A growing number of interacting levels on two machines}
\label{sec:many}

In Lemma~\ref{lem:gapsearch}, branching on every possible
coordinate incurs a factor depending on the remaining dimension
at every recursive step. Only a fixed number of neighboring
levels need be considered if we localize the largest error.
All interactions between different groups are included in the search.

\begin{theorem}\label{th:many}
Assume the standing input model of Section~\ref{sec:overview}.
Consider two identical machines with $N$ distinct densities
$r_1>\cdots>r_N$. Suppose the levels can be partitioned into
consecutive groups of at most $q$ levels with
$r_{i+1}/r_i\le \theta^2$ at each group boundary, where
$q\ge1$ and $0<\theta<1$ are fixed. Within each group the
ratios are unrestricted. For some constant $C=C(q,\theta)$
there is a deterministic $(1+\varepsilon)$ approximation in
\[
  O_{q,\theta}\left(n\log(2n)+n\sqrt k+
               C^N/\Delta_{[N]}\right)
\]
word operations. In particular $C^N\le n\sqrt k\,\Delta_{[N]}$
suffices for the target time.
\end{theorem}

Use the bracketing lists of Theorem~\ref{th:condtwo},
whose construction and approximation also hold for variable $N$.
Break at all eligible group boundaries, increasing $\theta$ to a
fixed rational below one if needed. After fixing any set of
list choices, the remaining groups are still separated as required.
In this section reindex the remaining levels $1,\ldots,b$.
For analysis use variables $x_i=\sqrt{r_i}\,z_i$, so that
the Hessian of twice the assignment-dependent part of the cost is
\[
 K_{ij}=\sqrt{\min(r_i,r_j)/\max(r_i,r_j)} .
\]
The word implementation will use the original variables.
Write $w$ for the unconstrained conditional minimizer.
For the remaining list product $X$ the problem is to minimize
$\|x-w\|_K^2=(x-w)^T K(x-w)$ over $x\in X$.

\subsection{Localizing the largest error}
Index the remaining nonempty groups consecutively, using $g,h$
for groups, $K_g$ for a diagonal block and $K_{gh}$ for an
off-diagonal block. Put $D=\operatorname{diag}(K_g)_g$.
There are constants $\lambda,\Lambda>0$ depending only on
$\theta$ such that
\begin{align}
 |v_g^T K_{gh} v_h|&\le
        \theta^{|g-h|}\|v_g\|_{K_g}\|v_h\|_{K_h},\label{eq:cross}\\
 \lambda D&\preceq K\preceq\Lambda D .\label{eq:blockineq}
\end{align}
Indeed let $\alpha_i=\sqrt{r_{i+1}/r_i}$.
An off-diagonal block with $g<h$ is the product of the
last column of $K_g$, the first row of $K_h$ and the scalar
$\prod_{i=\max g}^{\min h-1}\alpha_i$.
This proves \eqref{eq:cross} by Cauchy--Schwarz. Summing the
geometric series gives the upper matrix bound. For the lower
one, the precision matrix satisfies
\begin{equation}\label{eq:precision}
 y^T K^{-1}y=y_1^2+\sum_{i<b}
           (y_{i+1}-\alpha_i y_i)^2/(1-\alpha_i^2).
\end{equation}
In fact the linear map giving the normalized differences on
the right, starting with $y_1$, sends $K$ to the identity
by congruence, by the product formula for $K_{ij}$.
The within-group terms occur in $y^T D^{-1}y$.
The crossing terms are bounded by a constant times their
squared endpoint coordinates, each at most its group's
inverse quadratic form since the diagonal of $K$ is one.
Thus $K^{-1}\preceq\lambda^{-1}D^{-1}$ as claimed.

\begin{lemma}\label{lem:maxblock}
For a minimizer $x$ put $e=x-w$ and
\[
 a_g=\|e_g\|_{K_g},\qquad
 b_g=\min_{v\in X_g}\|v-w_g\|_{K_g},\qquad
 A=\max_g a_g,\quad \eta=\max_g b_g .
\]
Then $A\le C_\theta\eta$ independently of the number of groups
and of all within-group ratios.
\end{lemma}
\begin{proof}
For any nonempty interval $I$ of groups replace all the groups
in $I$ by their separate minimizers in $b_g$. Using optimality
and \eqref{eq:cross}--\eqref{eq:blockineq} gives
\begin{equation}\label{eq:interval}
 \lambda\sum_{g\in I}a_g^2\le
 \Lambda |I|\eta^2+
 2A\sum_{g\in I,\,h\notin I}\theta^{|g-h|}(a_g+\eta).
\end{equation}
The double sum of the geometric factors is at most
$2\sum_{j\ge1}j\theta^j$. As $\eta\le A$, it follows that
$\sum_{g\in I}a_g^2=O_\theta(|I|\eta^2+A^2)$.

Fix a group attaining $A$. Take the intervals about this
group of integer radii $0,\ldots,L-1$, clipped to the available
groups, counting repetitions. Let $W$ be the largest interval.
Sum \eqref{eq:interval} over the $L$ intervals.
A pair $g,h$ contributes to the boundary sum at most
$|g-h|$ times, by the triangle inequality for their distances
to the center. Thus
\[
 \lambda L A^2\le
 O_\theta\left(L^2\eta^2+
            A\sum_{g\in W}(a_g+\eta)\right)
 \le O_\theta\left(L^2\eta^2+L A\eta+\sqrt L A^2\right).
\]
The last step uses Cauchy--Schwarz and the preceding estimate
on $W$. Choose $L$ to be a sufficiently large constant depending
only on $\theta$ to absorb the last term. The resulting quadratic
inequality proves the lemma.
\end{proof}

\subsection{An exact search on the lists}
\begin{proof}[Proof of Theorem~\ref{th:many}]
At each node compute all $b_g$ by Lemma~\ref{lem:gapsearch}
in groups of dimension at most $q$. If $\eta=0$ return the
continuous center. Otherwise select any group $G$ attaining
$\eta$. Consider its indices together with the immediately
preceding and immediately following indices, when present.
Call this set $J$. There are at most $q+2$ possible indices.

For any minimizer use $u=Ke$ and put $d_i=(K^{-1})_{ii}$.
For $i$ in group $g$,
\begin{equation}\label{eq:location}
 |e_i|\le \sqrt{(K_g^{-1})_{ii}}\,a_g
                   \le C_\theta\sqrt{d_i}\,\eta .
\end{equation}
The second inequality follows by Lemma~\ref{lem:maxblock} and
the fact that the inverse diagonal on a principal submatrix
cannot exceed the full inverse diagonal. The latter follows
by maximizing $v_i^2/\|v\|_K^2$ first over vectors supported
on the group and then over all vectors.

There is an $i\in J$ satisfying
\begin{equation}\label{eq:localgrad}
          |u_i|\sqrt{d_i}\ge \sqrt\lambda\,\eta/(q+2).
\end{equation}
Indeed, by \eqref{eq:precision} the matrix $K^{-1}$ is
tridiagonal. Thus $e_G=(K^{-1}u)_G$ uses only columns in
$J$. Each such column $c_i$ has $\|c_i\|_K^2=d_i$, so
$\|(c_i)_G\|_{K_G}\le\sqrt{d_i/\lambda}$ by
\eqref{eq:blockineq}. The triangle inequality and
$a_G\ge b_G=\eta$ prove \eqref{eq:localgrad}.

For each $i\in J$ probe the predecessors and successors in $X_i$
on a mesh covering \eqref{eq:location} about $w_i$, with step
a sufficiently small constant times $\eta/\sqrt{d_i}$ and an
extra step on each side. The step and radius can be adjusted
within constant factors. For an index satisfying
\eqref{eq:localgrad}, the minimizer's coordinate is an endpoint
of a gap of length at least $2|u_i|$ in the improving direction,
since $K_{ii}=1$. Some probe therefore returns it.
There are $O_{q,\theta}(d_i)$ probes at $i$ since $d_i\ge1$.
Fix each returned value in turn and recurse. Comparing complete
assignments gives the exact list optimum by induction.

\paragraph{Counting nodes.}
Write $\Delta$ for the current determinant $\det K$.
It is the product of successive relative gaps on the remaining
levels. A child's determinant after fixing $i$ is $d_i\Delta$.
Also $\det K_g\ge\Delta$ for every group, by the product formula
or by the inverse diagonal bound. The separate group searches
and bookkeeping at a node therefore cost at most
$O_{q,\theta}((1+N)^c/\Delta)$ for some fixed $c$, including
the probes since $d_i\le1/\Delta$. Summing the reciprocals of
the child determinants gives at most $C_1/\Delta$,
where $C_1$ depends on $q,\theta$ alone. The tree depth is
at most $N$. Summing by depth and absorbing polynomial factors
in the base yields $O_{q,\theta}(C^N/\Delta_{[N]})$ operations.
The search is depth first, storing a probe counter and the
current best result at each active node.

\paragraph{Short operands for an unbounded number of levels.}
Compute fresh conditional centers in the original coordinates.
Write $R_{ij}=\min(r_i,r_j)$ on the remaining levels. The
linear coefficient at $i$ contributed by fixed levels is a
sum of $r_i z_j$ over higher levels and $r_j z_j$ over lower
ones. Each $z_j$ is a signed sum of integer job sizes and
$r_jz_j$ a signed sum of integer weights. Store the two integer sums separately, so the coefficient
has the form $r_i$ times an integer plus an integer. When fixing
a level, one integer addition per remaining level updates these
sums.
The inverse of $R$ is tridiagonal with short rational entries,
since
\[
  v^T R^{-1}v=v_1^2/r_1+
      \sum_{i<b}\frac{(v_{i+1}/r_{i+1}-v_i/r_i)^2}
                         {1/r_{i+1}-1/r_i}.
\]
This follows from \eqref{eq:precision} by scaling.
So $w_i/\sqrt{r_i}$ is short and $d_i=r_i(R^{-1})_{ii}$
is short. Each $b_g^2$ is computed in the original coordinates
using $R_{gg}$ in dimension at most $q$, with the dyadic
rescaling of Theorem~\ref{th:condtwo} for the local search.
In particular $\eta^2$ is one such rational. Probe steps in
signed work units use constant-factor dyadic approximations to
$\sqrt{\eta^2/(r_i d_i)}$. The radius uses
$\sqrt{\eta^2 d_i/r_i}$. Final objective comparisons can use
the integral Smith costs directly, or the quadratic in signed
load differences using the integer products $r_jz_j$. The full determinant
is used only for analysis.

For clarity, powers of two bracketing any positive short
rational can be found in constant time after linear
preprocessing in $n+\lceil\sqrt k\rceil$. Use a power-of-two
radix between this quantity and twice it, tabulate the binary
length of each digit by halving, and inspect the leading nonzero
digit of the numerator and denominator. There are constantly
many digits under the word convention. This also handles the
power searches in the bounded-dimensional subroutines, including
square roots to constant factors. All loops on probe counts
or local mesh sizes have polynomially bounded counters since
the groups have bounded size. This proves the claimed time.
\end{proof}

\subsection{An explicit two-branch rule}

\begin{corollary}\label{cor:many}
Assume the standing input model of Section~\ref{sec:overview}.
If $r_i/r_{i+1}\ge64$ at all successive levels on two
identical machines, the bound is
\[
             O(n\log(2n)+n\sqrt k+2^N).
\]
Thus $N\le\log_2(n\sqrt k)$ suffices for the target time.
Also, for each fixed input exponent $p$ with
$p_j,w_j\le (2nk)^p$, a fixed ratio
$r_i/r_{i+1}\ge\max\{64,2^{4p}\}$ suffices on its own,
regardless of the number of levels.
\end{corollary}
\begin{proof}
Every remaining normalized matrix $K$ has off-diagonal row
sums at most $2\sum_{j\ge1}8^{-j}=2/7$. Take
$\eta=\max_i\operatorname{dist}(w_i,X_i)$, returning $w$ if
this vanishes, and let $A=\|x-w\|_\infty$ at an optimum.
Holding the other coordinates fixed, $x_i$ must be a nearest
list element to
\[
             w_i-\sum_{j\ne i}K_{ij}(x_j-w_j).
\]
This point differs from $w_i$ by at most $2A/7$, so
$A\le\eta+4A/7$, giving $2A/7\le 2\eta/3$.
For any $i$ attaining $\eta$, this point is strictly inside
the empty interval about $w_i$ of radius $\eta$.
Consequently one of the two neighbors at the unshifted
$w_i$ occurs in an optimum, including the case of only
one available neighbor. Recurse on these choices.

At a node with $b$ remaining levels the linear coefficients
and the already fixed contribution to the cost can be passed
to a child in $O(b)$ operations. The cost increment is integral
after multiplication by four, by the signed weight identity
above. Centers take $O(b)$ operations by tridiagonality, and
$\eta$ can be compared using squares. Saving or copying the
best remaining choices costs $O(b)$ as well.
Summing $(1+b)2^{N-b}$ over $b$ gives $O(2^N)$.
For the last assertion the density spread is at most
$(2nk)^{2p}$, so $2^{N-1}\le\sqrt{2nk}$ under the stated
ratio. Every cross term is evaluated, even for distant levels.
\end{proof}

\subsection{Overlapping windows with no limit on the level count}
\label{sec:windows}

The two-branch rule can avoid a search of depth $N$ altogether
under a stronger fixed separation. The following ratio is
independent of the word-size constant, $n$, $N$ and $k$.

\begin{theorem}\label{th:windows}
Assume the standing input model of Section~\ref{sec:overview}.
On two identical machines, if every pair of successive densities
satisfies $r_i/r_{i+1}\ge4096$, a deterministic
$(1+\varepsilon)$ approximation takes $O(n\log(2n)+n\sqrt k)$
word operations for any number of levels and arbitrary job sizes.
\end{theorem}

\begin{proof}
Put $\alpha=1/64$, $\beta=1/8$ and let $L$ be the least
positive integer with $64^L\ge C_0 k$ for a sufficiently large
absolute constant $C_0$. Use the bracketing lists with
$M=\lceil\sqrt{C_0 k}\rceil$. Use the scaled variables and
matrix of Theorem~\ref{th:many} on all $N$ levels. We minimize
$x^T K x$, which enters the scheduling cost with coefficient
$1/4$. Thus
\[
 |K_{ij}|\le\alpha^{|i-j|},\qquad
 |x_i|\le S_i=\sqrt{r_i}P_i,\qquad
                       \sum_i S_i^2\le4\OPT.
\]
Partition the levels consecutively into blocks of $L$, except
possibly the last. For a block $I$ let $W$ consist of $I$
and the two neighboring blocks when present. Its size is at
most $3L$. If such a window contains all levels we can already
use Corollary~\ref{cor:many}, since $2^{3L}=O(\sqrt k)$.

\paragraph{Unknown exterior assignments.}
For each $l$ choose a dyadic $\widehat S_l\in[S_l,2S_l]$.
For the current window put
\[
       D_i=\sum_{l\notin W}\beta^{|i-l|}\widehat S_l
                         \qquad(i\in W).
\]
These numbers are positive. For all $i,j\in W$,
$D_j\le\beta^{-|i-j|}D_i$. Therefore
\begin{equation}\label{eq:window-norm}
 \sum_{j\in W\setminus\{i\}} |K_{ij}|D_j
 \le 2\sum_{t\ge1}(\alpha/\beta)^t D_i=\tfrac27 D_i,
 \qquad
 \left|\sum_{l\notin W}K_{il}x_l\right|\le D_i .
\end{equation}
The recursion for this window uses no decisions outside it.
At a node let $U\subseteq W$ be the remaining indices, fixing
the choices in $W\setminus U$ made so far. If $U$ is empty
output the current choices on $I$ only. Otherwise compute the
continuous center $w$ in $U$ ignoring jobs outside $W$.
Take
\[
               \eta=\max_{i\in U}
                    \operatorname{dist}(w_i,X_i)/D_i .
\]
When $\eta\ge8$, branch on the two neighbors at $w_i$ for
one maximizing $i$, as in Corollary~\ref{cor:many}.
When $\eta<8$, set all remaining coordinates to nearest
entries at $w_i$ and output the choices on $I$ only.

Fix a single optimum $x$ on the full product of bracketing
lists. At a node where the fixed choices agree with $x$ put
$A=\max_{i\in U}|x_i-w_i|/D_i$. Each $x_i$ is nearest to
\[
   w_i-\sum_{j\in U\setminus\{i\}} K_{ij}(x_j-w_j)
           -\sum_{l\notin W}K_{il}x_l .
\]
By \eqref{eq:window-norm} its query differs from $w_i$ by
at most $(2A/7+1)D_i$. The triangle inequality gives
$A\le\eta+4A/7+2$, hence $2A/7+1\le 2\eta/3+7/3$.
For $\eta\ge8$ this is strictly less than $\eta$. At the
maximizing index the two neighbors therefore include $x_i$.
Following that branch preserves agreement.

If the recursion stops with $\eta<8$, then $A<24$.
For any remaining coordinate the change to the chosen nearest
entry has magnitude at most $32 D_i$. Moreover
$|(Kx)_i|\le(24+2\cdot24/7+1)D_i\le32D_i$, by the same
two estimates and the equation defining $w$. Thus each block
has an output agreeing with $x$ except on coordinates with both
small change and small gradient. The small gradient bound is
essential because an estimate of the coordinate error by itself
would give a first-order loss.

\paragraph{Combining the block choices.}
Use these particular outputs simultaneously and call the resulting
vector $x+v$. Each coordinate now uses the $D_i$ of its own
block's window. Every omitted index in this definition is at
distance at least $L+1$. Extending the sequence by zeros and
using the triangle inequality for shifted sequences gives
\[
  \left(\sum_i D_i^2\right)^{1/2}
  \le 4\sum_{t>L}\beta^t\left(\sum_i S_i^2\right)^{1/2}.
\]
The row sums of $K$ are at most two. Expanding the quadratic,
the bounds on changed coordinates imply
\[
  2v^TKx+v^T K v
     \le 4\cdot32^2\sum_i D_i^2
     =O(\beta^{2L}\OPT).
\]
Thus some combination of the outputs is sufficiently accurate.
To select one, omit interactions of blocks that are neither
equal nor adjacent. For \emph{every} tuple the absolute change
in the quadratic is bounded by
\[
       2\sum_{t>L}\alpha^t\sum_i S_i^2=O(\alpha^L\OPT)
\]
by Cauchy--Schwarz. This estimate pays both for comparison with
the specified tuple and for restoring the omitted interactions
of the computed schedule. We have $\beta^{2L}=\alpha^L\le1/(C_0 k)$.
Together with the initial bracketing error, a sufficiently
large $C_0$ gives the required approximation.

\paragraph{Time and recovery.}
A block has at most $2^{3L}=O(\sqrt k)$ outputs. For output $a$
of block $I$ store its internal quadratic $Q_I(a)$ together
with signed work $P_I(a)=\sum_{i\in I}z_i$ and signed weight
$Y_I(a)=\sum_{i\in I}r_i z_i$. For the preceding block $I'$
the dynamic program for the truncated objective is
\[
  V_I(a)=Q_I(a)+
       \min_{b}\{V_{I'}(b)+2P_{I'}(b)Y_I(a)\}.
\]
Use just $Q_I$ on the first block. The equality follows because
each job of $I'$ has higher density than every job of $I$.
Evaluate all queries by sorting lines by slope, keeping only
the lowest intercept at each slope, and building their lower
envelope in decreasing slope order. Delete a last line whenever
its intersection with the next line precedes its start of
optimality. Each deletion pays for an earlier insertion.
Scan queries in increasing order and retain minimizing indices.
This costs $O(\sqrt k\log(2k))$ per block, including sorting.
Trace back a least last value and expand the level witnesses.

There are $O(N/L)$ blocks in the case needing the window
algorithm. Within one window a node costs $O(L)$ since the
current linear terms can be updated by one interaction per
remaining index and the center uses the tridiagonal inverse.
The internal quadratic of an output takes $O(L)$ by a signed
prefix sum. Thus the total search and combination cost is
$O(N\sqrt k)$, within the time to construct the bracketing
lists. To compute all exterior bounds $D_i$ in linear time,
precompute the powers of $\beta$ and the arrays
\[
 A_0=0,\quad A_j=\widehat S_j+\beta A_{j-1},\qquad
 T_{N+1}=0,\quad T_j=\widehat S_j+\beta T_{j+1}.
\]
For a window $W=[a,b]$ the sum is
$D_i=\beta^{i-a+1}A_{a-1}+\beta^{b-i+1}T_{b+1}$.
Each level is in at most three windows.

Choose the $\widehat S_l$ using squared comparisons and the
binary-length table of Section~\ref{sec:many}. Density separation
and the input bound imply $N=O(\log(2nk))$.
All $D_i$ are dyadic with a common denominator
polynomial in $2nk$ because $N=O(\log(2nk))$. The comparisons
of normalized distances use their rational squares and
$w_i/\sqrt{r_i}$ as in Theorem~\ref{th:many}. All signed
weights, block quadratics and dynamic programming values are
integers of polynomial magnitude. Thus the recursion and the
envelope computation use only short operands.
\end{proof}

\section{Implicit tables on three machines}\label{sec:joins}

We next consider the following query on three uniformly related
machines. At a cut in Smith order we are given the prefix loads
$u_i$ and seek a minimum-cost assignment of the remaining $t$ jobs.
The queries at different cuts may be chosen adaptively. The split
into two lists below follows the meet-in-the-middle method of
Dhar et al.~\cite[Section~4]{dhar} for identical machines. We use
the speed-dependent coefficients of~\eqref{eq:affine}, share the
preprocessing among suffixes and account for the word operations.

\subsection{Continuation values}
Put $P=\sum_i u_i$, $\alpha_i=s_i/\sum_b s_b$ and $x=u-P\alpha$.
A position $x$ is attainable if some assignment of the prefix
produces it. Use a recursion with terminal value zero,
increment $d_{ji}=p_j(e_i-\alpha)$ and stage cost at the new
position $y$ given by
\[
 G_{ji}(y)=\frac{p_jw_j}{2s_i}
        +\frac{\rho_j-\rho_{j+1}}{2}\sum_b y_b^2/s_b,
      \qquad j=n-t+1,\quad \rho_{n+1}=0 .
\]
Define
\[
 f_0(x)=0,\qquad
 f_t(x)=\min_i\{G_{ji}(x+d_{ji})+f_{t-1}(x+d_{ji})\}.
\]
A \emph{pure record} specifies one assignment of the remaining jobs,
together with its sum of stage costs as a function of $x$.
An implicit table is
a rule that returns such a record on demand. If its value $V_t(x)$
lies in $[f_t(x),f_t(x)+e_t]$ for every attainable position and
$V_0=0$, then for \emph{every} choice of machine
\begin{equation}\label{eq:local}
 V_t(x)\le G_{ji}(x+d_{ji})+V_{t-1}(x+d_{ji})+e_t .
\end{equation}
This follows directly from the minimum recursion for $f_t$.
Thus the pathwise error is at most $\sum_t e_t$. One can query
just the initial position for a schedule, or start there and take
the first decision of a fresh answer at each cut. In the latter
case use $G_{ji}(x+d_{ji})+f_{t-1}(x+d_{ji})\le V_t(x)$ for
the machine returned, then telescope the inequalities with $f_t$. The same guarantee
holds for queries chosen adaptively, since each bound holds for
every attainable prefix.

For an assignment $A$ let $U_A,Y_A$ be its machine work and
weight totals and $c_A$ its cost starting empty. At prefix work
$u$ it suffices to minimize
\begin{equation}\label{eq:actual}
                     c_A+\sum_i u_i Y_{A,i}/s_i .
\end{equation}
Its difference from the pure record value is independent of $A$.
Indeed, writing $D_s=\operatorname{diag}(s_i)$ and
$P_l'=\sum_{a=j}^l p_a$, the record value on the zero-sum plane is
\[
 \frac{\rho_j}{2}x^T D_s^{-1}x+x^TD_s^{-1}Y_A+c_A
       -\frac{\sum_{l\ge j}w_l(2P_l'-p_l)}{2\sum_i s_i}.
\]
To see this, expand the centered square after each job. Centering
subtracts the squared total suffix work through that job divided
by $\sum_i s_i$. Telescoping the density differences gives the
last term. The cross terms with $x$ give $x^TD_s^{-1}Y_A$
because $\sum_i x_i=0$. The remaining terms give $c_A$ by
\eqref{eq:profile}. Before restriction to the plane, the gradient
of the sum of stage costs is
$D_s^{-1}(\rho_j x+Y_A-\alpha\sum_iY_{A,i})$.
All sums use only short operands.

\subsection{Planar queries and an exact split}

\begin{lemma}\label{lem:planes}
For $H$ affine functions in two variables, a minimizer at a
query can be returned in $O(\log(2H))$ time after
$O(H\log(2H))$ deterministic preprocessing. With $a$ additional
integer keys per function, one may restrict to functions whose
keys exceed or equal prescribed thresholds, at an additional
factor $O_a(\log^a(2H))$ in both bounds. Coefficients and queries
are short rationals and $H$ is polynomial in $2nk$.
\end{lemma}
\begin{proof}
Use the three-dimensional convex hull of the coefficient triples
\cite{ph}. Minimizing at $(v,w)$ uses supporting direction $(v,w,1)$.
Intersect the cones of minimizing directions at hull vertices with
the plane of last coordinate one. This gives a planar subdivision
of linear size. In detail the inequalities at a vertex need only
compare it with adjacent vertices, since the incident edges generate
its tangent cone. Each hull edge gives a segment, ray or empty
set of ties by intersecting the cone generated by the two incident
inward face normals with that plane. The incident regions carry
their original indices.

For point location use a persistent search tree~\cite{st}.
Sweep the subdivision in the first coordinate.
Between events store the active boundaries in vertical order in a
balanced search tree. At a vertex remove the ending boundaries,
then insert the starting ones in the order immediately to its right.
Copy the changed paths to preserve earlier versions. Each boundary
has constantly many events and each change costs $O(\log(2H))$
including copies. Start with the unbounded boundaries crossing the
first slab. Store the regions immediately above and below each edge,
and the unique region in an empty slab. Binary search for the slab,
then for the vertical position. On a boundary either incident
minimum suffices, using one-sided limits at event coordinates.

For degeneracies one may first perturb the coefficient triples by
$\xi(i,i^2,i^3)$ for distinct positive indices $i$, taking
$\xi$ positive infinitesimal. Every four triples then have nonzero
orientation by the leading Vandermonde term. Their first coordinates
are distinct and every three projections on the first two coordinates
are noncollinear. The same perturbation makes the second coefficients
distinct, avoiding vertical ties between planes in the subdivision.
Use brute force for fewer than four functions. An original strict
comparison at a query persists, so ties are the only possible changes
of answer. The hull construction uses orientation and projected
order tests on a bounded number of input points. Normals and sweep
vertices can always be formed anew from the defining triples.
Comparisons thus use signs of constant-degree expressions in $\xi$,
by the first nonzero coefficient after clearing denominators.
There is no sequence of recursively perturbed coordinates.
All tests take constant word time.

For a key, build a balanced binary tree on its sorted order.
A suffix of this order is a disjoint union of $O(\log(2H))$
node ranges. Recurse on the remaining keys at every node and
use the planar structure at the bottom. Each function participates
in $O_a(\log^a(2H))$ bottom structures, and the same bound holds
on the number consulted. Empty query ranges are allowed.
\end{proof}

\begin{samepage}
\begin{theorem}\label{th:join}
Assume the standing input model of Section~\ref{sec:overview}.
On three machines let $b\le n$ be a nonnegative integer with
$3^b$ polynomial in $2nk$. Build tables for the last $b$ jobs
and every shorter suffix in $O(n+3^b(b+1))$ time after sorting.
At \emph{any} cut with $t$ jobs remaining the same representation
gives an exact minimum and a continuation in
\[
                 O\big(n+(b+1)3^{\max(0,t-b)}\big)
\]
time. In particular for $3^n\le k^2$ the exact optimum and an
assignment take $O(n\log(2n)+nk)$ time.
\end{theorem}
\end{samepage}
\begin{proof}
For each suffix of length $l\le b$ enumerate its $3^l$ assignments
$B$ by a tree of choices. Compute $c_B,U_B,Y_B$ incrementally and
store pointers. In \eqref{eq:actual} substitute
$u_3=P-u_1-u_2$ with the known total preceding that suffix.
Build the affine minimum structure of Lemma~\ref{lem:planes}.
The geometric sum of the costs has the stated bound.

For $t>b$, traverse the choice tree of the intervening $t-b$
jobs in depth-first order. At each leaf $A$, query the common
table of length $b$ at $u+U_A$. Add $c_A+\sum_i u_iY_{A,i}/s_i$.
The resulting comparison minimizes exactly over pairs $(A,B)$
by the cross term $\sum_i U_{A,i}Y_{B,i}/s_i$. The tree has
linear size in its number of leaves. A winning path can be
specified by an assignment index when the number of leaves is
polynomial. For longer traversals one may retain the path by
reference counting nodes on the current and best paths, reclaiming
a node only when neither uses it. The total number of creations
and deletions is linear in tree size, with only $O(n)$ live nodes.
Expand only the final winner. For $t\le b$ call its own table.
Finally take $b=\lfloor n/2\rfloor$ for the last assertion.
\end{proof}

\subsection{Repeated powers of two in a suffix}
\label{sec:digits}

We next address cuts preceding the short suffix. For these cuts
there may be far more than $2\log_3 k$ jobs left. Suppose throughout
this subsection that the three speeds and densities satisfy
\begin{equation}\label{eq:near}
        1\le 1/s_i,\rho_j\le 1+1/(C n^2 k)
\end{equation}
in suitable units, where $C$ is a sufficiently large absolute
constant. Use the original density order and data for all returned
records. Let $P_{\mathrm{all}}$ be total work and
$g=P_{\mathrm{all}}/(C n^2\sqrt k)$.

\begin{samepage}
\begin{theorem}\label{th:digits}
Assume the standing input model of Section~\ref{sec:overview}.
On three machines satisfying~\eqref{eq:near}, fix a cut and
temporarily remove the remaining jobs of size below $g$. Suppose the others can be partitioned into
\begin{enumerate}
\item jobs of sizes $p_0,2p_0,\ldots,2^{h-1}p_0$, each of these
$h$ sizes occurring at least twice, with $h=0$ allowed, and
\item at most $1.9\log_3 k$ additional jobs of arbitrary work.
\end{enumerate}
Given this partition, an implicit table at the cut takes
$O(n+k^{0.95}\log^4(2k))$ time to build. Each query takes
$O(n+k^{0.95}\log^4(2k))$ time and returns a legal pure record
with
\[
        0\le V_t(x)-f_t(x)
             \le O(P_{\mathrm{all}}^2/(C n^2 k)).
\]
The bounds hold uniformly at every attainable prefix.
\end{theorem}
\end{samepage}
\begin{proof}
First replace all densities and speeds by one for the purpose
of choosing a continuation. Every complete assignment in the given
order has original cost between its new cost and
$(1+1/(C n^2 k))^2$ times that cost. Its new cost is at most
$P_{\mathrm{all}}^2$. For a fixed prefix, comparing two continuations amounts to
comparing their complete schedules. In the new problem
the diagonal term is fixed and one minimizes half the sum of
squared final loads.

There is a choice placing all removed jobs on a single machine
with loss $O((ng)^2)$ in this last objective. Starting with an
optimum, take a machine of minimum final load, and move all removed
jobs to it. The scalar product of the old final load vector with
the change is nonpositive. The squared length of that change is
at most $2(ng)^2$. Try each of the three receiving machines, adding
the removed work to its initial load. This is a choice of assignment
only, so the jobs can later be restored to their original positions.

In units of $p_0$ the repeated sizes permit \emph{every} allocation
of their total $T$ into three nonnegative integers. For a target
triple of sum $T$, first distribute one unit to each odd coordinate.
If $a\ge2$ copies of the unit are available, the number of odd
coordinates has the parity of $a$ and is at most $a$, even for
$a=2$. Distribute the other units in pairs within the remaining
capacities, possible since those capacities are even and sum to
at least the remaining number of units. Divide the residual targets
by two and repeat. This also constructs a witness in linear time.
For $h=0$ take $T=0$ and $p_0=1$.

Split the additional jobs into halves of sizes differing by at most
one. Enumerate their assignments separately. Each half has
$O(k^{0.95})$ choices. Write $a$ for the initial loads including
the removed work and the first half, and $b$ for a second-half
load vector. We must minimize
\begin{equation}\label{eq:digitobj}
          \frac12\sum_{i=1}^3(a_i+b_i+p_0 z_i)^2,\qquad
       z_i\in\mathbb Z_{\ge0},\quad \sum_i z_i=T .
\end{equation}
For $T=0$ one planar minimum query per $a$ suffices by expansion,
since the sum of the three coordinates of $b$ is fixed.
For $T>0$ guess the nonempty set $I$ of coordinates where
an optimum has $z_i>0$. The final loads on $I$ differ by at
most $p_0$, since otherwise a unit transfer improves the objective.
Each is strictly within $p_0$ of their average. Thus on $I$
the integer $z_i$ is a floor or ceiling of
\[
 \frac{T}{|I|}+\frac{\bar a_I-a_i}{p_0}+
                     \frac{\bar b_I-b_i}{p_0},
\]
where bars denote averages over $I$. Put
\[
 A_i=\left\lfloor \frac{T}{|I|}+\frac{\bar a_I-a_i}{p_0}\right\rfloor,
 \qquad B_i=\left\lfloor\frac{\bar b_I-b_i}{p_0}\right\rfloor
 \quad(i\in I).
\]
It suffices to try $z_i=A_i+B_i+r_i$ with $r_i\in\{0,1,2\}$,
by adding the two fractional parts. Off $I$ take all three
terms zero. All choices satisfying positivity on $I$ and the sum
constraint are feasible. The above argument includes an optimum
among them.

For each $I$ group the second-half vectors by $\sum_i B_i$.
There are at most three groups since the unfloored terms sum to
zero. Given $a,I,r$ select the group enforcing $\sum_i z_i=T$,
and use the at most three threshold conditions
$B_i\ge1-A_i-r_i$ on $I$. For the eligible vectors write
\[
                a'=a+p_0(A+r),\qquad b'=b+p_0 B .
\]
The sum $S'$ of $b'$ is constant in this group. Expanding
\eqref{eq:digitobj}, the part to minimize is
\[
       \tfrac12\|b'\|^2+(a'_1-a'_3)b'_1+(a'_2-a'_3)b'_2,
\]
with $\|a'\|^2/2+a'_3 S'$ restored before comparing groups.
This is exactly Lemma~\ref{lem:planes} with the threshold keys.
The second-half structures do not depend on the prefix query.
The first-half traversal uses constantly many searches per leaf.
Reconstruct $z$, distribute the digits, restore the original jobs,
and evaluate the true record. This proves both operation counts.
Floors use short rational arithmetic, the cutoff $g$ can be tested
by squaring, and no objective using many unrelated denominators is
accumulated. The two comparison errors give the asserted bound.
\end{proof}

\subsection{A family allowing one query at every cut}

The preceding two constructions can be combined on instances with
a long sequence of repeated sizes followed by a shorter suffix
of arbitrary sizes. For an integer $N$, let
\[
 k=\left\lceil(1.72^2)^N\right\rceil
   =\left\lceil 2.9584^N\right\rceil,\quad M=2^{100N},\quad
 L=N+2\lfloor N/1000\rfloor .
\]
Give the last $L$ jobs arbitrary integer sizes in
$[M,2M)$, with total $P_L$. Let $D$ be the first power of two
at least $100NM$ and put $R=3D/4$. The prefix consists of two
consecutive copies of the list $1,2,4,\ldots,D/2$ and a job of
work $3R-P_L-2(D-1)>0$. The total work is $3R$.
Set $s_3=1$ and $1/s_i=1+q_i/M^6$ for $i=1,2$, where
$q_i\in\{1,\ldots,M\}$. In the stated order give job $j$
density $1+(n-j)M^{-30}$. Scale both processing requirements and
weights by $M^{30}$ to obtain integers without changing these
densities. All data then have $O(\log(2nk))$ bits since
$n=\Theta(N)$ and $\log k=\Theta(N)$.

\begin{corollary}\label{cor:hard}
Assume the standing input model of Section~\ref{sec:overview}.
For every instance of this family and all sufficiently large $N$,
all implicit tables can be built in $O(nk)$ time after sorting
and queried once per cut in $O(nk)$ further time.
They satisfy~\eqref{eq:local} with $\sum_t e_t=o(\OPT/k)$
and give exact answers at every cut with $t\le L$.
\end{corollary}
\begin{proof}
We have $1/s_i-1\le M^{-5}$ and $\rho_j-1\le nM^{-30}$.
Thus~\eqref{eq:near} holds for any fixed $C$ eventually.

Use Theorem~\ref{th:join} with $b=\lfloor\log_3 k\rfloor$
for all $t\le L$. Let $\mu=L/\log_3 k$. The useful range is
$1<\mu<1.9-\tfrac12\log_2 3$: the first inequality ensures
that the suffix can exceed the precomputed length $b$; the
second leaves room for the singly occurring powers of two.
It also implies $\mu<2$, so the query time
$O(n+(b+1)3^{L-b})$ is $o(k)$ apart from the $O(n)$ term.
Our choice has $\log_3 k\ge 2N\log 1.72/\log 3$ and
$L\le1.002N$. Since
\[
              \frac{1.002\log 3}{2\log 1.72}<1.015 ,
\]
we have $L<1.015\log_3 k$ and
$3^{L-b}=O(k^{0.015})$. Thus the query time there is
$O(n+k^{0.015}\log(2k))$. The shared preprocessing takes
$O(n+k\log(2k))=O(nk)$, using $n=\Theta(\log(2k))$.

At every earlier cut each binary list remaining above $g$ is
empty or a suffix of the same sequence of powers of two.
Their intersection gives two copies of each consecutive size.
The other powers occur singly, at most
$1+\log_2(P_{\mathrm{all}}/g)=\tfrac12\log_2 k+O(\log n)$ of them.
Together with the $L+1$ possible additional jobs their number,
in units of $\log_3 k$, is at most
\[
              1.015+\tfrac12\log_2 3+o(1)<1.9.
\]
Use Theorem~\ref{th:digits}. The list boundaries can be read
from the two doubling sequences starting at the minimum job size.
The per-cut bound is $O(k)$ since $n=O(\log(2k))$ here.
Finally $P_{\mathrm{all}}^2\le6\OPT$ by the load identity, so the
sum of all cut tolerances is $O(\OPT/(n k))$.
\end{proof}

\section{Three interacting densities on three machines}
\label{sec:triple}

\begin{samepage}
\begin{theorem}\label{th:triple}
Assume the standing input model of Section~\ref{sec:overview}.
Fix $a\ge0$. On three identical machines suppose
all but at most $a$ jobs have one of three densities
$r_1>r_2>r_3$. Set
\[
 \Delta=(1-r_2/r_1)(1-r_3/r_2),\quad
 M=\Theta(\sqrt k),\quad J=\lceil\log_2(2M)\rceil .
\]
There is a deterministic $(1+\varepsilon)$ approximation in
\[
 O_a\left(n\log(2n)+nk+
     \frac{kJ}{\Delta}\big(1+\mathbf 1_{\{n\ge cJ^{7/4}\}}
                                     \log^3(2n)\big)\right)
\]
word operations, for an absolute $c>0$.
In particular the target time holds for any fixed positive lower
bound on $\Delta$. There is no upper bound on the density ratios
and no restriction on the job sizes.
\end{theorem}
\end{samepage}

With two density levels the planar search in Lemma~\ref{lem:list-fallback}
uses one list to query the other. With three levels, enumerating
the first two lists would require up to $O(M^4)$ queries on the
last one. We reduce this to $O(M^2/\Delta)$ queries per triple of lists. After fixing
some coordinates we compute the continuous minimizer in the
remaining ones. At least one remaining coordinate of the discrete
optimum lies close enough to its continuous center relative to
the size of its gradient. A search on a family of grids can find
a suitable assignment without knowing that coordinate in advance.

\begin{lemma}\label{lem:geomtriple}
Let $Z_i$, $1\le i\le3$, be nonempty lists of $O(M^2)$
zero-sum triples of norm $O(M)$. Consider
\[
 Q(z)=\tfrac12\sum_{i,j=1}^3 A_{ij}z_i\cdot z_j+
                \sum_{i=1}^3 b_i\cdot z_i+c ,
\]
where $A$ is symmetric positive definite with diagonal entries in
$[1,\Lambda]$ for fixed $\Lambda$, and the $b_i$ are zero-sum
triples of norm $O(M)$. Suppose all data are short rationals.
In $O(M^2\log(2M)/\det A)$ word operations one can find a tuple in
$\prod_i Z_i$ with value at most $\min Q+O(1)$ over that product.
The constants can depend on the displayed bounds.
\end{lemma}
\begin{proof}
Build a planar nearest-vector structure for each list as in
Lemma~\ref{lem:planes} by minimizing the affine functions
$\|v\|^2-2q\cdot v$ in the two independent coordinates of the query
$q$. This takes $O(M^2\log(2M))$ operations, with $O(\log(2M))$
per query. We recurse after fixing coordinates to list elements.
For a nonempty remaining index set $I$, let $w$ minimize the
conditional quadratic over the full product of zero-sum planes,
obtained by solving its linear equations. With one coordinate
left, a nearest vector to its continuous minimum is optimal.

Otherwise put $d_i=(A_{II}^{-1})_{ii}$ and let $z$ be a
discrete conditional optimum with gradients $G_i=\nabla_iQ(z)$
for $i\in I$. Take $i$ maximizing $\sqrt{d_i}\|G_i\|$, and let $t$
be the least power of two at least $\max(1,\|G_i\|)$.
Every gradient has norm $O(M)$ since the fixed
coordinates too are list elements and $|A_{ij}|\le\Lambda$.
The off-diagonal entries of the positive definite inverse have
absolute value at most $\sqrt{d_i d_j}$, whence
\[
        \|z_i-w_i\|\le \sum_{j\in I}\sqrt{d_i d_j}\|G_j\|
                     \le 3d_i \|G_i\|\le 3d_i t.
\]
Try all $i\in I$ and all dyadic $1\le t\le C M$, for a
sufficiently large fixed $C$. For each choice probe points $q$
in the zero-sum plane whose first two coordinates lie in the
intersection of two squares. One has radius $C' d_i t$ about the
first two coordinates of $w_i$. The other has radius $C'M$ about
the origin. Use the union of the two grids
\[
      (t/B)\mathbb Z\times\mathbb Z,\qquad
                   \mathbb Z\times(t/B)\mathbb Z
\]
in these coordinates, with fixed integers $B>8\sqrt6\Lambda$
and $C'$ sufficiently large. For every probe take a nearest
$v\in Z_i$ to $q$, fix $z_i=v$, and recurse. Return a tuple
of least value among the results.

For the correct $i,t$, some probe satisfies
\[
          q=z_i-\alpha G_i/A_{ii}+\xi,\qquad
          1/4\le\alpha\le1/2,\qquad \|\xi\|=O(1).
\]
Indeed, when $t>1$, one of the first two coordinates of $G_i$
has magnitude at least $\|G_i\|/\sqrt6>t/(2\sqrt6)$ because the three
sum to zero. As $\alpha$ varies, the corresponding coordinate
of $z_i-\alpha G_i/A_{ii}$ traverses an interval longer than
$t/B$. Choose a multiple of $t/B$ there and round only the other
independent coordinate to the nearest integer. When $t=1$ take
$\alpha=1/2$ and round both to integers. Both squares cover
these probes by the conditional distance bound, the bounds on the
list elements and gradients, and $d_i\ge1/\Lambda$.

For $\delta_z =v-z_i$, nearestness gives
\[
     \|\delta_z \|^2+2\alpha G_i\cdot \delta_z /A_{ii}-2\xi\cdot \delta_z \le0 .
\]
Changing only $z_i$ to $v$ increases $Q$ by at most
\[
  \tfrac12 A_{ii}\bigl(-(1/\alpha-1)\|\delta_z \|^2+
                             2\xi\cdot \delta_z /\alpha\bigr)
   \le \frac{A_{ii}\|\xi\|^2}{2\alpha(1-\alpha)}=O(1).
\]
Thus at least one branch increases the conditional minimum by
at most a constant. There are only two branching steps.

The number of probes at this $i,t$ is
\[
 O\left((1+\min(M,d_i t)/t)(1+\min(M,d_i t))\right)
 =O\left(\frac{\min(M,d_i t)^2}{t}\right)
\]
since $1\le t\le CM$ and $d_i\ge1/\Lambda$.
Sum the geometric series on either side of $t=M/d_i$ to get
$O(Md_i)$ probes for $i$, including the iteration over scales.
Writing $D_I=\det A_{II}$ gives $d_i=D_{I\setminus\{i\}}/D_I$.
With one coordinate left a single query costs $O(\log(2M))$,
which is $O(\log(2M)/D_I)$ since $D_I\le\Lambda$ then.
Inductively $|I|$ remaining coordinates cost
$O(M^{|I|-1}\log(2M)/D_I)$ because the determinant ratios telescope.
No new nearest-vector structure is needed in a recursive call.
Solving systems of bounded order, computing grid ranges by
integer division, and evaluating $Q$ use boundedly many words.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:triple}]
Sort the jobs by density. Among the at most $a+3$ observed
densities, first check whether at most two of them cover all but
at most $a$ jobs. If so, apply Lemma~\ref{lem:list-fallback}. Otherwise,
choose a triple maximizing $\Delta$ among those covering all but
at most $a$ jobs. Every feasible triple must now consist of observed
densities, so this takes $O_a(1)$ time given the counts and can
only improve the bound. Treat all jobs outside the triple as
exceptional.

Use unit speeds and the zero-sum plane of centered load vectors.
Enumerate the at most $3^a$ assignments of exceptional jobs.
For a fixed assignment let $z_j=p_j(e_l-\mathbf 1/3)$ if
exceptional job $j$ is on machine $l$. Put
\[
  L_i=\sum_{\text{all jobs }j}\min(1,\rho_j/r_i)p_j,\quad
  H_i=L_i/M,\quad
  c_i=\sum_{\text{exceptional }j}\min(1,\rho_j/r_i)z_j
\]
for $i=1,2,3$. Let $P_i$ be the level work and $u_i$ its centered
load vector. By~\eqref{eq:profile}, the
assignment-dependent part of the cost for the other jobs is
the following quadratic $F(u)$, where $R$ denotes its matrix.
\[
 R_{ij}=\min(r_i,r_j),\qquad
 F(u)=\tfrac12\sum_{i,j}R_{ij}u_i\cdot u_j+
                       \sum_i r_i c_i\cdot u_i,\qquad
 g_i(u)=c_i+\sum_j (R_{ij}/r_i)u_j .
\]
Thus $r_i g_i$ is the gradient in level $i$.
Set $E=\max_i r_i L_i^2\le6\OPT$ by~\eqref{eq:scale-bound}. We have
\[
 D=\sum_i r_i H_i^2\le3E/M^2,\qquad
                 (R_{ij}/r_i)H_j\le H_i .
\]
The latter inequality holds term by term in the work sums.

Group each level by Lemma~\ref{lem:list-grouping} and apply
Lemma~\ref{lem:lists} with $L_0=L_i$.
Each list has $O(M^2)$ vectors and a parameter $t_i\ge1$,
possibly infinite, with $1/\infty=0$. Each vector on the list
is within $O(H_i/t_i)$ of its recoverable witness. For every
exterior $b$ with $\|b\|\le4L_i$, some list attains squared
distance to $-b$ at most $D_*^2+O(H_i^2)$ with $D_*/t_i=O(H_i)$,
where $D_*$ is the least attainable distance for the grouped level.
For each triple of lists use the score
\[
        S(x)=F(x)+\sum_i r_i\|g_i(x)\|^2/t_i^2 .
\]
By Lemma~\ref{lem:list-grouping}, grouping costs $O(D)$
in the objective, restricting one level at
a time. For any tuple $x$, recovering its witnesses changes
each vector by $O(H_i/t_i)$, so the linear terms in the change
of $F$ are bounded above by the penalty plus $O(D)$.
All quadratic terms are $O(D)$ by $R_{ij}H_j\le r_iH_i$.
Conversely take a grouped optimum $u^*$ and apply the lists at
each shifted exterior $g_i(u^*)/2-u_i^*$.
Its norm is at most $L_i$, since the exterior excluding
$u_i^*$ has norm at most $L_i-P_i$.
The shifted identity~\eqref{eq:list-shift} yields
$\|x_i-u_i^*\|=O(H_i)$, $\|g_i(u^*)\|/t_i=O(H_i)$ and an
increase $O(r_iH_i^2)$ when changing just coordinate $i$ to $x_i$.
The three cross terms and the penalties are $O(D)$ by the
same inequality. Thus some tuple has $S(x)\le F(u^*)+O(D)$.

To minimize the score within additive $O(E/M^2)$ choose
positive dyadic rationals $h_i$ with
\[
          1\le M^2r_i h_i^2/E<4 .
\]
They can be found by doubling or halving in $O(\log(2nk))$
operations. Use $z_i=x_i/h_i$ and $Q(z)=(M^2/E)S(x)$.
The lists now have norms $O(M)$ since $h_i\ge H_i$ and
$\|x_i\|=O(L_i)$. For the spectral analysis alone define
\[
 C_{ij}=R_{ij}/\sqrt{r_i r_j},\qquad
 U=\operatorname{diag}(M h_i\sqrt{r_i/E}),\qquad
 V=\operatorname{diag}(1/t_i^2).
\]
Then the quadratic matrix in Lemma~\ref{lem:geomtriple} is
\[
             A=U(C+2CVC)U .
\]
The matrix $C$ is positive semidefinite by the integral
representation of $R$, has trace three, and satisfies
$\det C=(1-r_2/r_1)(1-r_3/r_2)=\Delta>0$ by expansion.
Since $A-UCU$ is positive semidefinite, $\det A\ge\det(UCU)
\ge\Delta$ by conjugating by $(UCU)^{-1/2}$.
The diagonal entries of $A$ lie between one and $4(3+2\cdot3^2)$.
The linear coefficient vector is
$U(I+2CV)\bigl(M\sqrt{r_i/E}\,c_i\bigr)_i$, of norm $O(M)$
since $\|c_i\|\le L_i$. Compute all coefficients directly from
the rational formula for $Q$ without square roots.
Lemma~\ref{lem:geomtriple} now gives the required search
accuracy. For each assignment of exceptional jobs take the best
score, recover its witnesses and evaluate the actual schedule in
Smith order. Taking the best actual schedule avoids comparisons
of scores with different omitted constants. In the branch of an
optimum the total additive error is $O(E/M^2)$. Choose the fixed
multiplier in $M$ accordingly.

If $n\le\lfloor\log_3 M\rfloor$ enumerate directly.
Otherwise $J=O(n)$ and each triple of lists costs $O(M^2J/\Delta)$.
By Lemma~\ref{lem:lists}, if $n<cJ^{7/4}$ for a sufficiently
small absolute $c>0$, there are at most eight triples and
construction and recovery take $O(nM^2)$ time. Otherwise there
are $O(\log^3(2n))$ triples, and construction and recovery
still cost $O(nM^2)$. Indeed for $n\ge cJ^{7/4}$,
$J=O(n^{4/7})$, while $\log^3(2n)=O(n^{3/7})$;
multiplying gives $J\log^3(2n)=O(n)$.
For fixed $\Delta>0$ the same observations absorb the search
cost into $O(nM^2)$.
\end{proof}

\section{Summary, limitations and open problems}\label{sec:limits}
Theorems~\ref{th:fullgrid}--\ref{th:minty} give approximation schemes
with two complementary kinds of running time. The simple dynamic
program attains the conditional exponent $d/2$ of $1/\varepsilon$
in the word RAM model. The refined algorithms have a larger accuracy
exponent but need only linear time in $n$ after sorting.
Corollary~\ref{cor:grouped} further reduces the number of expensive
updates. Table~\ref{tab:comparison} specifies the regimes in which
the bounds complement each other. In the case of bounded class
cardinality the simple algorithm already attains the joint target
for either machine environment. The main open problem is to attain
this target for arbitrary classes. In particular, can an amortized
analysis of translated grids bound the total rounding variance by
$O_m(B_t^2/K)$ with $O_m(K^{d/2})$ positions even when a class contains
many jobs? It would also be useful to reduce the logarithmic factors
in the two-machine implicit bin search, or to obtain a more efficient
construction of the attainable-load lists for four or more interacting
densities. These are possible directions, not additional theorems.

Corollary~\ref{cor:hard} illustrates how a query can select
from more assignments than the size of the data structure.
This works because the search over one half of the assignments is
shared across all choices for the other half. The integer allocation
also removes all paired binary sizes from the enumeration.

\paragraph{Enumeration at a cut.}
Take three unit-speed machines, $n=k$ and $p_j=w_j=2n+2j+1$.
At the initial cut all jobs exceed $g$, and no work occurs twice.
Theorem~\ref{th:digits} therefore leaves all $n$ jobs in the
additional set, exceeding its hypothesis for large $n$.
In Theorem~\ref{th:join} the choice $b=\lfloor\log_3 k\rfloor$
requires at least $3^n/k$ leaf visits for this query alone.
More generally, any split in that particular enumeration visits
at least $3^{n/2}$ leaves in construction or evaluation. This
limitation concerns the continuation search. Since the jobs all
have the same density, Lemma~\ref{lem:list-fallback}
approximates the global scheduling objective in the target time.

\paragraph{Grid resolution.}
In Theorem~\ref{th:smallmarks} the comparison still allows order
$k^{1/4}$ charges up to logarithms at constant load difference,
costing a factor $k^{1/8}$ in resolution. For more identical
machines Lemma~\ref{lem:weighted} gives the corresponding
$k^{3/10}$ count and $k^{3/20}$ loss per coordinate. In
Theorem~\ref{th:packed-lines} the number of small fields that
fit in a word can be much smaller than the square root of a class
size.

\paragraph{Combining density levels.}
In Lemma~\ref{lem:geomtriple} a large partial gradient pays
for leaving one coordinate of a planar query on a coarse grid.
With four levels, the same recursion has three branching
steps and only gives an $O(M^3)$ bound on queries for a
uniformly conditioned matrix. Even at three levels, fixed
separation matters in that argument. For instance the
three densities $1+2/L,1+1/L,1$ give
$\Delta=1/((L+1)(L+2))$. For $L$ growing, the analysis of
the clipped grids can spend an extra factor of order $L^2$.
The calculation gives no lower bound for scheduling.
On two machines the two-branch rule has a $2^N$ term,
where $N$ is the number of exact density levels.
The window construction removes that dependence but needs
a fixed separation to control the exterior influence. The unrestricted
construction of Theorem~\ref{th:minty} uses a finer lattice to pay for
changes of receiving component.
Its exponent $e_d$ remains strictly above $d/2$.
Thus these results leave open the unrestricted worst-case
$O_m(n\log(2n)+n k^{(m-1)/2})$ word bound.

\paragraph{AI Use.} The results were obtained via ChatGPT Astra 6.2 and 6.3 and were checked with Claude, ChatGPT, and Gemini.

\appendix

\section{Job orders and tables for a fixed number of machines}
\label{app:hierarchy}

We give the constructions used for three or more machines. The order
within a set of jobs depends only on their data. The assignments used
to analyze this order, and the particular sequence of grids used to
track them, need not be known to the algorithm.

\subsection{Orders with few crossings}

We use the low-crossing spanning tree method and the packing argument
for set systems of bounded VC dimension~\cite{cw,mat,haussler}.
We include the construction because both the crossing bound on a
particular surface and the time to find the order enter our running
times.

\begin{lemma}\label{lem:order}
Let $a\in\{2,3\}$ and let $x_1,\ldots,x_\ell\in\R^a$ be in general
position, meaning that any at most $a+1$ of the vectors $(1,x_j)$
are linearly independent. For $a=3$ suppose also that
$x_j=(1/p_j,\rho_j,p_j\rho_j)$ with $p_j,\rho_j>0$.
There is an order in which every affine hyperplane avoiding the
points separates $O(\sqrt\ell)$ consecutive pairs.
For short rational coordinates the order can be found deterministically
in $O(\ell^{a+1}\log(2\ell))$ word operations. The same holds for
coordinates that are rational functions of a common positive
infinitesimal, with bounded degree and short rational coefficients,
if the hypotheses hold for all sufficiently small positive values.
\end{lemma}

\begin{proof}
A cut is the bit string specifying the positive side of a strict
affine test on all the points. Include both orientations and the
two constant strings. We first bound the number of patterns that
$t$ cuts induce on the points by $O((t+1)^2)$. In the plane the
$j$th line adds at most $j$ regions. In dimension three restrict
a plane to the surface in the lemma. Multiplication by $p$ gives
the equation
\[
                  A p+B+(C p+D p^2)\rho=0
\]
in the positive $(p,\rho)$ quadrant. Perturb the planes slightly
while preserving all signs on the finite input. We can make each
denominator nonzero as a polynomial, avoid common positive roots
of numerator and denominator, and avoid coincident graphs.
Each rational graph has a bounded number of arcs, and two graphs
intersect a bounded number of times by cross multiplication.
The $j$th graph thus adds $O(j)$ regions.

\paragraph{Finding a close pair.}
Give the cuts positive weights of sum $W$, and take any $h\ge2$
active points. Write $\delta W$ for the least weight of cuts
separating an active pair. We claim $\delta=O(1/\sqrt h)$.
For a sample of $t$ cuts join the distinct membership strings of
active points that differ in exactly one coordinate. Every induced
subgraph has at most $D$ times as many edges as vertices for an
absolute constant $D$. Indeed, the pattern bound applies to each
subsample, so at most a constant $D$ coordinates can realize all
binary patterns. This is a bound on the VC dimension. To obtain
the edge bound, induct on the number of coordinates, with
dimension zero immediate. Split at the last bit and project away
that bit. The edges within the layers number at most the sum of
the edge counts in the union and the intersection of the projected
families. The union has dimension at most $D$. The intersection
has dimension at most $D-1$, and its cardinality is the number of
edges between the layers. Induction gives the claim.

Give each vertex its multiplicity among the $h$ points and each
edge the smaller of its endpoint multiplicities. Summing the
induced edge bound over positive integer multiplicity thresholds
bounds the total edge weight by $Dh$.
For large $h$, sample $t=\lfloor c\sqrt h\rfloor$ cuts independently
in proportion to their weights, with $c>0$ small enough that the
first $t-1$ cuts give at most $h/2$ distinct strings.
If the last cut splits a class of size $b$ into sizes $b_0,b_1$,
its contribution in the last direction is at least $b_0b_1/b$.
Conditionally on the first cuts, $\E[b_0b_1]\ge\delta\binom b2$
by summing over pairs. The expected weight in the last direction
is therefore at least $\delta h/4$. Symmetry gives
$t\delta h/4\le Dh$. Bounded $h$ is immediate.

\paragraph{Constructing an order.}
Give every distinct cut initial weight $\ell$. Join an active
pair of least separating weight and delete one endpoint, breaking
ties by index. For every cut separating this pair replace its
weight $w$ by $w+\lceil w\eta\rceil$, where
$\eta=\lceil\log_2(2\ell)\rceil/\lceil\sqrt\ell\rceil$.
Continue until one point remains. Since $w\ge\ell$, the total
weight grows by a factor at most
\[
 \exp\left(O\left(\eta\sum_{h=2}^\ell h^{-1/2}\right)\right)
       =\ell^{O(1)} .
\]
There are $O(\ell^a)$ cuts as shown below. Thus each weight stays
polynomial in $\ell$, and each cut separates at most
$O(\log(2\ell)/\log(1+\eta))=O(\sqrt\ell)$ chosen edges.
The edges form a tree, since each deleted vertex points to a
later survivor. List the vertices in order of first visit in a
depth-first tour. Each separated consecutive pair accounts for a
disjoint portion of the tour traversing a separated edge. The tour
uses each edge twice. This gives the desired order. Sampling was
used only to prove the close-pair bound.

\paragraph{Listing the cuts.}
For $\ell\le a+1$ any order will do. Otherwise put $v_i=(1,x_i)$
and $H_i=\{z:v_i\cdot z=0\}$ in coefficient space $\R^{a+1}$.
The closure of each strict sign cone has a compact slice where
the sum of the forms oriented positively in the cone equals one.
Indeed, this sum is positive on every nonzero vector in the
closure since the $v_i$ span. At a vertex of the slice exactly
$a$ forms vanish by independence and dimension. Enumerate the
two rays in the common nullspace of each choice of $a$ forms.
Determine the other signs by determinants and allow all signs
for the zero forms. These choices are all realizable by a small
perturbation, by independence. This lists $O(\ell^a)$ strings
before duplicate removal. For infinitesimal data the first
nonzero coefficient at zero gives each polynomial sign, accounting
also for denominator signs. Each determinant involves a bounded
number of original coordinates of bounded degree, so each sign
test takes constant word time.

\paragraph{Graphs for evaluating the separating weights.}
Join cuts differing in one bit. This graph is connected, since
a generic segment between witnesses crosses the $H_i$ one at a
time. For each $i$, project every edge flipping $i$ to its common
signs on the other indices. The projected strings are exactly the
strict signs of the other forms on $H_i$. To see this, intersect
the segment between two witnesses with $H_i$, or perturb a witness
on $H_i$ to either side. Each projected string specifies just one
such edge. The same enumeration in dimension $a$ lists
$O(\ell^{a-1})$ projected strings for $i$, since the restrictions
of any $a$ other forms to $H_i$ are independent.
Joining projected strings that differ in one bit gives a connected
graph within $H_i$. Its edge count is $O(\ell^{a-1})$, by
restricting once more to the hyperplane of the flipped bit and
summing over bits. A one-dimensional restriction has just two rays.

On a list of $R$ strings build binary tries in forward and reverse
order, discarding duplicates. For each bit sort the strings by
the pair of trie nodes identifying the prefix before that bit and
the reversed suffix after it. Equal keys give exactly the edges
flipping that bit. This costs $O(\ell R\log(2R))$ time, including
the node indices for all prefixes and suffixes. The full graph
has $O(\ell^a)$ edges by the projected counts, and all projected
graphs together have $O(\ell^a)$ vertices and edges. Thus total
preprocessing takes $O(\ell^{a+1}\log(2\ell))$ time.

\paragraph{One deletion.}
Keep the graphs on the original indices throughout. Root a
spanning tree of the full graph at $o$. Let $b_i(v)$ be bit $i$
of string $v$, let $\pi(v)$ be its parent and let $W_v$ be its
current subtree weight. For $i\ne j$ put
\[
 T_{ij}=\sum_{v:\,\pi(v)v\text{ flips }i}
 W_v\bigl(b_i(v)-b_i(\pi(v))\bigr)(1-2b_j(v)).
\]
Telescoping the disagreement indicator from $o$ along tree paths
gives the separating weight
$W|b_i(o)-b_j(o)|+T_{ij}+T_{ji}$. Only flips of $i$ or $j$ alter
this indicator, and each alteration is counted with its subtree
weight.

To compute row $i$, give the projection of each tree edge
flipping $i$ the signed mass $W_v(b_i(v)-b_i(\pi(v)))$, and all
other projected strings zero mass. Root a spanning tree of the
projected graph and compute signed subtree sums. Initialize each
$T_{ij}$ by the total mass times $1-2b_j$ at this root.
For each projected tree edge flipping $j$, add to $T_{ij}$ the
signed subtree sum below the edge times the change in $1-2b_j$.
This telescopes the last factor in the formula. Each edge updates
one entry, so the row takes $O(\ell+\ell^{a-1})$ time. All rows,
the full tree sums, pair selection and weight updates take
$O(\ell^a)$ time per deletion. All signed sums have polynomial
magnitude. This proves the claimed word bound.
\end{proof}

\subsection{From fractional assignments to integral schedules}

\begin{lemma}\label{lem:support-order}
Consider a piece of $\ell$ jobs with a common nonempty set of
eligible machines and a given integral assignment to those machines.
Preserve the count and total work on each machine. For fractional
assignments $x_{ji}\ge0$, $\sum_i x_{ji}=1$, consider the linear cost
\[
       \sum_{j,i}p_jx_{ji}(a_i+b_i\rho_j+c_iw_j).
\]
There is a feasible assignment of cost at most that of the given
one with at most $2m$ split jobs. Every integral choice of receivers
from its support has $O_m(\sqrt\ell)$ changes in the lifted order
of Lemma~\ref{lem:order}, with the perturbation below. When all
$c_i$ are equal the planar order suffices. The fractions are
marginals of a distribution over such choices preserving counts.
If the work range in the piece has width $h$, any two outcomes
differ in work on each machine by $O_m(h)$.
\end{lemma}

\begin{proof}
For the planar order perturb $(1/p_j,\rho_j)$ by
$(\xi j,\xi j^2)$ with $\xi>0$ infinitesimal. The coefficient of
$\xi^2$ in each augmented triple determinant is a nonzero
Vandermonde determinant. For the lifted order replace $p_j,\rho_j$
by $p_j+\xi j,\rho_j+\xi j$ and take the third coordinate to be
their product. Multiplying each augmented row by the perturbed
work gives, up to column order, $1,p,p\rho,p^2\rho$ in the perturbed
data. The coefficient of degree six in each four-row determinant
is again a nonzero Vandermonde determinant. Pieces of bounded size
can be ordered arbitrarily. The perturbed order stabilizes as
$\xi$ decreases to zero because the construction makes finitely
many determinant tests and uses fixed tie rules.

Use the corresponding perturbed processing requirements and densities in the linear
program, with the work quotas taken from the given assignment
on these same data. In the planar case the work is the reciprocal
of the perturbed first coordinate, and the common $c_i$ term can
be dropped. Replace $b_i$ by $b_i+i\xi$ so the density coefficients
are pairwise distinct for small positive $\xi$. At an optimal
vertex at most $\ell+2m$ entries are positive by the number of
equalities, so at most $2m$ jobs split. By linear programming
duality each supported machine minimizes the cost per unit work
plus a machine constant and a machine multiple of $1/p_j$,
corresponding to work and count quotas. Each pairwise comparison
is a nonconstant affine test in the perturbed coordinates.
A hyperplane through input points ties at most $a$ of them in
dimension $a$. Shift it slightly to preserve all strict signs.
Every change between this pair of receivers either crosses the
shifted hyperplane or touches a tie. The latter accounts for at
most $2a$ changes. Summing Lemma~\ref{lem:order} over the machine
pairs gives the bound. If some fixed jobs were omitted from the
linear program, use the subsequence of the order on all jobs in
the piece. A strict sign string has no more changes on a
subsequence, so the bound in terms of the full piece size persists.

Take a sequence $\xi\downarrow0$ with constant supports and
convergent fractions, possible by finiteness and compactness.
The limit satisfies the original constraints. Its cost is at most
the original assignment's cost by feasibility of that assignment
at every perturbation. Its support is contained in the common
support, so the change bound persists.

In the bipartite graph of fractional entries every incident
vertex has degree at least two because job and machine counts
are integral. On a cycle alternately increase and decrease its
entries up to a boundary in either direction. Choose the two
endpoints with probabilities preserving the current expectation.
This preserves all counts and eliminates a fractional edge.
Iteration gives integral assignments with the required marginals.
Only the split jobs can vary. Since their number on each machine
is fixed, subtracting the minimum work in the piece from every
work leaves differences of totals unchanged and bounds them by
$2mh$.
\end{proof}

\begin{lemma}\label{lem:pending}
Let a sequence of finite distributions on $\R^m$ have coordinate
diameters at most $h_i$ on coordinate $i$ in every distribution.
They admit a coupling preserving every marginal such that every
prefix sum differs from its original mean by at most $mh_i$ in
coordinate $i$.
\end{lemma}
\begin{proof}
Read the distributions in order. Whenever more than $m$ have
more than one positive probability, choose two positive entries
in each of $m+1$ such distributions. The $m+1$ directions obtained
by transferring probability between the chosen pairs are linearly
dependent in $\R^m$. Follow a nonzero dependence in probability
space to the two nonnegativity boundaries and choose between
them with probabilities preserving conditional expectations.
The total mean vector stays fixed and at least one entry vanishes.
Repeat until at most $m$ distributions are pending. At the end
sample the pending choices from their current distributions.
All original marginals are preserved by conditional expectation.
Immediately after a prefix has been read and the probability
perturbations have been completed, the sum of its current mean
vectors equals the sum of its original mean vectors. All but at
most $m$ distributions in this prefix are already supported on a
single vector and will never change. For each of the remaining
distributions, both its current mean and every possible final
choice have coordinate $i$ between the minimum and maximum
original values of that coordinate. The absolute change in
coordinate $i$ is thus at most $h_i$. The triangle inequality
bounds the discrepancy in the sum of this prefix by $mh_i$.
The same reasoning applies to every prefix on every outcome of
the coupled choices, proving the simultaneous assertion.
\end{proof}

\subsection{Grids in coordinates defined by machine groups}
\label{app:contrast}

Write $S_A=\sum_{i\in A}s_i$, $S=\sum_i s_i$ and use the inner
product $\langle x,y\rangle_s=\sum_i s_i x_i y_i$. A bar denotes
subtraction of the speed-weighted mean from every coordinate.
A history comprises an actual partial schedule with cost $f$,
machine times $U$ and a pointer for recovery. At a query $x$ in
the centered space, its score in a class of base density $r$ is
\[
             Q_\gamma(f,U;x)=f+\frac{\|\bar U-x\|_s^2}{2\gamma},
             \qquad \gamma=1/r .
\]
Fix a comparison schedule. Let $U^*$ be its times through a cut
and $V_i^*$ its remaining weight on machine $i$ divided by $s_i$.
The ideal query $x^*=\bar U^*-\gamma\bar V^*$ moves on assigning
job $j$ to machine $i$ by
\[
        d(j,i)=(p_j+\gamma w_j)(e_i/s_i-\mathbf 1/S).
\]

\paragraph{Coordinates.}
A binary split into nonempty sets $A,D$ defines a contrast
\[
   v=\frac{S_D\mathbf 1_A-S_A\mathbf 1_D}{S_A+S_D},
   \qquad \|v\|_s^2=\frac{S_A S_D}{S_A+S_D}.
\]
Recursively splitting the machine set down to singletons gives
$m-1$ orthogonal contrasts. Disjoint supports give orthogonality,
and each ancestor is constant on the support of a descendant of
weighted mean zero. These contrasts form a basis for centered
vectors. The coefficient of $x$ along $v$ is the difference of the
speed-weighted means on $A,D$, hence at most $2\|x\|_\infty$ in
absolute value. Also $\|v\|_\infty\le1$.

\paragraph{Tree of partitions.}
The root at level one has a single part containing all machines.
A node at dyadic level $z$ records a sequence of nested partitions
through that level. Its children try all refinements at $z/2$,
including the unchanged partition. Stop at the last level
$\lambda$ or at a partition into singletons. Each strict refinement
is implemented by binary splits in a fixed order, for example
by separating its new parts in order of least machine index.
Descendants inherit these axes and their levels. At each node
complete the basis by fixed splits within the current parts,
called unresolved axes. The current level specifies the scale
on each unresolved axis. The applications give the radii and
spacings. Identical inherited axes use identical spacings.
Branching is bounded in terms of $m$. Only the strict refinements,
their levels and the current level need to be recorded. Each
strict refinement introduces an axis, and either an unresolved
axis records the current level or the last refinement does.
Consequently $J$ possible levels give $O_m(J^{m-1})$ nodes,
which can be generated in time linear in their number.

At each node use one grid per map $b$ from the bounded set of job
types to machines. The origin is obtained by taking the coefficients
of
\[
        \sum_{j\text{ processed in the class}}
                     d(j,b(\operatorname{type}(j)))
\]
modulo the respective spacings. In particular the latest predicted
receiver of a type is used for \emph{all} previous jobs of that
type. Work and weight totals by type suffice. Keep also a full
grid of origin zero in a common fixed basis at class boundaries.

\paragraph{Updates.}
At a leaf try each machine $i$ from every occupied position $x$.
Append job $j$, adding $w_j(U_i+p_j/s_i)$ to the cost, and change
only the label of its type to $i$. Offer the history at the
neighboring corners of $x+d(j,i)$ in the new grid, using just
the coincident coordinate when the argument lies on a grid plane.
Ignore absent corners and select a history of least actual score
at each destination, retaining a pointer. All ties can be resolved
by the first offer in a fixed traversal.

To allow a change of hierarchy start with the leaf outputs and
empty internal nodes. Pass from children to parents in bottom-up
order, then from parents to children in top-down order, offering
to neighboring corners with unchanged labels and zero displacement.
At every step compare with all offers already present. This permits
passage between any two leaves via their lowest common ancestor,
including staying at the same leaf. Each pass costs linear time
in the total table size. For an oversized singleton requiring
full ranges, pass up to the root, perform its job update there,
and descend afterwards. At class start offer from the full grid
to each root label and descend. At class end ascend and offer
from every root label to the full grid. Initialize the first
full grid with the empty schedule. At termination take the
cheapest actual schedule and restore Smith order.

If a split is introduced at level $z$, its two children are
unions of parts at $z$. The coefficient of $d(j,i)$ on this
axis depends on $i$ only through its part at $z$. Hence the
translated position belongs to the new one-dimensional lattice
whenever the old and new receivers of that type belong to the
same part. On an unresolved axis repetition of the same receiver
suffices. The first job of a type has no previous contribution to
its origin. If a partition changes between two occurrences of a
type, charge the possible rounding to an intervening change,
at most once per type per change. During a conversion between
parent and child, all axes resolved at the parent have the same
basis vectors, spacings and origin residues. Only the other axes
can incur rounding. A path through the lowest common ancestor
uses at most two edges at each level.

\paragraph{Procedure: advance an integral hierarchy table.}
The input is one job $j$, the type totals up to the cut,
the current leaf arrays, and the hierarchy of grids; the
output is the array family for the next cut.
\begin{enumerate}
\item If $j$ is an oversized singleton, first ascend to the
      root with zero displacement and use the root as the
      only source and destination node for the job itself.
      Otherwise use the leaf nodes. Compute the new type
      totals and allocate empty destination arrays with
      origins computed from those totals and all receiver
      labels.
\item For each selected node, label and occupied index, read $(f,U)$
      and compute, for each machine $i$,
      $f'=f+w_j(U_i+p_j/s_i)$ and $U'=U+(p_j/s_i)e_i$.
      Set the label for the type of $j$ to $i$ and use the
      corresponding destination grid in the same node.
\item Compute the coefficients of $x+d(j,i)$ in that basis.
      For each axis take floor and ceiling relative to its
      new origin and spacing. For every combination of
      these indices within the grid radii, compare the
      score of $(f',U')$ with the current destination
      record, retaining the smaller and its pointer.
      There are at most $2^d$ combinations.
\item If the job was updated at the root, descend from
      its output without processing the job again. Otherwise,
      if it ends a block, perform the bottom-up merge into
      empty internal arrays and then the top-down merge
      (both with zero displacement and unchanged labels);
      retain all competing offers.
\end{enumerate}
The invariant is that each nonempty record represents an actual
assignment of exactly the current processed set. The minimum
is over the enumerated offers, not over all schedules; the
comparison lemma establishes the quality of the retained
histories. Empty arrays remain empty. All operations touch
only a constant number of neighboring entries or edges per
position for fixed $m$.

\paragraph{Transfer between classes.}
For a change from $\gamma$ to $\gamma'>\gamma$, take at each
new full point $x$ the history at an occupied old full point $y$
minimizing
\begin{equation}\label{eq:hier-transfer}
            Q_\gamma(f_y,U_y;y)
              +\frac{\|x-y\|_s^2}{2(\gamma'-\gamma)} .
\end{equation}
This is a separable squared-distance transform~\cite{fh}.
Replace the old axes by the new ones successively, minimizing
along one coordinate at a time and carrying the winning original
index. Each one-dimensional minimum has the form
$\min_y\{a_y+c(x-y)^2\}$ with $c>0$. Subtract $cx^2$ to obtain
lines of slopes $-2cy$ in decreasing order. Maintain their lower
envelope on a stack. Delete the last line when its intersection
with the incoming line is no later than its starting point, then
retest with the new last line. Each line is inserted and removed
at most once. Scan the queries in order, and leave an empty
slice empty. This costs linear time per axis in the sizes of
the corresponding arrays. In both applications the full grid
counts on each axis are the same up to constant factors in all
classes, so every intermediate array has comparable size.

A history stores original integer totals and costs with a common
denominator from the fixed speeds. A position is specified by its
indices and basis. Recompute its origin from type totals and use
the current basis for conversion. Thus grid coordinates never
accumulate rational denominators along paths. During a transfer
there are only $m-1$ axes, and intersections can be compared by
cross multiplication from the defining lines. The stated short
rational parameters and polynomially bounded indices therefore
suffice for all table operations.

\subsection{Error under changes of grid}
The correctness analysis of these grid operations uses the common
comparison lemma in Section~\ref{sec:fullgrid}. In particular
Lemma~\ref{lem:grid-potential} applies to a conversion of two grids
at the same cut, and to the transfer~\eqref{eq:hier-transfer}.

\section{Grouping jobs and handling large instances}\label{app:group}

Here $K$ is a sufficiently large integer, $T=\int_0^\infty P(v)^2\,dv$,
and the classes of Section~\ref{sec:classes} are fixed before
grouping. A group has the total work and total weight of its jobs.
Its density is their work-weighted mean and belongs to the original
class. The class totals and bases used in the analysis consequently
remain unchanged. The proofs use the coupling in
Lemma~\ref{lem:pending}.

\subsection{Identical machines}

For unit speeds write $\Phi=\frac12\sum_i\int L_i(v)^2\,dv$.
The remaining term of~\eqref{eq:profile} is independent of the
assignment. We compare $\Phi$ before and after grouping, since the
diagonal itself can change substantially.

\begin{lemma}\label{lem:group-identical}
In linear time after sorting one can reduce each class to
$O(\sqrt K)$ jobs so that the minimum of $\Phi$ increases by at most
$O_m(F/K)$ over all classes. Expanding any assignment of the groups
and restoring Smith order cannot increase $\Phi$.
\end{lemma}
\begin{proof}
Keep jobs of work greater than $P_t/\sqrt K$ as singletons.
In the remaining ordered list form longest consecutive groups $G$
of total work $p(G)$ and density span $\Delta_G$ satisfying
\[
       p(G)\le P_t/\sqrt K,\qquad p(G)\Delta_G\le r_t P_t/K .
\]
Disjoint consecutive pairs of groups violate at least one cap.
The first accounts for $O(\sqrt K)$ pairs by total work. For the
second, sum the square roots of the products and apply
Cauchy--Schwarz using total work $P_t$ and total span at most $r_t$.
There are also at most $\sqrt K$ singletons above the work cap.
The lists of means and of large singletons can be merged in order.
Expansion cannot increase $\Phi$, because the work-weighted mean
of the pairwise minimum densities is at most the minimum of the two
means. This applies also to the pairing of a group with itself.

Fix the large jobs as in an original optimum. Allow the other groups
to split fractionally among machines and minimize $\Phi$ over these
fractions. For the resulting profiles put
$f(v)=\min_i\int_0^v L_i(y)\,dy$. By moving an infinitesimal amount
of work, every machine used by a group $G$ must attain this minimum
at its mean density $\bar\rho_G$. The tangent inequality for the
square, taken at the fractional solution, bounds its excess over
the original optimum in $\Phi$ by
\[
       \sum_G\left(p(G) f(\bar\rho_G)-
                    \sum_{j\in G}p_j f(\rho_j)\right).
\]
Indeed, the marginal cost of the old assignment of each job $j$
at these profiles is at least $f(\rho_j)$ per unit of work.
The function $f$ is concave as a minimum of concave functions.
On the interval of densities of a group, subtract a linear function
with slope equal to the left derivative at the right endpoint.
This leaves its displayed difference unchanged and bounds it by
$p(G)\Delta_G$ times the drop in slope over the open interval.
Singleton intervals contribute zero. The open intervals are disjoint
within a class and the slopes there lie between zero and $B_t$.
The total is therefore at most
$\sum_t r_t P_t B_t/K=O(F/K)$ by Lemma~\ref{lem:scales}.

Apply Lemma~\ref{lem:pending} in each class to the integral machine
choices of the small groups in order of decreasing mean density,
using their fractional allocations as probabilities. The linear
change has expectation zero. At each threshold $v$ the discrepancy
in a machine's work is at most
$(m/\sqrt K)\sum_{t:2r_t\ge v}P_t$. Its squared integral is
$O_m(F/K)$ by~\eqref{eq:imp-conv}. Hence some integral assignment
satisfies the bound.
\end{proof}

\subsection{Uniformly related machines}

\begin{lemma}\label{lem:group-uniform}
With arbitrary speeds one can reduce a class to $O(K)$ jobs in
linear time after sorting. The optimum for the reduced instance is
at most $(1+O_m(1/K))\OPT$. An assignment of the reduced instance
expands to a schedule of no greater cost on the original instance.
\end{lemma}
\begin{proof}
First merge all machines of speed below $1/K$ into a fastest
machine and then return its speed to one. At the combined speed,
merging the jobs in Smith order decreases or preserves both terms
of~\eqref{eq:profile}, by Cauchy--Schwarz for the integral and
monotonicity of the reciprocals for the diagonal. Reducing the
combined speed increases cost by at most a factor $1+m/K$.
Every remaining machine has speed at least $1/K$. With a single
machine the original problem on the retained set is immediate.

Split the density range $[r_t,2r_t)$ into $K$ equal intervals,
visiting only occupied ones. Keep jobs larger than $P_t/K$ as
singletons. Pack the rest greedily within each interval in Smith
order, starting a new group when the total work would exceed
$P_t/K$. Two consecutive packed groups in an interval have combined
work above this cap, so there are $O(K)$ groups in all.
Expansion executes a group's jobs contiguously, each completing
by the completion time of the group. Sorting again can only help.

For comparison only, lower every density to its interval's left
endpoint. Choose a Smith-order optimum on these lowered data.
By Lemma~\ref{lem:move} the work in class $t$ on machine $i$ is at
most $s_i B_t$, since lowering the weights within the same class
can only decrease the corresponding scale. Split each packed group
on these machines in proportion to the original work shares of
its members in this optimum. The profiles are unchanged. Apply
Lemma~\ref{lem:pending} to the packed groups in each class in
decreasing lowered density. The linear change in the integral term
has expectation zero. At every threshold $v$ the discrepancy in
each machine's work is at most $(m/K)\sum_{t:2r_t\ge v}P_t$.
Since $1/s_i\le K$, the expected quadratic increase is $O_m(F/K)$
by~\eqref{eq:imp-conv}. For the diagonal the expected contribution
of packed groups in class $t$ on $i$ is at most
\[
       \frac{2r_t}{2s_i}\frac{P_t}{K}\,s_i B_t
       =r_t P_t B_t/K .
\]
Singletons are unchanged. Summing by Lemma~\ref{lem:scales} and
restoring the true group weights, which increases each fixed
schedule's cost by at most a factor $1+1/K$, proves the claim.
\end{proof}

\begin{lemma}\label{lem:large-n}
When $n\ge K^{d+4}$, a schedule of cost
$\OPT+O_m(F/K)$ can be found in $O_m(n\log(2n))$ word operations
on uniformly related machines.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:group-uniform}. There are
$O(\log(2nk))=O(\log(2n))$ classes by the input bounds and at most
$O_m(K)$ grouped jobs in each original class. Keep these classes for
the algorithm: the new densities stay inside their original intervals,
so the class bases, their factor-two separation, and the values $B_t$
are unchanged. With a single retained machine use Smith's rule.

Otherwise use the orthogonal basis, score~\eqref{eq:base-score},
job updates, and class transfer~\eqref{eq:base-transfer} of
Section~\ref{sec:fullgrid} on the retained machines. Use spacing
$B_t/K$ in every coordinate and grid radius $C_m B_t$ for a fixed
constant $C_m$. There is no recursive call to the large-instance
branch of that section.

For a grouped optimum, Lemma~\ref{lem:move} bounds every time
coordinate by $B_t$ and every remaining weight divided by speed
by $2r_t B_t$. Thus the ideal query coefficients have magnitude
at most $3B_t$. At the start of the class the nearest grid
point has error at most $B_t/(2K)$ per coordinate. There are
$O_m(K)$ job updates, each adding a rounding error of at most
$B_t/K$ in every coordinate. Therefore every comparison path,
even without a probability bound, stays within radius $C_mB_t$
if the fixed constant $C_m$ is large enough.
The comparison potential~\eqref{eq:base-potential}
and the one-step analysis in Section~\ref{sec:fullgrid}
bound the sum of conditional variances in speed norm, including
the initial offset, by $O_m(K(B_t/K)^2)=O_m(B_t^2/K)$.
At each class boundary use~\eqref{eq:base-boundary}. Summing the
resulting expected potential increases gives $O_m(F_g/K)$, where
$F_g$ is the cost of the grouped instance on its fastest
machine. In this application no comparison path is stopped.
The minimum-cost final entry has excess cost at most this
expectation. In fact $F_g=O_m(F)$, because on one machine the
integral of the squared profile grows by at most a factor two
within a class and is unchanged between classes; the diagonal
sum is at most that integral. Together with grouping and
expansion this yields the claimed error $O_m(F/K)$.

Every table has $O_m(K^d)$ positions (or fewer if machines were
removed). As in Section~\ref{sec:fullgrid}, each job update and
each class transfer takes linear time in the table size for fixed
$m$. The time after sorting and grouping is consequently
$O_m(K^{d+1}\log(2n))$, which is $O_m(n\log(2n))$ under the
assumption $n\ge K^{d+4}$. The integer group totals remain
polynomial in $2nk$, and the arithmetic and recovery bounds of
Section~\ref{sec:fullgrid} apply without change.
\end{proof}

\section{Approximating the attainable loads on three identical machines}\label{app:lists}

In the proof of Theorem~\ref{th:triple}, each density level has to
be processed before the assignments at the other levels are known.
We give a construction that works for every possible contribution
of these other jobs to the objective. Some of its list entries are
rounded loads. Only the entry selected for the final schedule needs
an explicit assignment.

\subsection{Grouping and the list guarantee}

Center a work vector by subtracting its mean in every coordinate,
and use the Euclidean norm on the resulting plane of zero-sum triples.
Consider a nonempty level of total work $P$. Fix a short rational
$L_0\ge P$ and an integer $M=\Theta(\sqrt k)$, $M\ge2$. Put
$J=\lceil\log_2(2M)\rceil$ and $H=L_0/M$. An exterior vector $b$
is a centered vector. For a centered load $u$ on the level, the
objective of interest is $\|u+b\|^2$.

\begin{lemma}\label{lem:list-grouping}
Keep jobs of work at least $H$ individually. In the remaining
sequence, accumulate jobs until their total work reaches $H$ and
start a new group. The resulting $N$ jobs, counting each group as
a single job, satisfy $N=O(M)$. For every fixed exterior $b$, this
restriction increases the minimum of $\|u+b\|^2$ by $O(H^2)$.
\end{lemma}
\begin{proof}
Every full group has work in $[H,2H)$ and only the last may be
smaller, giving the count. Fix the large jobs as in a minimizing
assignment. Distribute the other work fractionally starting at
the three loads of the large jobs shifted by $b$. Fill the lowest
loads to a common height with every other load at least that high.
This minimizes the sum of squares, since any transfer from a higher
to a lower load decreases it until the loads are equal. Centering
subtracts a constant from the sum of squares. Partition the ordered
small jobs into the resulting three work quotas, splitting groups
at quota boundaries. Round each of the at most two split groups to
one of its receiving machines. Only loads at the common height
change, so the linear term in the change of squared norm vanishes.
The quadratic term is $O(H^2)$. Expanding groups preserves the loads.
\end{proof}

All attainable vectors in the next lemma refer to assignments of
the grouped jobs. We give its proof in several steps below.

\begin{lemma}\label{lem:lists}
In $O(N M^2+M^2J\log(2N))$ word operations one can construct
$O(\log(2N))$ lists of at most $O(M^2)$ vectors each.
Each list has a parameter $t\ge1$, possibly $\infty$.
Every vector $x$ on it has an attainable centered work vector
within $O(H/t)$, recoverable for any one chosen entry in the
construction time bound. Use $1/\infty=0$.

For any centered $b$ with $\|b\|\le 4L_0$ put
$D_*=\min_u\|u+b\|$ over attainable vectors.
Some list contains an $x$ satisfying
\[
           \|x+b\|^2\le D_*^2+O(H^2),\qquad D_*/t=O(H).
\]
The lists and their parameters are independent of $b$.
If $N<c_0 J^{7/4}$ for a sufficiently small absolute $c_0>0$,
there are at most two lists and the time is $O(NM^2)$.
\end{lemma}

\subsection{A cover by rounded sums}

The first list uses a cover of the attainable vectors in both
directions. The following construction also applies to the partial
lists that we combine later. We state it for a fixed number of
machines to make the dependence on dimension explicit.

\begin{lemma}\label{lem:fftcover}
Fix $a\ge2$ machines and put $d=a-1$. Let $R\ge2$ be an integer
polynomial in $2nk$. For $n_0\le n$ positive integer job sizes of
sum $P$, each with a nonempty list of allowed machines, one can
construct a finite set of vectors of sum $P$ in
$O_a(n_0 R^d)$ deterministic word operations. Each attainable load
vector is within $O_a(P/R)$ in maximum norm of a stored vector
and conversely. For any one selected stored vector an assignment
witnessing this guarantee can be recovered within the same time.
\end{lemma}
\begin{proof}
Store the first $d$ coordinates and infer the last by subtraction.
Take a leaf capacity $b=\max(1,\lfloor\log_a R\rfloor)$, found
by repeated multiplication. If $n_0\le b$, enumerate all assignments
directly. Otherwise form consecutive leaves of $b$ jobs, except
possibly the last. Pad their number to the next power of two by
empty leaves and build a complete binary tree. The height $t$ of a
node above the leaves starts at zero. Write $P_v$ for the work in
node $v$. Empty nodes have just the zero vector. In a nonempty node
of height $t$ use the unit
\[
      e_v=P_v/D_t,\qquad D_t=R\,2^{\lfloor t/(2d)\rfloor}.
\]
Thus a vector has integer indices in $[0,D_t]^d$.
At a leaf enumerate the permitted assignments and round each
coordinate down in its unit. Keep one assignment for each occupied
index vector.

At an internal node $v$ first round each stored child vector down
in the parent unit. For a child $u$ this amounts to evaluating
$\lfloor i P_uD_t/(D_{t-1}P_v)\rfloor$ at an old index $i$.
Store the resulting occupied positions and one child index per
position. Form the sumset of the two resulting sets on the integer
grid by convolving their indicator arrays and retaining all positive
coefficients. The coordinate sums cannot exceed $D_t$ because every
rounding was downward. In particular the scaling uses only the
original work sums and the current indices.

Every exact assignment follows a path of additions and roundings
to a stored root vector, even if some intermediate choices are
discarded as duplicates. Conversely any stored root vector has
such a derivation. For recovery, at the selected index scan the
first rounded child set and test membership of the required
complement in the second. Follow the stored child indices and
repeat, visiting at most one requested index per node. The
absolute rounding loss in each of the first $d$ coordinates
in either direction is bounded by
\[
     2\sum_{v:P_v>0} e_v
         \le \frac{2P}{R}\sum_{t\ge0}2^{-\lfloor t/(2d)\rfloor}
         =O_a(P/R).
\]
Here each leaf rounds once, each internal node rounds its two
children, and the total work at any height is $P$. The inferred
coordinate loses at most $d$ times this bound.

A convolution takes $O_a(D_t^d\log(2D_t))$ operations, as justified
below. There are $O(n_0/(b2^t))$ nodes of height $t$ and
$D_t^d\le R^d2^{t/2}$. The sum of the internal costs is at most
\[
 O_a\left(\frac{n_0 R^d}b
       \sum_{t\ge1}2^{-t/2}(\log(2R)+t)\right)=O_a(n_0 R^d).
\]
The leaf enumerations cost $O_a(n_0 a^b)=O_a(n_0 R)$ and the arrays
and recovery scans fit the same total bound as the convolutions.
The leaf capacity absorbs the logarithm of the transform size
at the first merges. The geometric refinement of the units handles
all higher merges without a height factor in the accuracy.

\paragraph{Exact support by bounded precision.}
Encode an index vector by its ordinary positional
integer in base $2D_t+1$. Additions have no carries between
coordinates. Zero pad the two one-dimensional arrays to a
power of two $T$ between $2(2D_t+1)^d$ and $4(2D_t+1)^d$.
The ordinary convolution now agrees with the cyclic one.
Every integer coefficient is at most $T$. The following
fixed-point implementation recovers these integers exactly.

Use the radix-two complex Fourier transform~\cite{fft}, multiplying the
two transforms entrywise, taking the unnormalized inverse, and
dividing by $T$. This identity follows by summing the powers of
a primitive $T$th root of unity over one period. Splitting the defining
sums into even and odd indices gives $\log_2 T$ layers of
butterflies $(x,y)\mapsto(x+\omega y,x-\omega y)$ per transform,
with $\omega$ a power of a primitive root or its conjugate.
An exact forward intermediate has modulus at most $T$ and an
inverse intermediate at most $T^3$.

Use dyadics with unit $u=2^{-B}$,
$B=C\lceil\log_2(2T)\rceil$ for a sufficiently large absolute
constant $C$, and round real and imaginary parts after each
operation. Generate a primitive root starting at $(0,1)$ for
order four and repeating
\[
            c'=\sqrt{(1+c)/2},\qquad s'=s/(2c').
\]
Clip approximate cosines and sines to $[0,1]$. A square root
to accuracy $u$ takes $O(B)$ comparisons by bisection. The exact
new cosine is at least $1/\sqrt2$, and the approximate one at
least $1/2$. Consequently each step multiplies the maximum
coordinate error by at most eight and adds $O(u)$, by the
difference of two square roots and the quotient rule.
The final root error is $O(T^3u)$. The $T$ successive powers
by rounded multiplication have error $O(T^4u)$, by summing
the geometric progression with ratio $1+O(T^3u)$.
The root and its powers take $O(T+\log^2(2T))$ operations.

In one butterfly the maximum absolute complex error $E$
therefore becomes at most $3E+O(T^7u)$ by expanding the product
against the exact intermediate. After one transform it is
$O(T^9u)$ from exact input. Pointwise products have error
$O(T^{10}u)$ and the unnormalized inverse has error
$O(T^{12}u)$. Choosing $C$ large makes the error after scaling
strictly below $1/2$. Round to the nearest integer to get the
exact support. All these quantities, including pre-rounding
products and divisions, have $O(\log(2T))=O_a(\log(2nk))$
bits. The transform uses ordinary scalar word operations.
\end{proof}

For later use, suppose the leaves are $q$ lists of actual loads,
each with a fixed total work and with $P$ the sum of these totals.
Use one list per leaf in the same construction. Reading and
rounding the lists costs linear time in their total length, in
addition to the array costs. The latter are $O_a(qR^d\log(2R))$
by the same geometric series, since we now have $q$ leaves.
The approximation in both directions and the recovery procedure
remain valid for all sums of one choice per list.

\subsection{Comparison near a prescribed distance}

Return to the $N$ grouped jobs on three machines. Measure work
in units of $e=H/h$, where $h=\lceil\sqrt N\rceil$. Total work
is at most $Mh$ in these units. For the analysis only, fix an
exterior vector $b$ with $\|b\|\le4L_0$. Write
\[
 Q=\frac{\|u+b\|^2}{2e^2},
\]
where $u$ is the centered final load in the original units.
As a function of the first two uncentered loads in scaled units,
$Q$ is quadratic with a positive definite Hessian whose eigenvalues
are absolute constants. Consequently its gradient has norm
comparable to $\sqrt{2Q}$. We give a method for a scale $G$
satisfying $C_1\sqrt N\le G\le 5Mh$, for a sufficiently large
absolute constant $C_1$. Its comparison applies whenever the
minimum scaled distance $D_*/e$ is between $G$ and $2G$.
Throughout the derivation we allow the larger interval
$[G/4,8G]$ for reference distances, to accommodate intermediate
approximations.

The first derivative in some coordinate then has magnitude of
order $G$. Within each small square of partial loads we retain
a line of queries that covers the possible ratios of the two
partial derivatives. The choice of queries is independent of $b$.

Use a constant number of invertible linear coordinate systems
$(t,v)$ on the first two work coordinates, each with fixed integer
matrix and inverse. In at least one system, at any reference
final load of distance comparable to $G$, the two partial
derivatives $\alpha,\beta$ of $Q$ obey
\[
             \beta\asymp G,\qquad 1\le \mu=\alpha/\beta\le2 .
\]
Indeed take the coordinate of larger absolute derivative with
its favorable sign as the $v$ direction, and add the other signed
unit direction to this direction to obtain the $t$ direction,
choosing both signs to make derivatives nonnegative. Use all such
systems. The bounds on all Hessians are absolute constants.

For a partial assignment with coordinates $(t,v)$ use the line
\[
       L_{t,v}(x)=Gv+c t^2-2ct x
\]
with a sufficiently large constant integer $c$. The reference
query for a partial assignment $(t_*,v_*)$ with a specified
completion is
\[
                     x_*=t_*-\mu G/(2c).
\]
Here $\mu$ uses the gradient at the \emph{complete} reference
load. Assigning a job with increment $(\pi_t,\pi_v)$ in these coordinates
translates $x_*$ by $\pi_t$ and gives
\begin{equation}\label{eq:line-translation}
 L_{t+\pi_t,v+\pi_v}(x)=L_{t,v}(x-\pi_t)+G \pi_v+c \pi_t^2-2c\pi_t x .
\end{equation}
Both coordinate increments are signed and may vanish.

\begin{lemma}\label{lem:price}
Suppose every partial assignment under consideration, completed
by the reference remainder, has cost $Q$ at least the reference
cost. There are absolute constants $\rho>0$, $c_2>0$ and $C_2$
such that, for $u=t-t_*,\,v'=v-v_*$ with
$|u|,|v'|\le\rho G$, and any $Z=x-x_*$,
\[
 L_{t,v}(x)-L_{t_*,v_*}(x)+C_2 Z^2
       \ \ge\ c_2\big(u^2+G|v'+\mu u|+Z^2+\Delta Q\big),
\]
where $\Delta Q$ denotes the difference of the complete costs.
\end{lemma}
\begin{proof}
Write $y=v'+\mu u$. Then
$0\le\Delta Q=\beta y+O(u^2+y^2)$.
For $y<0$, taking $\rho$ small absorbs the $y^2$ term into
$\beta|y|/2$, so $G|y|=O(u^2)$. In both cases
$\Delta Q=O(G|y|+u^2)$. The line difference equals
$Gy+c u^2-2cuZ$. Choose $c$ large enough to dominate the
negative term in $Gy$ when present, then take $C_2$ large enough
to absorb the cross term while leaving positive multiples of
$u^2$ and $Z^2$. Decreasing $\rho$ further is harmless.
\end{proof}

\subsection{A batch of transitions}\label{sec:list-batch}
Choose an integer $B$ between one and $\lceil\sqrt N\rceil$.
A batch contains at most $\ell=B^2$ successive jobs. At the start we
have a set of actual partial assignments, initially just the empty
one. At the end we recover a new set of actual partial assignments.
Run all coordinate systems independently within the batch, starting
from the same input set, and unite the output sets. No assumption
on the gradient is needed to run the algorithm.

Partition the plane of partial loads into half-open squares of
side $\delta G$ on a common lattice, with $\delta$ a sufficiently
small fixed positive rational compared with $\rho$ and $1/c$.
For a square with left coordinate $t_0$, the query array contains
the integers in
\[
           [t_0-2G/c,\ t_0-G/(4c)] .
\]
There are $\Theta(G)$ queries. An array with no candidates is empty.
Each stored entry will represent an actual partial assignment
within the square enlarged by a margin of at most $\delta G$
on each side. At initialization there is no margin. We call the
line of the represented assignment the true line of the entry. The array stores an
approximate value $F_i$ and an auxiliary slope $s_i$ for each
integer $i$, and pointers. Actual partial loads are required
only at the batch boundaries.

Set
\[
 A_j=(\ell+j)/(C_3 \ell^6),\qquad D=C_3^2(2\ell)^{12}
\]
after $j$ jobs in the batch, with $C_3$ a sufficiently large
fixed integer. Values and slopes are multiples of $1/D$.
Require at every pair of indices of a nonempty array
\begin{equation}\label{eq:local-support}
                F_z\le F_i+s_i(z-i)+A_j(z-i)^2 .
\end{equation}
At initialization take a least true line at every query among
the inputs of the square and round its value and slope to the
lattice with errors at most $1/D$. The line dominates the minimum
everywhere, so \eqref{eq:local-support} holds since $3/D\le A_0$.

\paragraph{Sending entries to new squares.}
Each entry and machine choice is sent to one new square.
The routing rule below uses approximate coordinates, never the
unknown reference. For this paragraph suppose that the chosen
entries for one source, increment and destination form an interval
of source indices, and that routing increases the margin by at
most $\delta G/\ell$ per job. We prove both properties below.

For each nonempty such interval take the minimum over its entries
$i$ of
\begin{equation}\label{eq:candidate}
 F_i+s_i q+A_j q^2+G \pi_v+c \pi_t^2-2c\pi_t z,
                  \qquad q=z-\pi_t-i ,
\end{equation}
at every destination index $z$. After subtraction of $A_j x^2$
the source parabolas at argument $x$ are lines with slopes
$s_i-2A_j i$ nonincreasing by \eqref{eq:local-support}.
Each line is minimal at its own index. Thus inside the interval
only floor and ceiling of $z-\pi_t$ need be tried, using just the
index itself at an integer. Outside use the nearer endpoint of the
interval. The same reasoning applies to a single-index interval.

For each tried candidate compute its value and its derivative
$s_i+2A_j q-2c\pi_t$ on the lattice with errors at most $1/D$.
Keep a least computed value and the associated slope and pointer.
Each unrounded candidate, continued as a parabola, dominates the
unrounded minimum everywhere in its destination array. Thus
\eqref{eq:local-support} persists, since the total possible rounding
error for two distinct indices is at most
$(2+|z-i|)/D\le(A_{j+1}-A_j)(z-i)^2$.
This also covers the choice of a candidate whose unrounded value
is slightly above the minimum.

\paragraph{Accuracy relative to the actual line.}
On any path of winning pointers ending at $i$, let $q_r$ be the
displacement in \eqref{eq:candidate} at step $r$, and let $L$ be
the final true line. Then $|q_r|=O(G)$ by the square margins
at the incident arrays and the fixed query ranges. For all
$j\le \ell$,
\begin{align}
 |s_i-L'| &\le O(\ell A_\ell G+\ell/D),\label{eq:derror}\\
 -O(\ell)&\le F_i-L(i)\le O(\ell^2 A_\ell G^2+\ell^2 G/D+\ell/D).
                                                   \label{eq:ferror}
\end{align}
In particular the lower bound is independent of $G$. To see this,
subtract the true line recursion \eqref{eq:line-translation}.
The derivative error increases by $2A_{r-1} q_r$ plus a rounding
error. The value error increases by the preceding derivative error
times $q_r$, plus $A_{r-1}q_r^2$ and a rounding error. Set
$Q_i'=\sum_{r=i}^j q_r$ for $1\le i\le j$. The total quadratic
contribution telescopes to
\[
       A_0(Q_1')^2+
       \sum_{i=2}^j (A_{i-1}-A_{i-2})(Q_i')^2 .
\]
Each derivative rounding error, including the initialization,
contributes at most $|Q_i'|/D$ in absolute value for its respective
tail. Complete squares using the least displayed coefficient
$1/(C_3 \ell^6)$, losing at most $C_3 \ell^6/(4D^2)$ per tail.
The upper bounds follow by absolute values. In using these bounds
inductively to route the next step only previously proved margins
are required.

\paragraph{Monotone routing in both coordinates.}
Write $o$ for the least index of the current array. Define
\begin{align*}
 f_i&=F_i-A_j(i-o)^2,&
 T_i&=-\frac{s_i-2A_j(i-o)}{2c},\\
 V_i&=\frac{f_i+2ciT_i-cT_i^2}{G}.
\end{align*}
Route to the square containing $(T_i+\pi_t,V_i+\pi_v)$.
For the true $t,v$ of this entry, \eqref{eq:derror} gives
$|T_i-t|=O(\ell A_\ell G+\ell/D)$. In the second coordinate the
difference of the numerators is
\[
        F_i-L_{t,v}(i)-A_j(i-o)^2+
                         c(T_i-t)(2i-T_i-t).
\]
Here $|i-t|=O(G)$. The absolute error in $F_i$ is bounded
by the upper estimate of \eqref{eq:ferror} also in the negative
direction by the absolute-value proof. It follows that
$|T_i-t|,|V_i-v|\le\delta G/\ell$ by increasing $C_3$.
This proves the margin bound at the next step.

By \eqref{eq:local-support} the $f_i$ have supporting lines
of slopes $-2cT_i$. Hence $T_i$ is nondecreasing. For $r>i$
\[
 G(V_r-V_i)
 \le c(T_r-T_i)(2r-T_r-T_i)\le0 .
\]
The first inequality uses the support at $i$, and the second
uses the query range, since all $T_i$ lie within $O(\delta G)$
of $t_0$. Thus both coordinates are monotone, in opposite
directions. The entries routed to each square are consecutive.
Their range in either coordinate is $O(\delta G)$, so only
constantly many destination squares occur per source and machine.
Conversely only constantly many source squares can contribute
to one destination after a given translation.

\subsection{Comparison over a batch}
Retain at the batch end the actual assignments reconstructed at
indices divisible by $B$. Fix the input list, the batch jobs and
any further jobs or fixed exterior loads to be added in evaluating
$Q$. Take a best completion among those starting from an input
assignment. The remaining free jobs in this comparison may have
arbitrary fixed sets of options. Enforce the allowed options
for every batch job in its transitions. Suppose the scaled distance
$\sqrt{2Q}$ of this completion lies in $[G/4,8G]$. Choose the coordinate system of
Lemma~\ref{lem:price} for this completion.

\begin{lemma}\label{lem:batch}
For some output assignment the cost upon appending the fixed
remainder of that best completion increases over its cost by at
most $O(\ell)$. The constants are uniform in the input list and
the exterior loads.
\end{lemma}
\begin{proof}
For analysis follow a random query path. Begin at a nearest
integer to $x_*$ in the square of the reference input. From a
current index $i$ take the reference machine and the square to
which the actual stored entry is routed. Round $i+\pi_t$ to adjacent
integers with its exact conditional mean. At the end round
once more, now to neighboring multiples of $B$ with the current
index as conditional mean, in the same square. Stop before taking
another step if
\[
       \max(|t-t_*|,|v-v_*|,|Z|)>\nu G,\qquad Z=i-x_* ,
\]
where $\nu$ is a small positive constant and $t,v$ are the
actual coordinates of the stored entry. Include this stop test
also after the last rounding. Take $\nu<\min(\rho/4,1/(100c))$
and $\delta$ sufficiently small compared with $\nu$.

Before a stop both neighboring queries required for the next
step are present. Indeed the new reference $t_*$ differs from
the destination left coordinate by at most $\nu G+O(\delta G)$.
The ideal offset from that reference coordinate is between
$-G/c$ and $-G/(2c)$. The existing $Z$ is at most $\nu G$
in magnitude and $B\le2\sqrt N\ll G$ by choice of $C_1$.
This proves the assertion also for the last rounding. After
selection at any such query the coordinate differences are at
most $\nu G+O(\delta G)$, since both candidate and winner lie
in the enlarged square. Thus even a first stopped entry satisfies
the locality hypothesis of Lemma~\ref{lem:price}. Initialization
has the same property.

Use the potential $F_i-L_{t_*,v_*}(i)+C_2 Z^2$.
Its initial upper bound is constant. By \eqref{eq:line-translation}
and \eqref{eq:candidate}, the conditional expected increase on a
job is at most $A_j+C_2+1/D$. The source entry itself supplies
an upper bound even if the implementation evaluates only the
two adjacent parabolas. Linear terms in the rounding error
cancel by the conditional mean. On the final rounding use
\eqref{eq:local-support} for an increase at most $(A_\ell+C_2)B^2$.
Keep stopped potentials fixed. The expected terminal potential
is at most $O(\ell)$.

Lemma~\ref{lem:price} applies since every recovered prefix with
the fixed remainder is an admissible completion of some input.
Together with \eqref{eq:ferror} it bounds the potential below
by $c_2(u^2+G|v'+\mu u|+Z^2+\Delta Q)-O(\ell)$.
In particular on a stop this is at least
$\Omega(\nu^2 G^2)-O(\ell)$, since $|v'|\le|v'+\mu u|+2|u|$.
Choose $C_1$ sufficiently large. As $\ell\le4N$, stopped outcomes
alone then have potential strictly above the expectation bound.
An outcome at or below that bound is unstopped and its actual
cost increase is $O(\ell)$.
\end{proof}

For a sequence of batches, take a new best completion for the
analysis at each boundary. No reference data enter the algorithm.
The total loss over $N$ jobs in full batches and one possibly
short last batch is $O(N)$ since $\ell\le4N$. The feasible minimum
cannot decrease as we restrict the lists. Starting with distance
in $[G,2G]$, the comparison therefore remains valid by induction.
Indeed, the accumulated increase in squared distance is
$O(N)$, which is less than $G^2$ for sufficiently large $C_1$.

\subsection{Implementing the arrays}\label{sec:list-implementation}
Let $W$ bound the work processed in one list in units of $e$.
The number of squares to allocate per coordinate system is
$O((1+W/G)^2)$, with a constant enlargement for the margin.
Use a rectangular array of square addresses and include empty
squares. A scalar update costs $O(G)$ per square per job by
scanning the source intervals and the destination queries. With
$B=1$ it suffices to do a single job per batch. To avoid sorting between scalar updates on a
list of $s$ jobs, start from the empty assignment, set $\ell=s$
in $A_j,D$, perform one long batch and retain every final index.
The margin and support arguments only require $j\le \ell$, and
Lemma~\ref{lem:batch} applies without its last rounding step.
This gives a loss of $O(s)$.
This scalar version returns a list of $O((1+W/G)^2 G)$ actual
assignments described by pointers, uniformly useful against
any fixed exterior for which the hypothesis of the lemma holds.

For $1<B\le\lceil J^{7/8}\rceil$ we implement several updates
simultaneously.
The cost per job per square is $O(1+G/B)$, excluding initialization
and recovery. The representation adapts the method of
Section~\ref{sec:packed-lines} to changes of square. It is important
here that routing needs only a bounded number of cuts in the
ordered array, and that \eqref{eq:ferror} permits continuing even
a very distant endpoint by its entire parabola.

\paragraph{Pieces.}
Cut a nonempty array into intervals of $B$ consecutive indices,
with a possibly shorter last one. Subdivide further at changes of
\[
           \left\lfloor\frac{s_i-2 A_j(i-o)}B\right\rfloor .
\]
This is monotone and has range $O(1+G/B)$ by the routing bounds
on $T_i$. There are $O(1+G/B)$ pieces in total. In a piece with
first index $a$ retain the full bases $F_a,s_a$ and the arrays
\[
        E_r=F_{a+r}-F_a-s_a r,\qquad H_r=s_{a+r}-s_a .
\]
Their magnitudes are polynomial in $2B$, since the slope
differences are $O(B)$ and the two support inequalities bound the
value differences after subtracting the affine part.
The common denominator $D$ is polynomial in $2B$ as well.
Hence a constant number of such field arrays fit in
$O(B\log(2B))=o(\log M)$ bits as $M$ grows.
Full bases, coordinates, job translations, and true loads are
bounded by a polynomial in $2nk$ and take a constant number of
ordinary words each. In particular \eqref{eq:derror} and
\eqref{eq:ferror} bound the absolute magnitudes of stored values.
The dyadic $G$, rational $e$ and all fixed-expression arithmetic
on these quantities use only a bounded number of words.
Denominators of stored values reset on every rounding.

For any of the fixed finite list of operations on small fields
below, enumerate all encodings of the inputs, using a fixed
polynomial in $2B$ as the field bound, increased as needed for
each operation. Pad unused fields with zeros and include a valid
length. Use dummy answers on invalid inputs. Ordinary scalar
loops with a polynomial number of operations in $2B$ produce the
answers. This costs $2^{O(B\log(2B))}\operatorname{poly}(2B)=O(M)$
once per instance, including all table construction. Answers are
a bounded number of words or a pointer to a list read in time
linear in the number of records used. This uses no advice or
arithmetic on long packed integers. Bounded $M$ can use scalar
arrays throughout.

\paragraph{Routing and candidates.}
The monotone coordinates determining the destination square can
be evaluated at any one index in constant time by extracting its
two fields. Locate the constantly many changes by a scan of piece
ends and binary searches inside affected pieces. This costs
$O(1+G/B+\log(2B))$ per source square, or $O(1+G/B)$ if $G/B$
dominates $\log(2B)$. Below we address the remaining small case.
In a given destination, overlay the partitions of all contributing
intervals for floor and ceiling, translated by their fixed
integer offsets, with the destination intervals of length $B$.
Include also exterior ranges using the endpoints. Every
destination receives a bounded number of ordered lists. Thus
there are $O(1+G/B)$ resulting intervals of length at most $B$.
Each interior branch reads a consecutive subarray of a single
piece. Extract it and rebase its fields at the first index
by a lookup, adjusting the two full bases by scalar operations.

In local indices $0\le r<B$, compute a branch in the form
$U+Vr+E'_r$ for its value and $V+H'_r$ for its derivative,
with full lattice bases $U,V$ and small lattice fields.
For an interior branch the exact expressions with source bases
$F,s$, fixed displacement $|q|\le1$ and first destination
index $z_0$ are
\begin{align*}
 &F+s q+A_j q^2+G \pi_v+c \pi_t^2-2c\pi_t z_0+(s-2c\pi_t)r+E_r+qH_r,\\
 &s-2c\pi_t+2A_j q+H_r .
\end{align*}
Compute the full constant and linear terms in the value exactly
and take their floors on the lattice as $U,V$. For an exterior
branch use the same expansion with a fixed source index and
$q=q_0+r$. This gives a quadratic with coefficient $A_j$.
Compute its full constant and linear terms before flooring,
including the possibly large $2A_j q_0$ in the linear term.
Its derivative needs only the same linear coefficient and
$2A_j r$. In particular no large displacement or slope has
to be multiplied by an approximate small parameter.

After the scalar operations, only the two lattice remainders,
bounded $q$ for an interior branch, and polynomially bounded
fields and coefficients enter a lookup. Approximate these
remainders and the bounded displacement on a lattice of
denominator $(2B)^{C_4}$, then round the small formulas to
the nearest multiple of $1/D$ by lookup. The sensitivity before
rounding is polynomial in $2B$ independent of $C_4$, since it
uses only the displayed small terms. Choose $C_4$ large enough
to give error at most $1/(4D)$ before the last rounding.
This meets the required $1/D$ errors.

\paragraph{Selecting winners and rebuilding pieces.}
For two branches let $a+b r$ be the difference of their full
affine parts and bound the absolute value of each residual
value field by a fixed polynomial $E\ge1$ in $2B$.
If $|b|>4E$, at most one integer has $|a+b r|\le2E$.
Locate the sign change and this possible integer by scalar
division. Compare its two extracted fields if necessary, leaving
constantly many intervals of winners. If $|b|\le4E$ and
$|a|>4E(B+1)$, one branch wins throughout. Otherwise all base
differences are small lattice quantities. Subtract the same
base from both branches and use a lookup to select values,
derivatives and decision bits. Field sizes stay polynomial in
$2B$ under the bounded number of such comparisons, including
rebasing subintervals.

To restore the output pieces, compute the quotient and remainder
of the full part of the transformed slope by $B$. The remainder
and all corrections are small fields, since $D A_{j+1}$ is an
integer. A lookup returns the subdivisions and rebased arrays
at changes of the quotient. The total number returned over all
intervals is $O(1+G/B)$ by monotonicity and the overlay bound.
Coalesce adjacent parts in one regular interval and one slope
band by lookup. The adjusted differences of full bases for such
a join are small by \eqref{eq:local-support} in both directions.

Store decision bits independently in regular intervals of $B$
positions. The bounded branch index includes machine, incoming
interval, and floor, ceiling or endpoint choice. The translated
offsets and endpoints are kept once per destination square and
job. Thus one backtracking step takes constant time even if a
piece has since been repartitioned. From the $O(1+G/B)$ retained
indices per square walk the batch pointers, then replay each
selected path with its exact batch input. This costs
$O(\ell(1+G/B))$ per square for the batch. Keep the recovered
paths for final output.

\paragraph{Small arrays and initialization.}
If $G<B^2$, even the routing search inside a piece needs
only a single lookup per coordinate and threshold. Indeed
\[
 T_{a+r}-T_a=\frac{2A_jr-H_r}{2c}=d_r,\qquad
 G(V_{a+r}-V_a)=E_r-A_jr^2+
                         c d_r\big(2(a+r-T_a)-d_r\big).
\]
Here $a-T_a=O(G)$ and all local terms are bounded by a fixed
polynomial in $2B$ with common denominator dividing $(2cD)^2$.
Subtract the first coordinate value of the piece from a threshold
and scale the second-coordinate difference by $G$ as in the
formula. Round the threshold up on this common lattice for a
greater-than-or-equal test, clipping exterior values to sentinels.
The first passing or failing position is found by lookup exactly.
For $G\ge B^2$ the earlier search bound already suffices.

At a batch boundary route the recovered true assignments anew
into squares for every coordinate system. Sort by square and
slope, build each minimum line envelope by a stack, and scan
the queries to initialize. Keep one least intercept per slope,
insert in decreasing slope order, and delete a last line if
the next intersection precedes its interval. Each deletion
is charged to an insertion. The scalar scan, including creation
of the pieces, takes $O(G)$ per square. If there are $S$ allocated
squares across the constantly many systems, sorting the
$O(S(1+G/B))$ input records costs $O(S(1+G/B)\log(2M))$
when the number of records is polynomial in $M$. The initial
empty assignment needs no sorting. We will use the batched
implementation with more than one batch only for
$B=\lceil J^{7/8}\rceil$, for which $\log(2M)=O(B^2)$.
Each full batch of $B^2$ jobs therefore pays for its final
recovery and the next initialization in $O(SB^2(1+G/B))$
operations. The possible last short batch can be charged as
a full one since $B^2\le4N$.

\subsection{Combining scales and shortening the lists}

\begin{proof}[Proof of Lemma~\ref{lem:lists}]
We restore the original work units when forming lists. First apply
Lemma~\ref{lem:fftcover} with $R=M$ and center the resulting
vectors. Keep just one index per occupied square of side $H$
in the first two coordinates by direct addressing. There are
$O(M^2)$ squares since each coordinate has magnitude at most $P$. Every attainable vector lies within
$O(P/M+H)=O(H)$ of a retained vector and conversely. This list
has $t=1$ and proves the assertion whenever
$D_*\le 2C_1\sqrt N e$. Its construction takes $O(NM^2)$ time.

We also run the algorithm at every power of two $G$ satisfying
$C_1\sqrt N\le G\le 5Mh$. Since $\|u\|\le P$ and
$\|b\|\le4L_0$, every larger distance admits such a $G$ with
$G\le D_*/e<2G$. At each scale put $f=N/G$. The following
costs include all the scales tried, regardless of which one
certifies a particular exterior.

\paragraph{Processing the entire level in batches.}
When $f\le J^{7/8}$ take
\[
 B=\min\{\lceil\sqrt N\rceil,\lceil J^{7/8}\rceil\}
\]
and process all jobs in batches of $B^2$ except possibly the last.
At the appropriate scale, Lemma~\ref{lem:batch} and its iteration
give an actual assignment with squared distance at most
$D_*^2+O(Ne^2)=D_*^2+O(H^2)$. Combine the final assignments
from all scales in this regime into one list with $t=\infty$,
omitting it if empty.

The number of array positions over all squares at one step is
\[
 O\big((1+Mh/G)^2 G\big)=O(M^2 f),
\]
since $G\le 5Mh$ and $h^2=O(N)$. Also $B=O(G)$.
Consequently there are $O(M^2 f/B)$ retained positions at each
batch boundary and each step takes $O(M^2 f/B)$ word operations.
The total time at this scale is $O(NM^2 f/B)$, including
initialization and backtracking. Indeed the number of batches
multiplied by $B^2$ is $O(N)$, and each sorting step after the
first batch can be charged to the preceding full batch. The lookup
tables are constructed once and shared across scales. Since the
sum of $f$ in this regime is $O(\min\{\sqrt N,J^{7/8}\})=O(B)$
by geometric decay, the combined list has size $O(M^2)$ and
the total time is $O(NM^2)$.

\paragraph{Combining lists for smaller groups.}
For each scale with $f>J^{7/8}$ we construct a separate list
with $t=G/h\ge1$. There are $O(\log(2N))$ such scales. Their
existence implies $N=\Omega(J^{7/4})$, since
$f\le\sqrt N/C_1$. Put $L=\lceil f^{3/4}\rceil$ and partition
the grouped jobs into $O(L)$ consecutive parts. Each part has
work at most $P/L$ in the original units, except that a larger
job forms a singleton. Greedy maximal packing suffices, as any
two consecutive parts have combined work above the cap.

List the three choices for each oversized singleton. For every other
part run the scalar array algorithm starting with the empty
assignment. The bound on its work in scaled units is $W\le Mh/L$.
Thus the cost per job and the length of the resulting list of actual
assignments are both bounded by
\[
 O\big((1+Mh/(LG))^2G\big)
       =O(G+M^2 f/L^2)=O(G+M^2/\sqrt f).
\]
We use the same $G$ and work unit for all parts. To justify the
comparison at the appropriate scale, restrict one part at a time
to its list. In a best assignment under the preceding restrictions
fix the entire exterior of the current part. Its assignment minimizes
$Q$ given that exterior. The scalar form of Lemma~\ref{lem:batch}
increases this minimum by at most a constant times the number
of jobs in the part. The lists include every required coordinate system and
are independent of the exterior. The total increase is $O(N)$ in
scaled units, preserving the distance hypothesis as in the
iteration of the batch comparison.

Now return to original units. Apply the list version of
Lemma~\ref{lem:fftcover} to the uncentered loads with
$R=\lceil Mt\rceil$ and center the root vectors. Every such vector
is within $O(P/R)=O(H/t)$ of an actual combination and conversely.
At the appropriate scale a best combination has distance
$O(tH)$ because $D_*<2tH$. Rounding adds at most
$O((tH)(H/t)+(H/t)^2)=O(H^2)$ to its squared distance.
The required estimate $D_*/t=O(H)$ also follows. At the other
scales the recovery guarantee still holds.

The convolution and array costs of the tree at this scale are
$O(LR^2 J)=O(NM^2 J/f^{5/4})$ since $t=\Theta(\sqrt N/f)$.
Reading the input lists is charged to their construction.
The scalar computations and the trees, respectively, require
\[
 O\left(N\sum_G (G+M^2/\sqrt f)\right)=O(NM^2),
 \qquad
 O\left(NM^2\sum_G J/f^{5/4}\right)=O(NM^2).
\]
Both estimates follow by geometric summation over $f>J^{7/8}$
using $N=O(M)$.

\paragraph{Shortening a rounded list.}
For a rounded list of length $s$ from the preceding construction,
retain a nearest vector to each point of a grid
of mesh $H$ in the first two coordinates, inferring the third
by the zero-sum constraint. Cover a square of radius $8L_0$
in these coordinates using $O(M^2)$ grid points.
For a vector $x$ satisfying the lemma before shortening,
choose a grid point $q=(x-b)/2+\xi$, $\|\xi\|=O(H)$.
Such a point exists since the uncentered rounded loads are
nonnegative and have total work $P$. If $x'$ is the choice
at $q$, then for $u=x'-x$,
\[
 0\ge \|x'-q\|^2-\|x-q\|^2
       =\|u\|^2+(x+b)\cdot u-2\xi\cdot u .
\]
Thus $\|x'+b\|^2-\|x+b\|^2\le-\|u\|^2+4\xi\cdot u\le4\|\xi\|^2$.
Each retained vector keeps its root index.
Nearest vectors can be found by minimizing the affine functions
$\|x\|^2-2q\cdot x$ of the two independent coordinates of $q$.
Use the planar structure of Lemma~\ref{lem:planes} in
$O((s+M^2)J)$ time, since the list sizes are polynomial in $M$.
The total $sJ$ term fits the transform bound by the root array
size, including a possible one-leaf tree with $O(R^2)$ entries.
The remaining $M^2J$ term per list gives the claimed bound.
\end{proof}

\subsection{Recovering witnesses at a common optimum}

Let $u^*$ be any attainable minimizer of $\|u+b\|^2$ on the
grouped level, with $\|b\|\le L_0$. To ensure that the list
entry we select is close to this particular optimum, apply
Lemma~\ref{lem:lists} with $b'=(b-u^*)/2$. We have
$\|b'\|\le L_0$ and, for every $x$,
\begin{equation}\label{eq:list-shift}
 2\big(\|x+b'\|^2-\|u^*+b'\|^2\big)
  =\|x+b\|^2-\|u^*+b\|^2+\|x-u^*\|^2 .
\end{equation}
For attainable $x$ the right side is at least $\|x-u^*\|^2$.
Thus $u^*$ also minimizes the shifted objective. The lemma
provides $x,t$ with $\|u^*+b\|/t=O(H)$ and
$\|x+b'\|^2\le\|u^*+b'\|^2+O(H^2)$. This latter bound
persists for the attainable witness $v$ of $x$ because
$\|v-x\|=O(H/t)$ and $\|u^*+b'\|=\|u^*+b\|/2$.
Applying \eqref{eq:list-shift} to $v$ gives $\|v-u^*\|=O(H)$,
hence $\|x-u^*\|=O(H)$. Applying it directly to $x$ also gives
$\|x+b\|^2\le\|u^*+b\|^2+O(H^2)$. The use of $v$ in the
first argument is essential because $x$ may be a rounded vector.

\subsection{One or two nonempty levels}

\begin{lemma}\label{lem:list-fallback}
On three identical machines, suppose that deleting at most $a$
jobs leaves at most two distinct densities, for fixed $a$.
A deterministic $(1+\varepsilon)$ approximation takes
$O_a(n\log(2n)+nk)$ word operations, with no restriction on
the ratio of the two densities.
\end{lemma}
\begin{proof}
Sort the jobs by density. If the exceptional jobs are unspecified,
try all choices of at most two levels among the at most $a+2$
observed densities. Choose a set covering all but at most $a$
jobs and treat all remaining jobs as exceptional. If the set is
empty we can enumerate all assignments directly. Normalize the
speeds to one and take $M$ to be an integer just above a
sufficiently large constant times $\sqrt k$. Index the chosen
levels by $r_1\ge r_2$.
Write $P_i$ for the work of level $i$ and use $u_i$ for its
centered load vector. If there is only one nonempty level
we may take the other to be empty with the same density, using
the singleton list $\{0\}$ with $t=\infty$.

Enumerate the at most $3^a$ assignments of the exceptional jobs.
Fix one such assignment and let $z_j$ be the centered vector of
the work of exceptional job $j$. For $i=1,2$ set
\[
  L_i=\sum_{\text{all jobs }j}\min(1,\rho_j/r_i)p_j,\quad
  H_i=L_i/M,\quad
  c_i=\sum_{\text{exceptional }j}\min(1,\rho_j/r_i)z_j.
\]
Let $\theta_1=r_2/r_1$, $\theta_2=1$. Up to a constant
the objective in the two free assignments is
\begin{equation}\label{eq:paircost}
 F(u_1,u_2)=
   \sum_{i=1}^2 r_i\left(\tfrac12\|u_i\|^2+c_i\cdot u_i\right)
     +r_2 u_1\cdot u_2 .
\end{equation}
Indeed two jobs on the same machine contribute a cross term
equal to their work product times the smaller density.
Centering changes only constants. The gradient divided by $r_i$
is $g_i(u)=u_i+\theta_i u_{3-i}+c_i$.

The error budget is governed by
\[
       D=\sum_{i=1}^2 r_iH_i^2=O(\OPT/M^2).
\]
To see this put $P(v)=\sum_{\rho_j\ge v}p_j$. Integrating
the sum of squared machine loads at threshold $v$ gives twice
the assignment cost less the fixed diagonal $\sum_j w_jp_j$.
Thus $\int_0^\infty P(v)^2\,dv\le6\OPT$ by Cauchy--Schwarz,
and $r_i L_i=\int_0^{r_i}P(v)\,dv$ gives the bound.
We also have $\theta_i H_{3-i}\le H_i$ term by term.

For fixed exterior assignments the dependence on level $i$ is
$r_i\|u_i+b_i\|^2/2$ up to a constant, where
$b_i=\theta_i u_{3-i}+c_i$. Group the levels one at a time by
Lemma~\ref{lem:list-grouping} with $L_0=L_i$, fixing the exterior
of a current optimum at each step. This increases the minimum by
$O(D)$ in total.

Apply Lemma~\ref{lem:lists} at each nonempty level with
$L_0=L_i$. For every pair of lists with parameters $t_1,t_2$
minimize the score
\begin{equation}\label{eq:pairscore}
     S(x)=F(x_1,x_2)+\sum_{i=1}^2
                         r_i\|g_i(x)\|^2/t_i^2 .
\end{equation}
For \emph{every} such pair of vectors the recovered loads
$u_i=x_i+\delta_i$ have $\|\delta_i\|=O(H_i/t_i)$.
The quadratic remainder in $F$ is $O(D)$ since $r_2\le r_1$.
For the linear terms use
\[
  g_i(x)\cdot\delta_i
       \le \|g_i(x)\|^2/t_i^2 + O(H_i^2).
\]
This follows by completing a square for finite $t_i$, and
$\delta_i=0$ for infinite $t_i$. Thus $F(u)\le S(x)+O(D)$
even for a list generated at an inappropriate scale.

For the converse, fix a minimizer $u^*$ of $F$ on grouped
assignments and take $b_i=\theta_i u_{3-i}^*+c_i$.
Then $\|b_i\|\le L_i-P_i$ by the definition of $L_i$.
By \eqref{eq:list-shift} and the argument following it, each
nonempty level has a list vector $x_i$ with
$\|x_i-u_i^*\|=O(H_i)$ and $\|g_i(u^*)\|/t_i=O(H_i)$
that increases $F$ by at most $O(r_iH_i^2)$ if changed alone.
These properties hold trivially for the empty level.
Summing the two separate objective increases leaves only the
cross term $r_2(x_1-u_1^*)\cdot(x_2-u_2^*)=O(D)$.
Also $\|g_i(x)\|/t_i=O(H_i)$ by $\theta_i H_{3-i}\le H_i$.
Thus some pair has $S(x)\le F(u^*)+O(D)$. Recover the winning
pair for each exceptional assignment and take the best actual
schedule. The total loss is $O(\OPT/M^2)$, as required by the
choice of $M$.

\paragraph{Time.}
For each pair of lists the score is a quadratic in two planar
variables. After removing the terms depending only on $x_1$,
each $x_2$ defines an affine function of the two independent
coordinates of $x_1$. The search thus costs $O(M^2J)$ per pair
by Lemma~\ref{lem:planes}. If $n\le\lfloor\log_3 M\rfloor$
enumerate all assignments directly in $O(n M)$ time instead.
Otherwise $J=O(n)$. When only $t=1,\infty$ occur, all list
construction and search costs are $O(nM^2)$, using the proof
of Lemma~\ref{lem:lists} without combining smaller groups. If any
scale uses that construction, then $n\ge N=\Omega(J^{7/4})$ for that level since
$f>J^{7/8}$ and $G\ge C_1\sqrt N$. Thus
$J\log^2(2n)=O(n)$, absorbing all the list and search costs.
The number of exceptional jobs and levels is fixed. Their
density denominators, the two scales, the score and planar
comparisons take a bounded number of words. All recovered loads
are sums of integer job sizes.
\end{proof}


\begin{thebibliography}{41}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Afrati et~al.(1999)Afrati, Bampis, Chekuri, Karger, Kenyon, Khanna,
  Milis, Queyranne, Skutella, Stein, and Sviridenko]{afrati}
Foto~N. Afrati, Evripidis Bampis, Chandra Chekuri, David~R. Karger, Claire
  Kenyon, Sanjeev Khanna, Ioannis Milis, Maurice Queyranne, Martin Skutella,
  Clifford Stein, and Maxim Sviridenko.
\newblock Approximation schemes for minimizing average weighted completion time
  with release dates.
\newblock In \emph{Proceedings of the 40th Annual Symposium on Foundations of
  Computer Science (FOCS 1999)}, pages 32--43. IEEE Computer Society, 1999.
\newblock \doi{10.1109/SFFCS.1999.814574}.

\bibitem[Aggarwal et~al.(1987)Aggarwal, Klawe, Moran, Shor, and Wilber]{monge}
Alok Aggarwal, Maria~M. Klawe, Shlomo Moran, Peter Shor, and Robert Wilber.
\newblock Geometric applications of a matrix-searching algorithm.
\newblock \emph{Algorithmica}, 2\penalty0 (1):\penalty0 195--208, 1987.
\newblock \doi{10.1007/BF01840359}.

\bibitem[Arya et~al.(2017)Arya, da~Fonseca, and Mount]{afm}
Sunil Arya, Guilherme~D. da~Fonseca, and David~M. Mount.
\newblock Near-optimal {$\varepsilon$}-kernel construction and related
  problems.
\newblock In \emph{33rd International Symposium on Computational Geometry (SoCG
  2017)}, volume~77 of \emph{LIPIcs}, pages 10:1--10:15. Schloss Dagstuhl --
  Leibniz-Zentrum f{\"u}r Informatik, 2017.
\newblock \doi{10.4230/LIPIcs.SoCG.2017.10}.

\bibitem[Blum et~al.(1973)Blum, Floyd, Pratt, Rivest, and Tarjan]{selection}
Manuel Blum, Robert~W. Floyd, Vaughan Pratt, Ronald~L. Rivest, and Robert~E.
  Tarjan.
\newblock Time bounds for selection.
\newblock \emph{Journal of Computer and System Sciences}, 7\penalty0
  (4):\penalty0 448--461, 1973.
\newblock \doi{10.1016/S0022-0000(73)80033-9}.

\bibitem[Bringmann et~al.(2026{\natexlab{a}})Bringmann, D{\"u}rr, and
  W{\k{e}}grzycki]{bdw}
Karl Bringmann, Anita D{\"u}rr, and Karol W{\k{e}}grzycki.
\newblock A faster {FPTAS} for weighted completion time scheduling.
\newblock {STOC} 2027 submission \#1072 (manuscript), 2026{\natexlab{a}}.

\bibitem[Bringmann et~al.(2026{\natexlab{b}})Bringmann, D{\"u}rr, and
  W{\k{e}}grzycki]{bdwlb}
Karl Bringmann, Anita D{\"u}rr, and Karol W{\k{e}}grzycki.
\newblock Tight {(S)ETH}-based lower bounds for pseudopolynomial algorithms for
  bin packing and multi-machine scheduling.
\newblock In \emph{Proceedings of the 58th Annual ACM Symposium on Theory of
  Computing (STOC 2026)}, pages 2094--2105. ACM, 2026{\natexlab{b}}.
\newblock \doi{10.1145/3798129.3800913}.

\bibitem[Bringmann et~al.(2026{\natexlab{c}})Bringmann, Hermelin, Koana, and
  Shabtay]{bhks}
Karl Bringmann, Danny Hermelin, Tomohiro Koana, and Dvir Shabtay.
\newblock {Lawler--Moore} speedups via additive combinatorics,
  2026{\natexlab{c}}.
\newblock URL \url{https://arxiv.org/abs/2604.13642}.
\newblock arXiv:2604.13642.

\bibitem[Bruno et~al.(1974)Bruno, Coffman, and Sethi]{bcs}
John~L. Bruno, Edward~G. Coffman, Jr., and Ravi Sethi.
\newblock Scheduling independent tasks to reduce mean finishing time.
\newblock \emph{Communications of the ACM}, 17\penalty0 (7):\penalty0 382--387,
  1974.
\newblock \doi{10.1145/361011.361064}.

\bibitem[Chan(2006)]{chan}
Timothy~M. Chan.
\newblock Faster core-set constructions and data-stream algorithms in fixed
  dimensions.
\newblock \emph{Computational Geometry}, 35\penalty0 (1--2):\penalty0 20--35,
  2006.
\newblock \doi{10.1016/j.comgeo.2005.10.002}.

\bibitem[Chazelle and Welzl(1989)]{cw}
Bernard Chazelle and Emo Welzl.
\newblock Quasi-optimal range searching in spaces of finite {VC}-dimension.
\newblock \emph{Discrete \& Computational Geometry}, 4\penalty0 (1):\penalty0
  467--489, 1989.
\newblock \doi{10.1007/BF02187743}.

\bibitem[Chekuri and Khanna(2001)]{ck}
Chandra Chekuri and Sanjeev Khanna.
\newblock A {PTAS} for minimizing weighted completion time on uniformly related
  machines (extended abstract).
\newblock In \emph{Automata, Languages and Programming (ICALP 2001)}, volume
  2076 of \emph{Lecture Notes in Computer Science}, pages 848--861. Springer,
  2001.
\newblock \doi{10.1007/3-540-48224-5_69}.

\bibitem[Cooley and Tukey(1965)]{fft}
James~W. Cooley and John~W. Tukey.
\newblock An algorithm for the machine calculation of complex {Fourier} series.
\newblock \emph{Mathematics of Computation}, 19\penalty0 (90):\penalty0
  297--301, 1965.
\newblock \doi{10.1090/S0025-5718-1965-0178586-1}.

\bibitem[Cygan et~al.(2016)Cygan, Dell, Lokshtanov, Marx, Nederlof, Okamoto,
  Paturi, Saurabh, and Wahlstr{\"o}m]{cygan}
Marek Cygan, Holger Dell, Daniel Lokshtanov, D{\'a}niel Marx, Jesper Nederlof,
  Yoshio Okamoto, Ramamohan Paturi, Saket Saurabh, and Magnus Wahlstr{\"o}m.
\newblock On problems as hard as {CNF-SAT}.
\newblock \emph{ACM Transactions on Algorithms}, 12\penalty0 (3):\penalty0
  41:1--41:24, 2016.
\newblock \doi{10.1145/2925416}.

\bibitem[Dhar et~al.(2026)Dhar, D{\"u}rr, Ghazy, Greilhuber, and
  W{\k{e}}grzycki]{dhar}
Anubhav Dhar, Anita D{\"u}rr, Ahmed Ghazy, Jakob Greilhuber, and Karol
  W{\k{e}}grzycki.
\newblock Faster exponential algorithms for multi-machine scheduling problems.
\newblock In \emph{34th Annual European Symposium on Algorithms (ESA 2026)},
  volume 388 of \emph{LIPIcs}, pages 53:1--53:22. Schloss Dagstuhl --
  Leibniz-Zentrum f{\"u}r Informatik, 2026.
\newblock \doi{10.4230/LIPIcs.ESA.2026.53}.

\bibitem[Driscoll et~al.(1989)Driscoll, Sarnak, Sleator, and
  Tarjan]{persistence}
James~R. Driscoll, Neil Sarnak, Daniel~D. Sleator, and Robert~E. Tarjan.
\newblock Making data structures persistent.
\newblock \emph{Journal of Computer and System Sciences}, 38\penalty0
  (1):\penalty0 86--124, 1989.
\newblock \doi{10.1016/0022-0000(89)90034-2}.

\bibitem[Eastman et~al.(1964)Eastman, Even, and Isaacs]{eei}
W.~L. Eastman, S.~Even, and I.~M. Isaacs.
\newblock Bounds for the optimal scheduling of {$n$} jobs on {$m$} processors.
\newblock \emph{Management Science}, 11\penalty0 (2):\penalty0 268--279, 1964.
\newblock \doi{10.1287/mnsc.11.2.268}.

\bibitem[Epstein and Levin(2014)]{elpre}
Leah Epstein and Asaf Levin.
\newblock Minimum total weighted completion time: Faster approximation schemes,
  2014.
\newblock URL \url{https://arxiv.org/abs/1404.1059}.
\newblock arXiv:1404.1059.

\bibitem[Epstein and Levin(2025)]{el}
Leah Epstein and Asaf Levin.
\newblock An efficient polynomial time approximation scheme for minimizing the
  total weighted completion time on uniformly related machines.
\newblock In \emph{19th International Symposium on Algorithms and Data
  Structures (WADS 2025)}, volume 349 of \emph{LIPIcs}, pages 25:1--25:21.
  Schloss Dagstuhl -- Leibniz-Zentrum f{\"u}r Informatik, 2025.
\newblock \doi{10.4230/LIPIcs.WADS.2025.25}.

\bibitem[Felzenszwalb and Huttenlocher(2012)]{fh}
Pedro~F. Felzenszwalb and Daniel~P. Huttenlocher.
\newblock Distance transforms of sampled functions.
\newblock \emph{Theory of Computing}, 8\penalty0 (19):\penalty0 415--428, 2012.
\newblock \doi{10.4086/toc.2012.v008a019}.

\bibitem[Goemans and Williamson(2000)]{gw}
Michel~X. Goemans and David~P. Williamson.
\newblock Two-dimensional {Gantt} charts and a scheduling algorithm of
  {Lawler}.
\newblock \emph{SIAM Journal on Discrete Mathematics}, 13\penalty0
  (3):\penalty0 281--294, 2000.
\newblock \doi{10.1137/S0895480197330254}.

\bibitem[Graham et~al.(1979)Graham, Lawler, Lenstra, and Rinnooy~Kan]{graham}
Ronald~L. Graham, Eugene~L. Lawler, Jan~Karel Lenstra, and Alexander H.~G.
  Rinnooy~Kan.
\newblock Optimization and approximation in deterministic sequencing and
  scheduling: A survey.
\newblock In Peter~L. Hammer, Ellis~L. Johnson, and Bernhard~H. Korte, editors,
  \emph{Discrete Optimization {II}}, volume~5 of \emph{Annals of Discrete
  Mathematics}, pages 287--326. North-Holland, 1979.
\newblock \doi{10.1016/S0167-5060(08)70356-X}.

\bibitem[Haussler(1995)]{haussler}
David Haussler.
\newblock Sphere packing numbers for subsets of the {Boolean} {$n$}-cube with
  bounded {Vapnik--Chervonenkis} dimension.
\newblock \emph{Journal of Combinatorial Theory, Series A}, 69\penalty0
  (2):\penalty0 217--232, 1995.
\newblock \doi{10.1016/0097-3165(95)90052-7}.

\bibitem[Hermelin et~al.(2025)Hermelin, Koana, and Shabtay]{hks}
Danny Hermelin, Tomohiro Koana, and Dvir Shabtay.
\newblock Faster minimization of total weighted completion time on parallel
  machines, 2025.
\newblock URL \url{https://arxiv.org/abs/2502.13631}.
\newblock arXiv:2502.13631.

\bibitem[Horowitz and Sahni(1976)]{hs}
Ellis Horowitz and Sartaj Sahni.
\newblock Exact and approximate algorithms for scheduling nonidentical
  processors.
\newblock \emph{Journal of the ACM}, 23\penalty0 (2):\penalty0 317--327, 1976.
\newblock \doi{10.1145/321941.321951}.

\bibitem[Ibarra and Kim(1975)]{ik}
Oscar~H. Ibarra and Chul~E. Kim.
\newblock Fast approximation algorithms for the knapsack and sum of subset
  problems.
\newblock \emph{Journal of the ACM}, 22\penalty0 (4):\penalty0 463--468, 1975.
\newblock \doi{10.1145/321906.321909}.

\bibitem[Jansen and Kahler(2023)]{jk}
Klaus Jansen and Kai Kahler.
\newblock On the complexity of scheduling problems with a fixed number of
  parallel identical machines.
\newblock In \emph{SOFSEM 2023: Theory and Practice of Computer Science},
  volume 13878 of \emph{Lecture Notes in Computer Science}, pages 192--206.
  Springer, 2023.
\newblock \doi{10.1007/978-3-031-23101-8_13}.
\newblock Extended version: arXiv:2202.07932.

\bibitem[Kawaguchi and Kyan(1986)]{kyan}
Tsuyoshi Kawaguchi and Seiki Kyan.
\newblock Worst case bound of an {LRF} schedule for the mean weighted flow-time
  problem.
\newblock \emph{SIAM Journal on Computing}, 15\penalty0 (4):\penalty0
  1119--1129, 1986.
\newblock \doi{10.1137/0215081}.

\bibitem[Kellerer and Strusevich(2016)]{halfproduct}
Hans Kellerer and Vitaly~A. Strusevich.
\newblock Optimizing the half-product and related quadratic {Boolean}
  functions: Approximation and scheduling applications.
\newblock \emph{Annals of Operations Research}, 240\penalty0 (1):\penalty0
  39--94, 2016.
\newblock \doi{10.1007/s10479-015-2018-y}.

\bibitem[Knop and Kouteck{\'y}(2018)]{knopkoutecky}
Du{\v{s}}an Knop and Martin Kouteck{\'y}.
\newblock Scheduling meets $n$-fold integer programming.
\newblock \emph{Journal of Scheduling}, 21\penalty0 (5):\penalty0 493--503,
  2018.
\newblock \doi{10.1007/s10951-017-0550-0}.

\bibitem[Kovalyov and Kubiak(2012)]{kk}
Mikhail~Y. Kovalyov and Wieslaw Kubiak.
\newblock A generic {FPTAS} for partition type optimisation problems.
\newblock \emph{International Journal of Planning and Scheduling}, 1\penalty0
  (3):\penalty0 209--233, 2012.
\newblock \doi{10.1504/IJPS.2012.050127}.

\bibitem[Lawler and Moore(1969)]{lm}
Eugene~L. Lawler and J.~Michael Moore.
\newblock A functional equation and its application to resource allocation and
  sequencing problems.
\newblock \emph{Management Science}, 16\penalty0 (1):\penalty0 77--84, 1969.
\newblock \doi{10.1287/mnsc.16.1.77}.

\bibitem[Lee and Uzsoy(1992)]{leeuzsoy}
Chung-Yee Lee and Reha Uzsoy.
\newblock A new dynamic programming algorithm for the parallel machines total
  weighted completion time problem.
\newblock \emph{Operations Research Letters}, 11\penalty0 (2):\penalty0 73--75,
  1992.
\newblock \doi{10.1016/0167-6377(92)90035-2}.

\bibitem[Matou{\v{s}}ek(1991)]{mat}
Ji{\v{r}}{\'\i} Matou{\v{s}}ek.
\newblock Spanning trees with low crossing number.
\newblock \emph{RAIRO. Informatique th{\'e}orique et applications}, 25\penalty0
  (2):\penalty0 103--123, 1991.
\newblock \doi{10.1051/ita/1991250201031}.

\bibitem[Preparata and Hong(1977)]{ph}
F.~P. Preparata and S.~J. Hong.
\newblock Convex hulls of finite sets of points in two and three dimensions.
\newblock \emph{Communications of the ACM}, 20\penalty0 (2):\penalty0 87--93,
  1977.
\newblock \doi{10.1145/359423.359430}.

\bibitem[Rothkopf(1966)]{rot}
Michael~H. Rothkopf.
\newblock Scheduling independent tasks on parallel processors.
\newblock \emph{Management Science}, 12\penalty0 (5):\penalty0 437--447, 1966.
\newblock \doi{10.1287/mnsc.12.5.437}.

\bibitem[Sahni(1976)]{sahni}
Sartaj Sahni.
\newblock Algorithms for scheduling independent tasks.
\newblock \emph{Journal of the ACM}, 23\penalty0 (1):\penalty0 116--127, 1976.
\newblock \doi{10.1145/321921.321934}.

\bibitem[Sarnak and Tarjan(1986)]{st}
Neil Sarnak and Robert~E. Tarjan.
\newblock Planar point location using persistent search trees.
\newblock \emph{Communications of the ACM}, 29\penalty0 (7):\penalty0 669--679,
  1986.
\newblock \doi{10.1145/6138.6151}.

\bibitem[Skutella(2001)]{skutella}
Martin Skutella.
\newblock Convex quadratic and semidefinite programming relaxations in
  scheduling.
\newblock \emph{Journal of the ACM}, 48\penalty0 (2):\penalty0 206--242, 2001.
\newblock \doi{10.1145/375827.375840}.

\bibitem[Skutella and Woeginger(2000)]{sw}
Martin Skutella and Gerhard~J. Woeginger.
\newblock A {PTAS} for minimizing the total weighted completion time on
  identical parallel machines.
\newblock \emph{Mathematics of Operations Research}, 25\penalty0 (1):\penalty0
  63--75, 2000.
\newblock \doi{10.1287/moor.25.1.63.15212}.

\bibitem[Smith(1956)]{smith}
Wayne~E. Smith.
\newblock Various optimizers for single-stage production.
\newblock \emph{Naval Research Logistics Quarterly}, 3\penalty0
  (1--2):\penalty0 59--66, 1956.
\newblock \doi{10.1002/nav.3800030106}.

\bibitem[Woeginger(2000)]{woeginger}
Gerhard~J. Woeginger.
\newblock When does a dynamic programming formulation guarantee the existence
  of a fully polynomial time approximation scheme ({FPTAS})?
\newblock \emph{INFORMS Journal on Computing}, 12\penalty0 (1):\penalty0
  57--74, 2000.
\newblock \doi{10.1287/ijoc.12.1.57.11901}.

\end{thebibliography}
\end{document}